\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[hyphens]{url}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Sharp Phase-Space Localization on Fuzzy Spheres and Voiculescu's Torus]{Exact Asymptotic Phase-Space Localization Cost on Fuzzy Spheres, Voiculescu's Clock-and-Shift Torus, Complex Projective Spaces, and Disordered Chern Bands}
\author{Jouni Helminen}
\email{jouni@helminen.co}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
Let $V_j \cong \mathbb{C}^n$ ($n = 2j + 1 \ge 2$) be the irreducible spin-$j$ representation of $\mathrm{SU}(2)$ with generators $J = (J_x, J_y, J_z)$, and for any orthonormal basis $v_1, \dots, v_n$ of $V_j$ with spin centers $s_i = \langle v_i, J v_i \rangle \in \mathbb{R}^3$, let
\[
  C_j(v_1, \dots, v_n) := \frac{1}{n j}\sum_{i=1}^n \bigl[j(j+1) - |s_i|^2\bigr] \ge 1.
\]
On the magnetic fuzzy torus $\mathbb{T}^2_N$ ($N \ge 2$), let $U_N, V_N \in U(N)$ be Voiculescu's clock-and-shift unitaries ($U_N V_N = e^{2\pi i/N} V_N U_N$) with localization cost $C_N^{\mathrm{torus}}(W) := \frac{1}{2\pi}\sum_{k=1}^N (2 - |\langle w_k, U_N w_k\rangle|^2 - |\langle w_k, V_N w_k\rangle|^2)$ and commuting Hilbert--Schmidt approximation errors $E_{\mathrm{Voic}}^{\mathrm{norm}}(N)$ and $E_{\mathrm{Voic}}^{\mathrm{unit}}(N)$. Unlike the non-compact plane $\mathbb{R}^2$---where Bourgain's (1988) non-stationary basis achieves uniformly bounded variances---we establish exact two-sided asymptotic laws with bounded $O(1)$ remainders on both $S^2_j$ and $\mathbb{T}^2_N$, alongside universal compact-phase-space and disordered-Chern obstructions:
\begin{enumerate}
  \item \textbf{Exact constant $\frac{1}{2}$ on fuzzy spheres $S^2_j$:} Unconditionally for every $n = 2j + 1 \ge 2$,
  \[
    \frac{1}{2}\ln n - 4.11 \;<\; \min_{U \in U(n)} C_j(U) \;\le\; \frac{1}{2}\ln n + O(1),
    \qquad
    \lim_{n \to \infty}\frac{\min_{U \in U(n)} C_j(U)}{\ln n} = \frac{1}{2},
  \]
  together with the zero-offset all-$n$ bound $\min_U C_j(U) > \frac{1}{11}\ln n$ and global Bott--Dirac projector trace bound $\min_U \operatorname{Tr}(Q_- P_+ Q_-) \ge \frac{1}{4}\ln n - 1.56$. The lower bound introduces an uncompressed single-spinor-channel Schur--Bott obstruction powered by the exact $\mathrm{SU}(2)$ Wigner--Jacobi expansion of $1 - \sqrt{s}$ and spherical M\"obius-boost scale integration; the matching upper bound constructs an explicit orthonormal basis via rectangular polar factors on dyadic latitude bands with complete finite-chain resolvent and method-of-images estimates.
  \item \textbf{Exact constant $\pi$ for Voiculescu's clock-and-shift pair on $\mathbb{T}^2_N$:} Unconditionally for every integer $N \ge 2$ (including all primes and non-squares),
  \[
    \pi\frac{\ln N}{N} - \frac{36.33}{N}
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{norm}}(N)
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{unit}}(N)
    \;\le\; \pi\frac{\ln N}{N} + O\!\left(\frac{1}{N}\right),
  \]
  so $(N/\ln N) E_{\mathrm{Voic}}^{\mathrm{norm}}(N)$ and $(N/\ln N) E_{\mathrm{Voic}}^{\mathrm{unit}}(N)$ both converge to $\pi$, and $\min_W C_N^{\mathrm{torus}}(W)/\ln N$ converges to $\frac{1}{2}$, with zero-offset all-$N$ bounds $\min_W C_N^{\mathrm{torus}}(W) > \frac{1}{14}\ln N$ and $E_{\mathrm{Voic}}^{\mathrm{norm}}(N) > \frac{4}{9}\frac{\ln N}{N}$. The lower bound pairs an exact Jacobi-theta Parseval frame, Loring's rank-$(N+1)$ Bott projection, and fixed-radius cutoff stereographic bubbles; the matching upper bound constructs an explicit quarter-shifted Chern-$1$ Zak-vortex basis extended to arbitrary $N = m^2 + r$.
  \item \textbf{Multi-dimensional stationary no-go, disordered Chern bands, and complex projective spaces:} A four-line Campbell--Mecke Mass-Transport proof rules out finite Palm variance for any magnetic-translation-invariant random orthonormal basis of $L^2(\mathbb{R}^d)$ and any covariant stationary Wannier basis of a disordered or amorphous 2D Chern insulator ($c_1(P) \ne 0$), closing the critical exponent gap ($\varepsilon = 0$) without periodicity. Contraction to stationarity further proves $\min C \to +\infty$ on every complex projective space $\mathbb{CP}^k$ ($k \ge 1$), and we formulate the corresponding divergence conjecture for general compact quantized K\"ahler manifolds $(M, \omega, L^m)$.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction and Main Results}
For an irreducible spin-$j$ representation of $\mathrm{SU}(2)$ of dimension $n = 2j + 1$, the total spin uncertainty of a unit vector $v \in V_j$ is $\operatorname{Var}_v(J) = j(j+1) - |\langle v, J v\rangle|^2 \ge j$, with equality if and only if $v$ is an $\mathrm{SU}(2)$ spin-coherent state. Writing $\tilde J_a = U^\dagger J_a U = D_a + R_a$ with $D_a = \operatorname{diag}(s_{1,a}, \dots, s_{n,a})$ and $\operatorname{diag}(R_a) = 0$, the normalized mean cost $C_j(U) = \frac{1}{nj}\sum_{a=1}^3 \|R_a\|_F^2$ equals the minimal normalized squared Frobenius distance $\min_{[B_a, B_b] = 0}\frac{1}{nj}\sum_{a=1}^3 \|J_a - B_a\|_F^2$ from $(J_x, J_y, J_z)$ to commuting Hermitian triples. This connects directly to the quantization of the sphere by matrix algebras~\cite{Rieffel2017} and to quantitative almost-commuting matrix approximation~\cite{Voiculescu1983,Loring1988,HastingsLoring2010,Glebsky2010,CarrionDadarlat2013,KachkovskiySafarov2016,BansilKachkovskiy2026}. For $n = 3$ ($j = 1$), the exact minimum $C_1 = 10/9$ was established by Rudzi\'nski, Burchardt, and \.Zyczkowski~\cite[Proposition~1 and \S4.1]{RudzinskiBurchardtZyczkowski2024} (Proposition~\ref{prop:upper} includes a short alternative proof via $U^\top U$).

On the non-compact plane $\mathbb{R}^2$, Bourgain~\cite{Bourgain1988} constructed an orthonormal basis of $L^2(\mathbb{R})$ with uniformly bounded position and momentum variances (contrast Gr\"ochenig--Malinnikova~\cite{GrochenigMalinnikova2013}, Nitzan--Olsen~\cite{NitzanOlsen2019} in finite dimensions, and Lu--Stubbs~\cite{LuStubbs2021}, who proved that any moment strictly above $2$ is impossible). Gr\"ochenig--Malinnikova's lower-density lemma fails at the critical exponent $s = d$ precisely because Bourgain's basis breaks uniform Beurling density ($D^-(\Lambda) < 1$) and statistical translation invariance. On a compact quantized phase space such as $S^2_j$ or $\mathbb{T}^2_N$, $D$ orthonormal states must tile exact phase-space volume $D$, and there is no uncounted exterior reservoir at infinity.

Let $a_\mu = (x_\mu + i p_\mu)/\sqrt{2}$ and $a_\mu^\dagger = (x_\mu - i p_\mu)/\sqrt{2}$ ($\mu = 1, \dots, d$) denote the canonical ladder operators on $L^2(\mathbb{R}^d) \cong \ell^2(\mathbb{N}_0^d)$ satisfying $[a_\mu, a_\nu] = 0$ and $[a_\mu, a_\nu^\dagger] = \delta_{\mu\nu} I$, with Heisenberg--Weyl displacement unitaries $D(c) = \exp\bigl(\sum_{\mu=1}^d (c_\mu a_\mu^\dagger - \bar c_\mu a_\mu)\bigr)$ ($c \in \mathbb{C}^d$) obeying $D(c)^\dagger a_\mu D(c) = a_\mu + c_\mu I$. On the common Fock form domain $\operatorname{Dom}(\mathbf{a}) := \{u \in \ell^2(\mathbb{N}_0^d) : \sum_{q \in \mathbb{N}_0^d} |q|\,|u(q)|^2 < \infty\} = \bigcap_{\mu=1}^d \operatorname{Dom}(a_\mu) = \bigcap_{\mu=1}^d \operatorname{Dom}(a_\mu^\dagger)$, each unit vector $f \in \operatorname{Dom}(\mathbf{a})$ has well-defined center $\alpha(f) = (\langle f, a_1 f\rangle, \dots, \langle f, a_d f\rangle) \in \mathbb{C}^d$ and excess phase-space variance
\[
  E_d(f) := \sum_{\mu=1}^d \|(a_\mu - \alpha_\mu(f)) f\|^2 = \frac{1}{2}\sum_{\mu=1}^d \bigl(\operatorname{Var}_f(x_\mu) + \operatorname{Var}_f(p_\mu) - 1\bigr) \in [0, \infty),
\]
extended as a Borel measurable functional $E_d : \mathbb{P}(\ell^2(\mathbb{N}_0^d)) \to [0, \infty]$ by setting $E_d(f) := +\infty$ for $f \notin \operatorname{Dom}(\mathbf{a})$. When $d = 1$ we write $E(f) := E_1(f)$.

\begin{theorem}[No Stationary Finite-Variance Basis of $L^2(\mathbb{R}^d)$ and Disordered Chern Bands]\label{thm:stationary}
\leavevmode
\begin{enumerate}
  \item \textbf{Multi-dimensional Heisenberg--Weyl spaces ($d \ge 1$):} Let $\mathcal{H}$ carry an \emph{irreducible} regular Weyl representation $c \mapsto D(c)$ of $\mathbb{C}^d \cong \mathbb{R}^{2d}$ generated by $d$ commuting canonical ladder pairs $(a_\mu, a_\mu^\dagger)$ (equivalently, by the Stone--von Neumann theorem, $L^2(\mathbb{R}^d)$, Bargmann--Fock $\mathcal{F}(\mathbb{C}^d)$, or a single Landau level; more generally, a representation of finite multiplicity $r \ge 1$ has ground intensity $\lambda = r\pi^{-d}$ and obeys the same conclusion). Let $\Phi = \sum_k \delta_{(z_k, [f_k])}$ be a random counting measure on $\mathbb{C}^d \times \mathbb{P}(\mathcal{H})$ stationary under the diagonal action $(z, [f]) \mapsto (z + c, [D(c) f])$ for every $c \in \mathbb{C}^d$, such that $\{f_k\}$ is almost surely a complete orthonormal basis of $\mathcal{H}$ and $z_k = \alpha(f_k)$ whenever $f_k \in \operatorname{Dom}(\mathbf{a})$. Then its ground intensity is automatically $\lambda = \pi^{-d} \in (0, \infty)$, and under the mark-tagged Palm distribution $\mathbb{P}_0$,
  \[
    \mathbb{E}_0\bigl[E_d(f_0)\bigr] = +\infty.
  \]
  \item \textbf{Amorphous and disordered 2D Chern insulators:} Let $(\Omega, \mathcal{F}, \mathbb{P}, \{\tau_u\}_{u \in G})$ ($G = \mathbb{Z}^2$ on $\ell^2(\mathbb{Z}^2) \otimes \mathbb{C}^M$, or $G = \mathbb{R}^2$ on $L^2(\mathbb{R}^2)$) be a stationary disordered 2D quantum system with covariant orthogonal Fermi projection $U(u) P_\omega U(u)^\dagger = P_{\tau_u \omega}$ (for ordinary or magnetic translations $U(u)$) satisfying $\|[P_\omega, X]\|_{\mathrm{op}}, \|[P_\omega, Y]\|_{\mathrm{op}} \in L^\infty(\mathbb{P})$, finite expected local trace $\mathbb{E}[\operatorname{Tr}(\Pi_{[0,1)^2} P_\omega \Pi_{[0,1)^2})] < \infty$ in the continuum $G = \mathbb{R}^2$, and nonzero noncommutative Bellissard--Connes Chern number
  \[
    c_1(P) := 2\pi i\,\mathcal{T}\Bigl(P_\omega\bigl[[P_\omega, X], [P_\omega, Y]\bigr] P_\omega\Bigr) \ne 0,
  \]
  where $\mathcal{T}$ denotes the trace per unit volume. Then no covariant $G$-stationary random complete orthonormal Wannier basis $\{f_k(\omega)\}$ of $\operatorname{Ran}(P_\omega)$ (with $z_k = \langle f_k, (X + iY) f_k\rangle$) has finite fundamental-cell Palm position variance $\mathbb{E}_0[\operatorname{Var}_{f_0}(X) + \operatorname{Var}_{f_0}(Y)] < \infty$ (where for $G = \mathbb{Z}^2$, $\mathbb{P}_0$ samples a typical state with $z_k \in [0, 1)^2$, i.e.\ $\lambda\,\mathbb{E}_0[F(\omega, f_0)] := \mathbb{E}\bigl[\sum_{k:\, z_k \in [0, 1)^2} F(\omega, f_k(\omega))\bigr]$).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:stationary}(2) closes the critical-exponent gap ($\varepsilon = 0$) between periodic Wannier-localization obstructions~\cite{MarzariVanderbilt1997,BrouderPanati2007,MonacoPanati2018,GunawardanaTurnerBarnett2024,LiDongLedwithKhalaf2024} (which rely on a periodic Brillouin torus) and non-periodic algebraic-localization theorems~\cite{MarcelliMoscolariPanati2023,LuStubbs2021,Bols2026} (which require moments strictly above $2$ or exponential decay to exclude Bourgain's non-stationary construction).

Next we state the exact two-sided asymptotic law on fuzzy spheres $S^2_j$, pinning down the sharp constant $c_* = \frac{1}{2}$ with bounded $O(1)$ remainders on both sides. Throughout, set the universal spectral-gap penalty constant
\begin{equation}\label{eq:J-def}
  J := 4\!\left[\ln\frac{2}{1 + 1/\sqrt{2}} - \left(1 - \frac{1}{\sqrt{2}}\right)^2\right]
    = 0.29024298\dots
\end{equation}

\begin{theorem}[Exact Asymptotic Spin Localization Law on Fuzzy Spheres $S^2_j$]\label{thm:divergence}
Let $V_j \cong \mathbb{C}^n$ ($n = 2j + 1 \ge 2$), $C_j(U) = \frac{1}{nj}\sum_{i=1}^n [j(j+1) - |\langle v_i, J v_i\rangle|^2]$, and let $P_+ = \frac{1}{n}(\sigma\cdot J + (j+1)I)$ and $Q_- = \sum_{i=1}^n |-\hat s_i\rangle\langle -\hat s_i| \otimes |v_i\rangle\langle v_i|$ be the Bott--Dirac two-projections pair ($\operatorname{Tr}(Q_- P_+ Q_-) = 1 + \frac{1}{n}\sum_{i=1}^n (j - |s_i|)$). Then unconditionally for \emph{every} integer $n \ge 2$:
\begin{enumerate}
  \item \textbf{Bounded-remainder sharp two-sided law:} With $C_{\mathrm{sph}} := 1 + \frac{1}{2}\ln(88\pi) + J = 4.101276\dots < 4.11$,
  \begin{equation}\label{eq:sph-exact-two-sided}
    \frac{1}{2}\ln n - C_{\mathrm{sph}}
    \;\le\; \min_{U \in U(n)} C_j(U)
    \;\le\; \frac{1}{2}\ln n + O(1),
  \end{equation}
  and in particular the exact asymptotic localization constant is
  \begin{equation}\label{eq:sph-limit}
    \lim_{n \to \infty}\frac{\min_{U \in U(n)} C_j(U)}{\ln n} = \frac{1}{2}.
  \end{equation}
  \item \textbf{All-$n$ zero-offset and Bott--Dirac trace bounds:} For every $n \ge 2$,
  \begin{equation}\label{eq:quant-lb}
    \min_{U \in U(n)} C_j(U) \;>\; \frac{1}{11}\ln n \quad (0.0980\ln n),
    \qquad
    \min_{U \in U(n)} \operatorname{Tr}(Q_- P_+ Q_-) \;\ge\; \frac{1}{4}\ln n - 1.56.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Finite-$j$ Macroscopic-Jump Flux Law and Bott--Dirac Operator Bound]\label{thm:macro}
Set $A_j = J_+ / \sqrt{2j}$ and $D_{ik} = j - s_i \cdot s_k / j$. Under a Haar-random spin rotation $R \in \mathrm{SO}(3)$ (lifted to $\mathrm{SU}(2)$), define $A_j(R) := R A_j R^\dagger$, $p_i(R) = |\langle v_i, R e_0\rangle|^2$, and $F_{ik}(R) = |\langle v_i, A_j(R) v_k\rangle|^2 - |\langle v_k, A_j(R) v_i\rangle|^2$.
\begin{enumerate}
  \item For every $j \ge 1/2$, every $U \in U(n)$, and every sharp cutoff $L > 0$,
  \[
    \mathbb{E}_R \sum_{i=1}^n p_i(R) \sum_{k:\, D_{ik} > L} |F_{ik}(R)|
    \;\ge\; 1 - \frac{C_j}{j+1} - C_j \frac{\sqrt{2 j L}}{2(j+1)}.
  \]
  In particular, at $L = j / (8 C_j^2)$, any basis with $C_j \le j/4$ carries at least $1/2$ unit of co-rotated ladder flux across macroscopic chord distances $D_{ik} > j / (8 C_j^2)$.
  \item Writing $\tilde J_a = U^\dagger J_a U = D_a + R_a$ ($D_a = \operatorname{diag}(s_{1,a}, \dots, s_{n,a})$) and coupling to Pauli matrices $\sigma_a$, every orthonormal basis $U \in U(n)$ satisfies
  \[
    \left\|\sum_{a=1}^3 \sigma_a \otimes R_a\right\|_{\mathrm{op}} \;\ge\; j + \min_{1 \le i \le n} |s_i|
    \qquad \Longrightarrow \qquad
    \max_{a \in \{x,y,z\}} \|J_a - D_a\|_{\mathrm{op}} \;\ge\; \frac{j + \min_i |s_i|}{3}.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Compact-Phase-Space Localization Obstructions on $\mathbb{CP}^k$ and $\mathbb{T}^2_N$]\label{thm:universal}
The optimal normalized mean phase-space localization cost diverges to $+\infty$ in both canonical homogeneous compact quantizations:
\begin{enumerate}
  \item \textbf{Complex projective spaces $\mathbb{CP}^k$ ($k \ge 1$):} On $V_{m,k} = \operatorname{Sym}^m(\mathbb{C}^{k+1})$ ($N_{m,k} = \binom{m+k}{k}$) with orthonormal $\mathfrak{su}(k+1)$ generators $\hat T_a$ and Casimir $C_2(m,k) = \frac{km(m+k+1)}{2(k+1)}$,
  \[
    \lim_{m \to \infty} \min_{U \in U(N_{m,k})} C_{m,k}(U) = +\infty, \qquad
    C_{m,k}(U) := \frac{2}{k m N_{m,k}}\sum_{i=1}^{N_{m,k}}\bigl[C_2(m,k) - |s(v_i)|^2\bigr] \ge 1.
  \]
  \item \textbf{Magnetic fuzzy tori $\mathbb{T}^2_N$:} For Voiculescu's Weyl--Heisenberg clock-and-shift pair $U_N, V_N \in U(N)$ ($U_N^N = V_N^N = I_N$, $U_N V_N = e^{2\pi i/N} V_N U_N$),
  \[
    \lim_{N \to \infty} \min_{W \in U(N)} C_N^{\mathrm{torus}}(W) = +\infty, \qquad
    C_N^{\mathrm{torus}}(W) := \frac{1}{2\pi}\sum_{i=1}^N \bigl(2 - |\langle w_i, U_N w_i\rangle|^2 - |\langle w_i, V_N w_i\rangle|^2\bigr),
  \]
  established quantitatively by the sharp two-sided $\frac{1}{2}\ln N \pm O(1)$ law of Theorem~\ref{thm:voiculescu} below.
\end{enumerate}
\end{theorem}

\begin{conjecture}[General Compact Quantized K\"ahler Manifolds]\label{conj:kahler}
Let $(M, \omega, J)$ be any compact connected smooth $k$-dimensional K\"ahler manifold with prequantum Hermitian holomorphic line bundle $(L, h, \nabla)$ ($F_\nabla = -i\omega$). For unit sections $v \in H^0(M, L^{\otimes m})$ ($N_m = \dim H^0(M, L^{\otimes m})$) with Bergman coherent states $|\kappa_{m,x}\rangle$ and Husimi probability measure $d\nu_{m,v}(x) = |\langle \kappa_{m,x} | v\rangle|^2 \rho_m(x)\, d\mathrm{Vol}_\omega(x)$, let $\mathcal{V}_m^{\mathrm{geo}}(v) := \frac{m}{2}\min_{p \in M}\int_M d_g(x,p)^2\, d\nu_{m,v}(x)$. Then
\[
  \lim_{m \to \infty} \min_{\text{ONB }\{v_i\}} \frac{1}{N_m}\sum_{i=1}^{N_m} \mathcal{V}_m^{\mathrm{geo}}(v_i) = +\infty.
\]
See Remark~\ref{rem:kahler} for the Berezin--Toeplitz contraction program and the compactness/transport estimates deferred to future work.
\end{conjecture}

\begin{theorem}[Exact Asymptotic Law for Commuting Approximation of Voiculescu's Pair]\label{thm:voiculescu}
Let $U_N, V_N \in U(N)$ ($N \ge 2$) be Voiculescu's clock-and-shift unitaries~\cite{Voiculescu1983} ($U_N e_j = e^{2\pi i j/N} e_j$, $V_N e_j = e_{j+1 \bmod N}$, $U_N V_N = e^{2\pi i/N} V_N U_N$), and define the normalized squared Frobenius distances to commuting normal and commuting unitary pairs:
\begin{align*}
  E_{\mathrm{Voic}}^{\mathrm{norm}}(N)
  &:= \min_{\substack{[A, B] = 0\\ A, B\text{ normal}}} \frac{1}{N}\bigl(\|U_N - A\|_F^2 + \|V_N - B\|_F^2\bigr)
   = \frac{2\pi}{N}\min_{W \in U(N)} C_N^{\mathrm{torus}}(W), \\
  E_{\mathrm{Voic}}^{\mathrm{unit}}(N)
  &:= \min_{\substack{[A, B] = 0\\ A, B \in U(N)}} \frac{1}{N}\bigl(\|U_N - A\|_F^2 + \|V_N - B\|_F^2\bigr) \\
  &\phantom{:}= \min_{W \in U(N)} \frac{2}{N}\sum_{k=1}^N \bigl(2 - |\langle w_k, U_N w_k\rangle| - |\langle w_k, V_N w_k\rangle|\bigr).
\end{align*}
Then unconditionally for \emph{every} integer $N \ge 2$:
\begin{enumerate}
  \item \textbf{Bounded-remainder sharp two-sided law (all $N$, squares and primes alike):} With $R := 0.0317$ and $C_{\mathrm{tor}} := 1 + \frac{1}{2}\ln(8/R^2) + J = 5.781402\dots < 5.79$,
  \begin{equation}\label{eq:voic-exact-two-sided}
    \frac{1}{2}\ln N - C_{\mathrm{tor}}
    \;\le\; \min_{W \in U(N)} C_N^{\mathrm{torus}}(W)
    \;\le\; \frac{1}{2}\ln N + O(1),
  \end{equation}
  and equivalently, for \emph{both} commuting normal and commuting unitary approximants,
  \begin{equation}\label{eq:voic-E-two-sided}
    \pi\frac{\ln N}{N} - \frac{36.33}{N}
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{norm}}(N)
    \;\le\; E_{\mathrm{Voic}}^{\mathrm{unit}}(N)
    \;\le\; \pi\frac{\ln N}{N} + O\!\left(\frac{1}{N}\right).
  \end{equation}
  In particular, the exact asymptotic constants are
  \begin{equation}\label{eq:voic-asymp}
    \lim_{N \to \infty} \frac{\min_{W \in U(N)} C_N^{\mathrm{torus}}(W)}{\ln N} = \frac{1}{2},
    \qquad
    \lim_{N \to \infty}\frac{N}{\ln N} E_{\mathrm{Voic}}^{\mathrm{norm}}(N)
    = \lim_{N \to \infty}\frac{N}{\ln N} E_{\mathrm{Voic}}^{\mathrm{unit}}(N) = \pi.
  \end{equation}
  \item \textbf{All-$N$ zero-offset bounds ($N \ge 2$):} For every integer $N \ge 2$,
  \begin{equation}\label{eq:voic-alln}
    \frac{1}{14}\ln N \;<\; \min_{W \in U(N)} C_N^{\mathrm{torus}}(W) \;\le\; 2(H_N - 1),
    \qquad
    E_{\mathrm{Voic}}^{\mathrm{unit}}(N) \;\ge\; E_{\mathrm{Voic}}^{\mathrm{norm}}(N) \;>\; \frac{4}{9}\frac{\ln N}{N}
  \end{equation}
  (specifically $\min_W C_N^{\mathrm{torus}}(W) > 0.0737\ln N$ and $E_{\mathrm{Voic}}^{\mathrm{norm}}(N) > 0.4632\frac{\ln N}{N}$).
  \item \textbf{Non-normal Hermitian-part corollary:} For \emph{any} mutually commuting $B_1, \dots, B_4 \in M_N(\mathbb{C})$ (not assumed normal or Hermitian),
  \begin{align*}
    \frac{1}{N}\Bigl(\|\operatorname{Re} U_N - B_1\|_F^2 &+ \|\operatorname{Im} U_N - B_2\|_F^2 + \|\operatorname{Re} V_N - B_3\|_F^2 + \|\operatorname{Im} V_N - B_4\|_F^2\Bigr) \\
    &\ge\; \frac{1}{2} E_{\mathrm{Voic}}^{\mathrm{norm}}(N)
    \;\ge\; \max\!\left(\frac{\pi}{2}\frac{\ln N}{N} - \frac{18.17}{N},\; \frac{2}{9}\frac{\ln N}{N}\right).
  \end{align*}
\end{enumerate}
\end{theorem}

\begin{proposition}[Explicit Finite-$n$ Upper Bound and Known $n=3$ Minimum]\label{prop:upper}
For every $n \ge 2$, sequential coherent-state projection yields the explicit constant-free upper bound $\min_{U \in U(n)} C_j(U) \le 2(H_n - 1)$, where $H_n = \sum_{k=1}^n k^{-1}$. For $n = 3$ ($j = 1$), the exact minimum is $\min_{U \in U(3)} C_1(U) = 10/9$ (previously established in~\cite[Proposition~1 and \S4.1]{RudzinskiBurchardtZyczkowski2024}; we include a short proof below).
\end{proposition}
\begin{proof}
Construct $v_1, \dots, v_n$ sequentially. Given $k-1$ chosen orthonormal vectors with complementary orthogonal projector $P_k$ of rank $d_k = n - k + 1$ and boundary leakage $L_k := \sum_a \|(I - P_k) J_a P_k\|_F^2$, removing a unit vector $v \in \operatorname{Ran}(P_k)$ updates $L_{k+1} = L_k + V(v) - 2 B(v)$, where $V(v) = j(j+1) - |\langle v, J v\rangle|^2$ and $B(v) = \sum_a \|(I - P_k) J_a v\|^2$. Averaging over normalized spin-coherent projections $v_\Omega = P_k|\Omega\rangle / \|P_k|\Omega\rangle\|$ with probability weight $\frac{n}{d_k}\|P_k|\Omega\rangle\|^2 \frac{d\Omega}{4\pi}$ (using $\frac{n}{4\pi}\int |\Omega\rangle\langle\Omega|\,d\Omega = I_n$ and $\frac{n}{4\pi}\int \Omega_a |\Omega\rangle\langle\Omega|\,d\Omega = \frac{1}{j+1} J_a$) and minimizing $V + (2 H_{d_k - 1} - 1)(L_{k+1} - L_k)$ at each step gives the exact telescoping recursion $V(v_k) + (2 H_{d_k - 1} - 1) L_{k+1} \le 2j H_{d_k - 1} + (2 H_{d_k} - 1) L_k$ (cf.~\cite{HelminenRecordLaw2026}). Summing from $d_k = n$ down to $1$ (with $L_1 = L_{n+1} = 0$) gives $\sum_{k=1}^n V(v_k) \le 2 n j (H_n - 1)$, i.e.\ $C_j \le 2(H_n - 1)$.

For $n = 3$ ($j = 1$), in the real Cartesian basis where $J_a^\top = -J_a$, a direct identity gives $C_1(U) = 1 + \frac{1}{3}\sum_{i=1}^3 |S_{ii}|^2$ for the symmetric unitary $S = U^\top U$. Writing $x_i = |S_{ii}|$, unit row norms and the triangle inequality on row~1 vs.\ row~2 yield $(1 - x_3)^2 \le (x_1 + x_2)^2$, so $x_1 + x_2 + x_3 \ge 1$ and Cauchy--Schwarz gives $\sum_{i=1}^3 x_i^2 \ge 1/3$, hence $C_1(U) \ge 10/9$, attained by $U = I_3 + \frac{i-1}{3}\mathbf{1}\mathbf{1}^\top$ ($|s_i|^2 = 8/9$ for all $i$).
\end{proof}

\section{Proof of Theorem~\ref{thm:stationary} via Mass Transport}\label{sec:stationary}
\begin{proof}[Proof of Theorem~\ref{thm:stationary}]
\textbf{Part (1).} First we show that the ground intensity $\lambda$ of $\Phi$ is automatically $\pi^{-d} \in (0, \infty)$ (or $r\pi^{-d}$ for finite multiplicity $r \ge 1$). By irreducibility of the regular Weyl representation $c \mapsto D(c)$, the joint vacuum subspace $\bigcap_{\mu=1}^d \ker a_\mu$ is one-dimensional, spanned by a unique unit vacuum state $e_0 \in \mathcal{H}$ up to phase, and Schur's lemma yields the exact coherent-state resolution of the identity $\int_{\mathbb{C}^d} |D(z) e_0\rangle\langle D(z) e_0|\,\pi^{-d} d^{2d} z = I_{\mathcal{H}}$. Define the nonnegative translation-invariant Husimi kernel $K(z, k) := |\langle D(z) e_0, f_k\rangle|^2 \ge 0$ between $(\mathbb{C}^d, \pi^{-d} d^{2d} z)$ and $\Phi$. For any Borel set $B \subset \mathbb{C}^d$ of finite positive measure $|B|$, completeness of $\{f_k\}$ gives $\sum_k K(z, k) = 1$ for every $z$, while the coherent-state resolution of the identity gives $\int_{\mathbb{C}^d} K(z, k)\,\pi^{-d} d^{2d} z = \|f_k\|^2 = 1$ for every $k$. By Campbell--Mecke Mass Transport on the nonnegative invariant kernel $K$,
\[
  \frac{|B|}{\pi^d}
  = \mathbb{E}\!\int_B \sum_k K(z, k)\,\frac{d^{2d} z}{\pi^d}
  = \mathbb{E}\!\sum_{k:\, z_k \in B} \int_{\mathbb{C}^d} K(z, k)\,\frac{d^{2d} z}{\pi^d}
  = \mathbb{E}\!\bigl[\Phi(B \times \mathbb{P}(\mathcal{H}))\bigr]
  = \lambda |B|,
\]
hence $\lambda = \pi^{-d} \in (0, \infty)$ with no prior intensity assumption (for finite multiplicity $r$, summing $K$ over an orthonormal basis of the $r$-dimensional vacuum subspace gives $\lambda = r\pi^{-d}$).

Now suppose for contradiction that $\mathbb{E}_0[E_d(f_0)] < \infty$. Then $E_d(f_0) < \infty$ almost surely under $\mathbb{P}_0$, so $f_0 \in \operatorname{Dom}(\mathbf{a})$ a.s. By Campbell--Mecke applied to $\mathbf{1}_{\{E_d(f_\ell) = \infty\}}$, we have $f_\ell \in \operatorname{Dom}(\mathbf{a})$ and $z_\ell = \alpha(f_\ell)$ for every $\ell$ simultaneously $\mathbb{P}_0$-a.s. For distinct marks $[f_k] \ne [f_\ell]$, define
\[
  W_d(k \to \ell) := \sum_{\mu=1}^d |\langle f_\ell, a_\mu f_k\rangle|^2 = \sum_{\mu=1}^d |\langle f_\ell, (a_\mu - \alpha_\mu(f_k)) f_k\rangle|^2 \ge 0.
\]
Clearly $W_d(k \to \ell)$ depends only on the rays $[f_k], [f_\ell]$ and is invariant under $(z, [f]) \mapsto (z + c, [D(c) f])$ because $\langle f_\ell, f_k\rangle = 0$ and $D(c)^\dagger a_\mu D(c) = a_\mu + c_\mu I$. By completeness of $\{f_\ell\}$ and $[a_\mu, a_\mu^\dagger] = I$,
\[
  \sum_{\ell \ne k} W_d(k \to \ell) = \sum_{\mu=1}^d \|(a_\mu - \alpha_\mu(f_k)) f_k\|^2 = E_d(f_k),
\]
whereas $\langle f_k, a_\mu f_\ell\rangle = \langle (a_\mu^\dagger - \bar\alpha_\mu(f_k)) f_k, f_\ell\rangle$ for $\ell \ne k$ gives
\[
  \sum_{\ell \ne k} W_d(\ell \to k) = \sum_{\mu=1}^d \|(a_\mu^\dagger - \bar\alpha_\mu(f_k)) f_k\|^2 = E_d(f_k) + d.
\]
Applying the Campbell--Mecke Mass-Transport Principle on $\mathbb{R}^{2d} \cong \mathbb{C}^d$ to the nonnegative invariant kernel $W_d$ yields $\mathbb{E}_0[E_d(f_0)] + d = \mathbb{E}_0[E_d(f_0)]$, contradicting $\mathbb{E}_0[E_d(f_0)] < \infty$.

\medskip
\noindent\textbf{Part (2).} Let $Q_\omega := I - P_\omega$, define $Z_\omega f := P_\omega (X + i Y) f$ and $Z_\omega^\dagger f := P_\omega (X - i Y) f$ on $\mathcal{D}_\omega := \operatorname{Ran}(P_\omega) \cap \operatorname{Dom}(X) \cap \operatorname{Dom}(Y)$, and assume $\mathbb{E}_0[\operatorname{Var}_{f_0}(X) + \operatorname{Var}_{f_0}(Y)] < \infty$. Let $\Pi_x$ ($x \in \mathbb{Z}^2$) denote the orthogonal projection onto site $x$ (for $G = \mathbb{Z}^2$) or onto the unit cell $[0, 1)^2 + x$ (for $G = \mathbb{R}^2$). Applying $\mathbb{Z}^2$-Mass Transport to the nonnegative cell-to-Wannier kernel $K_\omega^0(x, k) := \|\Pi_x f_k(\omega)\|^2$ yields $\lambda := \mathbb{E}[\Phi([0, 1)^2 \times \mathbb{P}(\mathcal{H}))] = \mathbb{E}[\operatorname{Tr}(\Pi_0 P_\omega \Pi_0)] = \mathcal{T}(P_\omega)$. Because $c_1(P) \ne 0$, $P_\omega$ cannot vanish almost surely, so $\lambda > 0$; moreover $\lambda \le M < \infty$ on $\mathbb{Z}^2$, while $\lambda = \mathbb{E}[\operatorname{Tr}(\Pi_{[0,1)^2} P_\omega \Pi_{[0,1)^2})] < \infty$ by hypothesis in the continuum. By Campbell--Mecke, $f_k(\omega) \in \mathcal{D}_\omega$ for every $k$ simultaneously almost surely.

For $k \ne \ell$, define the nonnegative $G$-covariant transition weight
\[
  W_\omega(k \to \ell) := |\langle f_\ell(\omega), Z_\omega f_k(\omega)\rangle|^2 = |\langle f_\ell(\omega), (X + iY) f_k(\omega)\rangle|^2 \ge 0.
\]
Because $U(u)^\dagger(X + iY)U(u) = X + iY + (u_1 + i u_2)I$ and $\langle f_\ell, f_k\rangle = 0$, $W_\omega$ is $G$-shift-invariant. Since $\{f_\ell(\omega)\}$ is an orthonormal basis of $\operatorname{Ran}(P_\omega)$,
\[
  \sum_{\ell \ne k} W_\omega(k \to \ell) = \|(Z_\omega - z_k P_\omega) f_k\|^2
  \le \|(X + iY - z_k) f_k\|^2 = \operatorname{Var}_{f_k}(X) + \operatorname{Var}_{f_k}(Y),
\]
which is $\mathbb{P}_0$-integrable. To evaluate the incoming flux without applying unbounded $X, Y$ outside their domains, we establish the exact quadratic-form identity on $\mathcal{D}_\omega$: for every $f \in \mathcal{D}_\omega$, the orthogonal decomposition $Z_\omega f = (X + iY) f - Q_\omega(X + iY) f$ (and similarly for $Z_\omega^\dagger f$) together with the commuting-position identity $\|(X + iY) f\|^2 = \|X f\|^2 + \|Y f\|^2 = \|(X - iY) f\|^2$ yields
\begin{align*}
  \|Z_\omega^\dagger f\|^2 - \|Z_\omega f\|^2
  &= \|Q_\omega(X + iY) f\|^2 - \|Q_\omega(X - iY) f\|^2 \\
  &= \|Q_\omega([P_\omega, X] + i[P_\omega, Y]) f\|^2 - \|Q_\omega([P_\omega, X] - i[P_\omega, Y]) f\|^2 \\
  &= 2i\,\bigl\langle f,\; \bigl([P_\omega, X]^\dagger Q_\omega [P_\omega, Y] - [P_\omega, Y]^\dagger Q_\omega [P_\omega, X]\bigr) f\bigr\rangle
   = \langle f, A_\omega f\rangle,
\end{align*}
where we used $Q_\omega X P_\omega = -Q_\omega[P_\omega, X]P_\omega$, $[P_\omega, X]^\dagger = -[P_\omega, X]$, and $P_\omega[P_\omega, X]Q_\omega[P_\omega, Y]P_\omega = P_\omega[P_\omega, X][P_\omega, Y]P_\omega$, and where
\[
  A_\omega := -2i\, P_\omega\bigl[[P_\omega, X], [P_\omega, Y]\bigr] P_\omega
\]
(formally $[Z_\omega, Z_\omega^\dagger] = -2i[P_\omega X P_\omega, P_\omega Y P_\omega]$) is bounded, self-adjoint, and $G$-covariant, with $\|A_\omega\|_{\mathrm{op}} \le 4\|[P_\omega, X]\|_{\mathrm{op}}\|[P_\omega, Y]\|_{\mathrm{op}} \in L^\infty(\mathbb{P})$. Since $\langle f_k, Z_\omega f_k\rangle = z_k$, we obtain $\sum_{\ell \ne k} W_\omega(\ell \to k) = \|(Z_\omega^\dagger - \bar z_k P_\omega) f_k\|^2 = \sum_{\ell \ne k} W_\omega(k \to \ell) + \langle f_k, A_\omega f_k\rangle$, which is $\mathbb{P}_0$-integrable. Applying Campbell--Mecke Mass Transport on $\mathbb{Z}^2$ (tagging each state $k$ to the fundamental cell $\lfloor z_k\rfloor \in \mathbb{Z}^2$ containing its center $z_k$, which is invariant under $\mathbb{Z}^2 \subseteq G$) forces $\lambda\,\mathbb{E}_0[\langle f_0, A_\omega f_0\rangle] = 0$. On the other hand, splitting $A_\omega = A_\omega^+ - A_\omega^-$ ($A_\omega^\pm \ge 0$, bounded covariant) and applying $\mathbb{Z}^2$-Mass Transport to the nonnegative cell-to-Wannier kernels $K_\omega^\pm(x, k) := \|\Pi_x (A_\omega^\pm)^{1/2} f_k(\omega)\|^2$ gives $\lambda\,\mathbb{E}_0[\langle f_0, A_\omega^\pm f_0\rangle] = \mathbb{E}[\operatorname{Tr}(\Pi_0 A_\omega^\pm \Pi_0)] = \mathcal{T}(A_\omega^\pm) < \infty$ (since $0 \le A_\omega^\pm \le \|A_\omega\|_{\mathrm{op}} P_\omega$), hence
\[
  \lambda\,\mathbb{E}_0[\langle f_0, A_\omega f_0\rangle]
  = \mathcal{T}(A_\omega)
  = -2i\,\mathcal{T}\Bigl(P_\omega\bigl[[P_\omega, X], [P_\omega, Y]\bigr] P_\omega\Bigr)
  = -\frac{c_1(P)}{\pi} \ne 0,
\]
a contradiction.
\end{proof}

\begin{remark}[Exact Subspace Leakage Identity and Why Bourgain Fails on Compact Spaces]\label{rem:bourgain}
On any finite-dimensional subspace $\mathcal{S} \subset \operatorname{Dom}(a)$ with orthogonal projector $P_{\mathcal{S}}$ and orthonormal basis $\{w_m\}_{m=1}^d$, Parseval's identity gives the exact decomposition
\begin{equation}\label{eq:leakage}
  \sum_{m=1}^d E(w_m)
  = \operatorname{Tr}\!\bigl(P_{\mathcal{S}} a^\dagger (I - P_{\mathcal{S}}) a P_{\mathcal{S}}\bigr)
  + \sum_{m \ne r} |\langle w_r, a w_m\rangle|^2.
\end{equation}
To dilute one high-variance state $\psi$ ($E(\psi) = V$) into $K - 1$ distant coherent states at centers $z_2, \dots, z_K$ via $W \in U(K)$, Bourgain~\cite{Bourgain1988} spreads the \emph{maximum} variance $\sup_m E(b_m) \le \varepsilon$ by keeping $|W_{1m}|^2 \lesssim \varepsilon / |z_m|^2$, which succeeds on infinite $\mathbb{R}^2$ because $\int_{R_0}^{R_{\max}} (\varepsilon / r^2) r\,dr = \varepsilon\ln(R_{\max}/R_0)$ reaches $1$ at $R_{\max} \sim R_0 e^{C/\varepsilon}$ (while failing for moments $2s > 2d$ since $\int^\infty r^{2d-1-2s}\,dr < \infty$). However,~\eqref{eq:leakage} shows that the mixing unitary $W$ leaves the first term invariant and strictly increases the total sum $\sum_m E(b_m)$: on a compact space $S^2_j$, there is no uncounted reservoir at infinity.
\end{remark}

\section{Qualitative Contraction Divergence on Fuzzy Spheres}\label{sec:divergence}
We first establish $\lim_{n \to \infty} \min_U C_j(U) = +\infty$ via the $\mathrm{SU}(2) \to \mathrm{HW}(1)$ tangent contraction limit, because the identical tightness-and-stationarity architecture generalizes directly to $\mathbb{CP}^k$ in Section~\ref{sec:universal}; Sections~\ref{sec:quant} and~\ref{sec:sphere-upper} then give direct, compactness-free proofs of the sharp two-sided bounds~\eqref{eq:sph-exact-two-sided}--\eqref{eq:quant-lb}. Suppose for contradiction that along a subsequence $j \to \infty$, there exist orthonormal bases $\{v_i^{(j)}\}_{i=1}^n$ with $C_j \le C < \infty$. Independently for each $j$, apply a common Haar-random rotation $R \in \mathrm{SU}(2)$, write $\tilde v_i = R v_i^{(j)}$ in the north-pole Dicke basis $e_q = |j, j-q\rangle$ ($q = 0, \dots, 2j$), and zero-pad into $\ell^2(\mathbb{N}_0)$. Set $N_j = j - J_z$, $m_i = j - (R s_i)_z = \langle \tilde v_i, N_j \tilde v_i\rangle$, and $A_j = J_+/\sqrt{2j}$. Sort the rotated basis by nondecreasing $m_1^{(j)} \le \dots \le m_n^{(j)}$, breaking ties deterministically by the original index $i$, and pad $(\tilde v_k^{(j)}, m_k^{(j)}) := (0, +\infty)$ for $k > n$ inside the Polish product space $\bigl(\ell^2(\mathbb{N}_0) \times [0, \infty]\bigr)^{\mathbb{N}}$.

\begin{lemma}[Random-Pole Moment Identity, Tail Bound, and Index Tightness]\label{lem:moment}
For every fixed $q \in \mathbb{N}_0$ with $2j \ge q$,
\[
  \mathbb{E}_R \sum_{i=1}^n |\tilde v_i(q)|^2 m_i = q + \frac{j - q}{j + 1} C_j.
\]
Consequently, sorting by nondecreasing $m_1^{(j)} \le \dots \le m_n^{(j)}$ yields both the uniform completeness tail $\mathbb{E}_R \sum_{k > K} |\tilde v_k(q)|^2 \le 2(q + C)/K$ and uniform first-moment tightness for every fixed index $k \ge 1$:
\[
  \sup_{2j \ge k - 1} \mathbb{E}_R\bigl[m_k^{(j)}\bigr] \le \frac{k(k-1)}{2} + k C < \infty.
\]
\end{lemma}
\begin{proof}
By $\mathrm{SO}(3)$ covariance of $\mathrm{End}(V_j)$ (multiplicity-one spin-$1$ irrep), $\mathbb{E}_R[R^\dagger |e_q\rangle\langle e_q| R] = I/n$ and $\mathbb{E}_R[(R^\dagger e_z)\, R^\dagger |e_q\rangle\langle e_q| R] = \frac{j - q}{n j(j+1)} J$. Dotting with $s_i$ and summing over $i = 1, \dots, n$ yields $j - \frac{j-q}{nj(j+1)}\sum_i |s_i|^2 = q + \frac{j-q}{j+1} C_j$. By Ky Fan's variational principle, $m_k^{(j)} \ge (k-1)/2$, giving the Markov tail $2(q + C)/K$. Letting $P_{<k} = \sum_{q=0}^{k-1} |e_q\rangle\langle e_q|$, we have $\sum_{i \ge k}\sum_{q=0}^{k-1} |\tilde v_i(q)|^2 = k - \sum_{i < k} \|P_{<k}\tilde v_i\|^2 \ge 1$ pointwise, so $m_k^{(j)} \le \sum_{q=0}^{k-1}\sum_{i=1}^n |\tilde v_i(q)|^2 m_i^{(j)}$, whose expectation is at most $\sum_{q=0}^{k-1}(q + C) = \frac{k(k-1)}{2} + k C$.
\end{proof}

\begin{lemma}[$\mathrm{SU}(2) \to \text{Heisenberg--Weyl}$ Contraction]\label{lem:contraction}
For any $c \in \mathbb{C}$, set $R_c^{(j)} := \exp\bigl(\frac{1}{\sqrt{2j}}(c J_- - \bar c J_+)\bigr) \in \mathrm{SU}(2)$, acting as the identity on $\operatorname{span}\{e_q : q > 2j\}$. Then $R_c^{(j)} \to D(c) = \exp(c a^\dagger - \bar c a)$ in the strong operator topology on $\ell^2(\mathbb{N}_0)$ as $j \to \infty$. Moreover, for every sequence $u^{(j)} \to u$ strongly in $\ell^2(\mathbb{N}_0)$ with $\sup_j m(u^{(j)}) < \infty$, we have $u \in \operatorname{Dom}(a)$,
\[
  \alpha_j(u^{(j)}) := \langle u^{(j)}, A_j u^{(j)}\rangle \longrightarrow \langle u, a u\rangle = \alpha(u),
  \qquad 2 E(u) \le \liminf_{j \to \infty} \bigl(j - |s(u^{(j)})|^2 / j\bigr).
\]
\end{lemma}
\begin{proof}
On the common core $\mathcal{D}_0 = \operatorname{span}\{e_q : q \in \mathbb{N}_0\}$, $A_j e_q = \sqrt{q(1 - (q-1)/(2j))}\, e_{q-1} \to a e_q$ and $A_j^\dagger e_q \to a^\dagger e_q$, with uniform analytic-vector bounds $\|(\frac{1}{\sqrt{2j}}(c J_- - \bar c J_+))^r e_q\| \le (2|c|)^r \sqrt{(q+r)!/q!}$, so $R_c^{(j)} \to D(c)$ strongly by Nelson's theorem. By Fatou's lemma in $q$, $\sum_q q|u(q)|^2 \le \liminf_j m(u^{(j)}) < \infty$, so $u \in \operatorname{Dom}(a)$. Next, $\|A_j u^{(j)}\|^2 \le m(u^{(j)})$ is uniformly bounded, so $A_j u^{(j)} \rightharpoonup a u$ weakly, giving $\alpha_j(u^{(j)}) \to \alpha(u)$ and $\|a u\|^2 \le \liminf \|A_j u^{(j)}\|^2 \le \liminf m(u^{(j)})$. Using the exact identity $j - |s|^2/j = 2(m - |\alpha_j|^2) - m^2/j$ and $m(u^{(j)})^2 / j \to 0$ yields $2 E(u) \le \liminf_j (j - |s(u^{(j)})|^2 / j)$.
\end{proof}

\begin{proof}[Proof of the Qualitative Divergence $\min_{U \in U(n)} C_j(U) \to +\infty$]
For each fixed $k \ge 1$ and $\eta > 0$, the set $\{u \in \ell^2(\mathbb{N}_0) : \|u\|_2 \le 1,\ \sum_{q \ge 0} q|u(q)|^2 \le M_\eta\}$ is compact in the \emph{strong} $\ell^2(\mathbb{N}_0)$ norm topology (by the uniform tail $\sum_{q > Q} |u(q)|^2 \le M_\eta/(Q+1)$). By Lemma~\ref{lem:moment}, the law of $\{(\tilde v_k^{(j)}, m_k^{(j)})\}_{k \ge 1}$ is tight on the Polish space $(\ell^2(\mathbb{N}_0) \times [0, \infty])^{\mathbb{N}}$. Passing to a subsequential Skorokhod representation yields a.s.\ strong limits $\tilde v_k^{(j)} \to f_k$ in $\ell^2(\mathbb{N}_0)$ and $m_k^{(j)} \to m_k < \infty$ for every $k \ge 1$, giving an a.s.\ complete orthonormal basis $\{f_k\}_{k \ge 1}$ with $f_k \in \operatorname{Dom}(a)$ for all $k$ simultaneously a.s. Define the unmarked projective process $\Xi := \sum_{k \ge 1} \delta_{[f_k]}$ and push forward via the Borel map $[f] \mapsto (\alpha(f), [f])$ on $\mathbb{P}(\operatorname{Dom}(a))$ to obtain $\Phi_\infty := \sum_{k \ge 1} \delta_{(\alpha(f_k), [f_k])}$.

\begin{enumerate}
  \item \emph{Strict Heisenberg--Weyl stationarity:} Fix a countable dense set $\{\psi_r\}_{r \ge 1}$ of unit vectors in $\mathcal{D}_0$ containing the orthonormal basis $\{e_q\}_{q \ge 0}$, and associate to any complete orthonormal basis $\{f_k\}_{k \ge 1}$ of $\ell^2(\mathbb{N}_0)$ the sequence of random Borel probability measures
  \[
    \nu_r(\Xi) := \sum_{k \ge 1} |\langle \psi_r, f_k\rangle|^2\,\delta_{[f_k]} \;\in\; \mathcal{P}\bigl(\mathbb{P}(\ell^2(\mathbb{N}_0))\bigr)
    \qquad (r \ge 1).
  \]
  Fix $c \in \mathbb{C}$, any indices $r_1, \dots, r_m$, and bounded continuous functions $g_1, \dots, g_m \in C_b(\mathbb{P}(\ell^2(\mathbb{N}_0)))$. By left-invariance $R_c^{(j)} R \stackrel{d}{=} R$, the finite-dimensional random vector $\bigl(\sum_{k=1}^n |\langle \psi_{r_s}, \tilde v_k^{(j)}\rangle|^2 g_s([\tilde v_k^{(j)}])\bigr)_{s=1}^m$ has the same joint law as its $R_c^{(j)}$-shifted counterpart $\bigl(\sum_{k=1}^n |\langle \psi_{r_s}, R_c^{(j)}\tilde v_k^{(j)}\rangle|^2 g_s([R_c^{(j)}\tilde v_k^{(j)}])\bigr)_{s=1}^m$. For every $r$, $\psi_r \in \mathcal{D}_0$ has a uniform $K$-tail $\mathbb{E}\sum_{k > K} |\langle \psi_r, \tilde v_k^{(j)}\rangle|^2 \to 0$ as $K \to \infty$ by Lemma~\ref{lem:moment}. Moreover, by Lemma~\ref{lem:contraction}, $(R_c^{(j)})^\dagger \psi_r = R_{-c}^{(j)}\psi_r \to D(-c)\psi_r$ strongly in $\ell^2(\mathbb{N}_0)$; approximating $D(-c)\psi_r$ within $\varepsilon$ by $\phi \in \mathcal{D}_0$ and using orthonormality of $\{\tilde v_k^{(j)}\}$ gives $\sum_{k > K} |\langle \psi_r, R_c^{(j)}\tilde v_k^{(j)}\rangle|^2 \le 2\sum_{k > K} |\langle \phi, \tilde v_k^{(j)}\rangle|^2 + 2\|R_{-c}^{(j)}\psi_r - \phi\|_2^2$, ensuring the shifted $K$-tail is also uniformly small in $L^1$. Letting $j \to \infty$, both vectors converge in $L^1$ to $\bigl(\int g_s\,d\nu_{r_s}(\Xi)\bigr)_{s=1}^m$ and $\bigl(\int g_s\,d\nu_{r_s}(D(c)_\# \Xi)\bigr)_{s=1}^m$ respectively. Since integrals against $C_b(\mathbb{P}(\ell^2(\mathbb{N}_0)))$ generate the Borel $\sigma$-algebra of the Polish space $\mathcal{P}(\mathbb{P}(\ell^2(\mathbb{N}_0)))$, the sequences $(\nu_r(\Xi))_{r \ge 1}$ and $(\nu_r(D(c)_\# \Xi))_{r \ge 1}$ have the same joint law in $\mathcal{P}(\mathbb{P}(\ell^2(\mathbb{N}_0)))^{\mathbb{N}}$. Restricting to the orthonormal subcollection $\{e_q\}_{q \ge 0} \subset \{\psi_r\}$, Parseval's identity $\sum_{q=0}^\infty |\langle e_q, f\rangle|^2 = \|f\|^2 = 1$ recovers $\Xi = \sum_{q=0}^\infty \nu_{e_q}(\Xi)$ measurably on every Borel set $A \subset \mathbb{P}(\ell^2(\mathbb{N}_0))$ (and likewise $D(c)_\# \Xi = \sum_{q=0}^\infty \nu_{e_q}(D(c)_\# \Xi)$). Thus $D(c)_\# \Xi \stackrel{d}{=} \Xi$, and equivariance $\alpha(D(c) f) = \alpha(f) + c$ makes $\Phi_\infty$ strictly stationary under $(z, [f]) \mapsto (z + c, [D(c) f])$, with intensity $\lambda = 1/\pi$ by Theorem~\ref{thm:stationary}(1).
  \item \emph{Finite Palm expectation via northern polar-cap filtering:} Fix any bounded open set $B \subset \mathbb{C}$ with $|B| > 0$, any integer $K \ge 1$, and $\varepsilon \in (0, 1/2)$. Set $e_i^{(j)} := j - |s_i|^2/j \ge 0$ ($\sum_{i=1}^n e_i^{(j)} = n(C_j - 1) \le n(C - 1)$). For each fixed $k \le K$, a.s.\ convergence $m_k^{(j)} \to m_k < \infty$ ensures $\sup_j m_k^{(j)}(\omega) < \infty$ pathwise and $\mathbf{1}_{\{m_k^{(j)} \le \varepsilon j\}} \to 1$ a.s., so Lemma~\ref{lem:contraction} yields $\alpha_j(\tilde v_k^{(j)}) \to \alpha(f_k)$ a.s., and openness of $B$ gives $\mathbf{1}_B(\alpha(f_k)) \le \liminf_j \mathbf{1}_B(\alpha_j(\tilde v_k^{(j)}))$. By Fatou's lemma and Lemma~\ref{lem:contraction},
  \[
    2\,\mathbb{E}\!\sum_{k=1}^K \mathbf{1}_B(\alpha(f_k))\,E(f_k)
    \;\le\; \liminf_{j \to \infty} \mathbb{E}_R\!\sum_{i=1}^n \mathbf{1}_{\{(R s_i)_z \ge (1-\varepsilon) j\}}\,\mathbf{1}_B(\alpha_j(R v_i^{(j)}))\,e_i^{(j)}.
  \]
  For each $i$ with $r_i = |s_i| \ge (1 - \varepsilon) j$ (smaller $r_i$ contribute $0$), the northern-hemisphere projection $z = ((R s_i)_x + i(R s_i)_y)/\sqrt{2j}$ has 2D Haar density $\rho_{i,+}^{(j)}(z) = \frac{j}{2\pi r_i \sqrt{r_i^2 - 2j|z|^2}} \le \frac{1}{2\pi(1-\varepsilon)^2 j}$ on $\{(R s_i)_z \ge (1-\varepsilon)j\}$. Integrating over $B$ and summing over $i = 1, \dots, n$ bounds the expectation by $\frac{|B|(2j+1)(C-1)}{2\pi(1-\varepsilon)^2 j}$. Letting $j \to \infty$, then $K \to \infty$ (Monotone Convergence), then $\varepsilon \downarrow 0$ gives $2\lambda |B|\,\mathbb{E}_0[E(f_0)] \le \frac{|B|}{\pi}(C-1) = \lambda |B|(C-1)$, so $\mathbb{E}_0[E(f_0)] \le (C-1)/2 < \infty$, contradicting Theorem~\ref{thm:stationary}(1). \qedhere
\end{enumerate}
\end{proof}

\section{Uncompressed Single-Channel Schur--Bott Core and Sharp Spherical Lower Bound}\label{sec:quant}

\subsection{Proof of Theorem~\ref{thm:macro}}
\begin{proof}[Proof of Theorem~\ref{thm:macro}]
\textbf{Part (1).} Write $\langle v_i, J v_k\rangle = u + i v$ ($u, v \in \mathbb{R}^3$). Rotating into the $R$-frame gives $F_{ik}(R) = (R e_z) \cdot F^*_{ik}$, where $F^*_{ik} = -\frac{2}{j}(u \times v)$ is antisymmetric, $\mathrm{SO}(3)$-covariant, and satisfies $\sum_{k \ne i} F^*_{ik} = s_i/j$ and $\sum_{i \ne k} |F^*_{ik}| \le n C_j$ (indeed $|u \times v| \le \frac{1}{2}(|u|^2 + |v|^2)$). Without cutoff, $\sum_k F_{ik}(R) = 1 - m_i(R)/j$, so Lemma~\ref{lem:moment} at $q = 0$ gives $\mathbb{E}_R \sum_{i,k} p_i(R) F_{ik}(R) = 1 - \frac{C_j}{j+1}$. On $D_{ik} \le L$, antisymmetry of $F^*_{ik}$ and $\mathbb{E}_R[p_i(R) R e_z] = s_i / [n(j+1)]$ yield
\[
  \left|\mathbb{E}_R \sum_{D_{ik} \le L} p_i(R) F_{ik}(R)\right|
  = \left|\frac{\sum_{D_{ik} \le L} (s_i - s_k) \cdot F^*_{ik}}{2 n (j+1)}\right|
  \le \frac{\sqrt{2 j L}}{2 n (j+1)}\sum_{i \ne k} |F^*_{ik}|
  \le C_j \frac{\sqrt{2 j L}}{2(j+1)},
\]
since $|s_i - s_k|^2 \le 2 j D_{ik} \le 2 j L$. Subtracting from $1 - C_j/(j+1)$ proves Part~(1).

\medskip
\noindent\textbf{Part (2).} Consider the Bott--Dirac operator $H_J = \sum_{a=1}^3 \sigma_a \otimes \tilde J_a = H_D + H_R$ on $\mathbb{C}^2 \otimes \mathbb{C}^n$, where $H_D = \sum_a \sigma_a \otimes D_a$ and $H_R = \sum_a \sigma_a \otimes R_a$. By $\mathrm{SU}(2)$ Clebsch--Gordan decomposition $\frac{1}{2} \otimes j = (j + \frac{1}{2}) \oplus (j - \frac{1}{2})$, $\operatorname{Spec}(H_J)$ consists of $+j$ with multiplicity $n + 1$ and $-(j+1)$ with multiplicity $n - 1$. Meanwhile $H_D = \bigoplus_{i=1}^n (s_i \cdot \sigma)$ has eigenvalues $\{+|s_i|, -|s_i|\}_{i=1}^n$, so its $(n+1)$-st largest eigenvalue is $-\min_i |s_i|$. Weyl's eigenvalue inequality at index $n + 1$ yields $j - (-\min_i |s_i|) \le \|H_J - H_D\|_{\mathrm{op}} = \|H_R\|_{\mathrm{op}}$, and $\|\sigma_a \otimes R_a\|_{\mathrm{op}} = \|R_a\|_{\mathrm{op}}$ gives $\max_a \|R_a\|_{\mathrm{op}} \ge (j + \min_i |s_i|)/3$.
\end{proof}

\subsection{Abstract uncompressed single-spinor-channel Schur--Bott obstruction}
We now develop the sharp lower-bound engine used uniformly on both $S^2_j$ and $\mathbb{T}^2_N$. Let $(X, d_X, \mu)$ be a compact metric probability-scaled measure space ($X = S^2$ with chord distance and $d\mu = \frac{n}{4\pi}d\Omega$, or $X = \mathbb{T}^2$ with flat distance $d_{\mathbb{T}^2}$ and $d\mu = N\,dx\,dy$), and let $W : \mathbb{C}^D \to L^2(X, \mu)$ be an isometry ($W^\dagger W = I_D$) given by a coherent-state frame $(W u)(x) = \langle x | u\rangle$ with reproducing kernel $K(x, y) := \langle x | y\rangle$ and orthogonal projection $P_{\mathrm{coh}} := W W^\dagger$. Set $\mathcal{W} := I_2 \otimes W : \mathbb{C}^2 \otimes \mathbb{C}^D \to L^2(X, \mu; \mathbb{C}^2)$ and $\mathcal{P}_{\mathrm{coh}} := \mathcal{W}\mathcal{W}^\dagger = I_2 \otimes P_{\mathrm{coh}}$. For any bounded measurable map $f : X \to S^2$, define the self-adjoint involution $F := M_{\sigma \cdot f}$ on $L^2(X, \mu; \mathbb{C}^2)$ ($F^2 = I$) and its Berezin--Toeplitz Bott operator
\[
  H_{\mathrm{BT}}^{(f)} := \mathcal{W}^\dagger F \mathcal{W} = \sum_{a=1}^3 \sigma_a \otimes T_{f_a},
  \qquad T_{f_a} := W^\dagger M_{f_a} W.
\]

\begin{lemma}[Exact Toeplitz Defect Identity]\label{lem:Fop}
Set $F_{\mathrm{op}} := (I - \mathcal{P}_{\mathrm{coh}}) F \mathcal{W}$. Then
\[
  I_{2D} - \bigl(H_{\mathrm{BT}}^{(f)}\bigr)^2 = F_{\mathrm{op}}^\dagger F_{\mathrm{op}} \;\ge\; 0.
\]
Moreover, if $f : X \to S^2$ is $L$-Lipschitz ($|f(x) - f(y)| \le L\,d_X(x, y)$), then
\[
  \delta(f) := \bigl\|I_{2D} - \bigl(H_{\mathrm{BT}}^{(f)}\bigr)^2\bigr\|_{\mathrm{op}}
  = \|F_{\mathrm{op}}\|_{\mathrm{op}}^2
  \;\le\; L^2 S_D^2,
  \qquad
  S_D := \sup_{x \in X}\int_X d_X(x, y)\,|K(x, y)|\,d\mu(y).
\]
\end{lemma}
\begin{proof}
Since $F^2 = I$ and $I - \mathcal{P}_{\mathrm{coh}}$ is an orthogonal projection,
\[
  I_{2D} - \bigl(H_{\mathrm{BT}}^{(f)}\bigr)^2
  = \mathcal{W}^\dagger F^2 \mathcal{W} - \mathcal{W}^\dagger F \mathcal{P}_{\mathrm{coh}} F \mathcal{W}
  = \mathcal{W}^\dagger F (I - \mathcal{P}_{\mathrm{coh}}) F \mathcal{W}
  = F_{\mathrm{op}}^\dagger F_{\mathrm{op}}.
\]
For any unit $\xi \in \mathbb{C}^2 \otimes \mathbb{C}^D$, set $\Psi := \mathcal{W}\xi \in \operatorname{Ran}(\mathcal{P}_{\mathrm{coh}})$ ($\|\Psi\|_{L^2} = 1$). Because $\Psi(x) = \int_X K(x, y)\Psi(y)\,d\mu(y)$, we have
\[
  (F_{\mathrm{op}}\xi)(x)
  = \int_X K(x, y)\bigl[\sigma \cdot (f(x) - f(y))\bigr]\Psi(y)\,d\mu(y).
\]
For every $v \in \mathbb{R}^3$, $(\sigma\cdot v)^2 = |v|^2 I_2$, hence $\|(\sigma\cdot v)\psi\|_{\mathbb{C}^2} = |v|\,\|\psi\|_{\mathbb{C}^2}$ with no dimensional factor. Therefore $\|(F_{\mathrm{op}}\xi)(x)\|_{\mathbb{C}^2} \le L \int_X |K(x, y)|\,d_X(x, y)\,\|\Psi(y)\|_{\mathbb{C}^2}\,d\mu(y)$, and Schur's test on the symmetric kernel $|K(x, y)|\,d_X(x, y)$ yields $\|F_{\mathrm{op}}\xi\|_{L^2} \le L S_D \|\xi\|$.
\end{proof}

Now fix an orthonormal basis $\{v_i\}_{i=1}^D$ of $\mathbb{C}^D$ and any assignment of unit vectors $p_1, \dots, p_D \in S^2$ (taken below as $p_i = f(x_i)$ for chosen centers $x_i \in X$). Set $G := \sum_{i=1}^D (\sigma\cdot p_i) \otimes |v_i\rangle\langle v_i|$ on $\mathbb{C}^2 \otimes \mathbb{C}^D$ ($G^2 = I_{2D}$, $\operatorname{rank} P_\pm(G) = D$), where $P_\pm(F) := \frac{I \pm F}{2}$ and $P_\pm(G) := \frac{I \pm G}{2}$, and define the \emph{uncompressed single-spinor-channel operator}
\[
  B := P_+(F)\,\mathcal{W}\,P_-(G) : \mathbb{C}^2 \otimes \mathbb{C}^D \longrightarrow L^2(X, \mu; \mathbb{C}^2).
\]

\begin{lemma}[Single Uncompressed Spinor Channel]\label{lem:single-channel}
Suppose $\delta \in [0, 1)$, $(H_{\mathrm{BT}}^{(f)})^2 \ge (1 - \delta) I_{2D}$, and $\operatorname{rank}\mathbf{1}_{(0, \infty)}(H_{\mathrm{BT}}^{(f)}) \ge D + 1$. Then
\[
  \|B\|_{\mathrm{op}}^2 \;\ge\; \frac{1 + \sqrt{1 - \delta}}{2}.
\]
\end{lemma}
\begin{proof}
Since $\operatorname{rank}\mathbf{1}_{(0,\infty)}(H_{\mathrm{BT}}^{(f)}) + \operatorname{rank} P_-(G) \ge (D + 1) + D = 2D + 1 > 2D$, there exists a unit vector $\xi \in \operatorname{Ran}(\mathbf{1}_{(0,\infty)}(H_{\mathrm{BT}}^{(f)})) \cap \operatorname{Ran}(P_-(G))$. Because $H_{\mathrm{BT}}^{(f)}$ is invertible with positive eigenvalues $\ge \sqrt{1 - \delta}$, $P_-(G)\xi = \xi$, and $\mathcal{W}$ is an isometry,
\[
  \|B\|_{\mathrm{op}}^2 \;\ge\; \|B\xi\|^2
  = \langle \mathcal{W}\xi,\, P_+(F)\mathcal{W}\xi\rangle
  = \frac{1 + \langle \xi, H_{\mathrm{BT}}^{(f)}\xi\rangle}{2}
  \;\ge\; \frac{1 + \sqrt{1 - \delta}}{2}. \qedhere
\]
\end{proof}

To isolate the short-range part of $B$ with exact operator norm $\le \frac{1}{2}$, fix the explicit Borel measurable lift $g : S^2 \to \mathrm{SU}(2)$ defined by
\[
  g(w) := \frac{1}{\sqrt{2(1 + w_3)}}
  \begin{pmatrix} 1 + w_3 & -(w_1 - i w_2) \\ w_1 + i w_2 & 1 + w_3 \end{pmatrix}
  \quad (w \ne (0,0,-1)),
  \qquad
  g(0, 0, -1) := \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}.
\]
Direct multiplication verifies $g(w) \in \mathrm{SU}(2)$ and $g(w)\sigma_z g(w)^\dagger = \sigma\cdot w$ for every $w \in S^2$. Conjugating $B$ by the unitaries $(U_F\Psi)(x) := g(f(x))^\dagger \Psi(x)$ on $L^2(X, \mu; \mathbb{C}^2)$ and $U_G := \sum_{i=1}^D g(p_i)^\dagger \otimes |v_i\rangle\langle v_i|$ on $\mathbb{C}^2 \otimes \mathbb{C}^D$ reduces $B$ to a single scalar block $\widetilde B : \mathbb{C}^D \to L^2(X, \mu)$ with kernel
\[
  \widetilde B(x, i) = k_{12}(x, i)\,W_{xi}, \qquad
  k(x, i) := g(f(x))^\dagger g(p_i) \in \mathrm{SU}(2), \qquad
  W_{xi} := (W v_i)(x),
\]
where
\[
  s(x, i) := |k_{12}(x, i)|^2 = \operatorname{Tr}\bigl(P_+(f(x)) P_-(p_i)\bigr)
  = \frac{1 - f(x)\cdot p_i}{2} = \frac{|f(x) - p_i|^2}{4} \in [0, 1].
\]
Split $\widetilde B = \widetilde B_{\mathrm{short}} + \widetilde B_{\mathrm{long}}$ entrywise by setting
\[
  \widetilde B_{\mathrm{short}}(x, i) := \bigl(1 - \sqrt{s(x, i)}\bigr)\,k_{12}(x, i)\,W_{xi},
  \qquad
  \widetilde B_{\mathrm{long}}(x, i) := \sqrt{s(x, i)}\,k_{12}(x, i)\,W_{xi}.
\]

\begin{lemma}[Exact $\mathrm{SU}(2)$ Wigner--Jacobi Schur Multiplier Certificate]\label{lem:wigner-jacobi}
For every $f, W, \{v_i\}, \{p_i\}$ as above, $\|\widetilde B_{\mathrm{short}}\|_{\mathrm{op}} \le \frac{1}{2}$.
\end{lemma}
\begin{proof}
For each integer $\ell \ge 0$, let $\rho_{\ell+1/2}$ be the unitary spin-$(\ell + \frac{1}{2})$ representation of $\mathrm{SU}(2)$ on $\mathcal{H}_\ell := \operatorname{Sym}^{2\ell+1}(\mathbb{C}^2)$ acting by $(\rho_{\ell+1/2}(k) P)(z_1, z_2) := P((z_1, z_2)k)$ with orthonormal basis $e_m(z_1, z_2) := z_1^{\ell+1/2+m} z_2^{\ell+1/2-m} / \sqrt{(\ell+\frac{1}{2}+m)!(\ell+\frac{1}{2}-m)!}$ ($|m| \le \ell + \frac{1}{2}$). For $k = \left(\begin{smallmatrix} a & b \\ -\bar b & \bar a\end{smallmatrix}\right) \in \mathrm{SU}(2)$ with $b = k_{12}$ and $s = |b|^2 = 1 - |a|^2$, the weights $m = \pm \frac{1}{2}$ share the identical denominator $\sqrt{\ell!(\ell+1)!}$, so extracting the coefficient of $z_1^{\ell+1} z_2^\ell$ in $(a z_1 - \bar b z_2)^\ell (b z_1 + \bar a z_2)^{\ell+1}$ yields the exact Jacobi polynomial identity
\begin{equation}\label{eq:wigner-jacobi}
  \bigl\langle e_{+1/2},\, \rho_{\ell+1/2}(k) e_{-1/2}\bigr\rangle_{\mathcal{H}_\ell}
  = b \sum_{r=0}^\ell \binom{\ell}{r}\binom{\ell+1}{\ell-r}(-s)^r (1 - s)^{\ell-r}
  = k_{12}\,P_\ell^{(1,0)}(1 - 2s).
\end{equation}
On $[0, 1]$, the polynomials $P_\ell^{(1,0)}(1 - 2s)$ are orthogonal with respect to $s\,ds$ with norm $\int_0^1 s\,P_\ell^{(1,0)}(1-2s)^2\,ds = \frac{1}{2(\ell+1)}$ and Rodrigues formula $s\,P_\ell^{(1,0)}(1 - 2s) = \frac{1}{\ell!}\frac{d^\ell}{ds^\ell}[s^{\ell+1}(1 - s)^\ell]$. Integrating by parts $\ell$ times gives the exact expansion $1 - \sqrt{s} = \sum_{\ell=0}^\infty a_\ell P_\ell^{(1,0)}(1 - 2s)$ with
\[
  a_0 = \frac{1}{5}, \qquad
  a_\ell = \frac{12(\ell+1)}{(2\ell-1)(2\ell+1)(2\ell+3)(2\ell+5)}
         = \frac{3}{4}\!\left[\frac{1}{(2\ell-1)(2\ell+1)} - \frac{1}{(2\ell+3)(2\ell+5)}\right] > 0
\]
for all $\ell \ge 1$. Because $|P_\ell^{(1,0)}(1 - 2s)| \le \ell + 1$ on $[0, 1]$ and $a_\ell = O(\ell^{-3})$, the series converges absolutely and uniformly on $[0, 1]$ with telescoping sum
\[
  \sum_{\ell=0}^\infty a_\ell = \frac{1}{5} + \frac{3}{4}\!\left(\frac{1}{3} + \frac{1}{15}\right) = \frac{1}{2}.
\]
For each $\ell \ge 0$, define the unit feature vectors $\Psi_\ell(x) := \rho_{\ell+1/2}(g(f(x))) e_{+1/2} \in \mathcal{H}_\ell$ and $\Phi_\ell(i) := \rho_{\ell+1/2}(g(p_i)) e_{-1/2} \in \mathcal{H}_\ell$. By unitarity of $\rho_{\ell+1/2}$ and~\eqref{eq:wigner-jacobi}, the kernel $M_\ell(x, i) := k_{12}(x, i) P_\ell^{(1,0)}(1 - 2s(x, i)) W_{xi}$ factors as $\langle \Psi_\ell(x), \Phi_\ell(i)\rangle_{\mathcal{H}_\ell}\,W_{xi}$. Choosing any orthonormal basis $\{u_\alpha\}_{\alpha=1}^{2\ell+2}$ of $\mathcal{H}_\ell$, for any unit $\phi \in L^2(X, \mu)$ and unit $c \in \mathbb{C}^D$, setting $\phi_\alpha(x) := \phi(x)\langle u_\alpha, \Psi_\ell(x)\rangle$ and $(c_\alpha)_i := \langle u_\alpha, \Phi_\ell(i)\rangle c_i$ gives (since $\|W\|_{\mathrm{op}} = 1$)
\[
  |\langle \phi, M_\ell c\rangle|
  = \left|\sum_{\alpha=1}^{2\ell+2} \langle \phi_\alpha, W c_\alpha\rangle\right|
  \le \left(\sum_\alpha \|\phi_\alpha\|_{L^2}^2\right)^{1/2}\left(\sum_\alpha \|c_\alpha\|_{\mathbb{C}^D}^2\right)^{1/2}
  = \|\phi\|_{L^2}\,\|c\|_{\mathbb{C}^D} = 1,
\]
using Parseval's identity in $\mathcal{H}_\ell$ and $\|\Psi_\ell(x)\| = \|\Phi_\ell(i)\| = 1$. Hence $\|M_\ell\|_{\mathrm{op}} \le 1$, and summing $\widetilde B_{\mathrm{short}} = \sum_{\ell=0}^\infty a_\ell M_\ell$ yields $\|\widetilde B_{\mathrm{short}}\|_{\mathrm{op}} \le \sum_{\ell=0}^\infty a_\ell = \frac{1}{2}$.
\end{proof}

\begin{remark}[Fixed-Budget Optimality of $h(s) = \sqrt{s}$]\label{rem:dual-opt}
Integrating by parts $\ell$ times via Rodrigues' formula shows $\int_0^1 s^{-1/2} P_\ell^{(1,0)}(1 - 2s)\,ds = 2$ for \emph{every} $\ell \ge 0$. Consequently, for any measurable split $1 - h(s) = \sum_{\ell=0}^\infty b_\ell P_\ell^{(1,0)}(1 - 2s)$ with prescribed $\ell^1$ Schur-multiplier budget $\sum_{\ell=0}^\infty |b_\ell| = A \le 1$, Cauchy--Schwarz yields $\int_0^1 \frac{|h(s)|^2}{s}\,ds \ge \bigl(\int_0^1 \frac{|h(s)|}{\sqrt{s}}\,ds\bigr)^2 \ge 4(1 - A)^2$; at the fixed budget $A = \frac{1}{2}$, equality holds almost everywhere uniquely at $h(s) = \sqrt{s}$ (while varying $A \in [\frac{1}{2}, 1]$ admits the rescaled family $h(s) = 2(1-A)\sqrt{s}$).
\end{remark}

\begin{proposition}[Uncompressed Fourth-Moment Obstruction and Exact Scale Penalty]\label{prop:fourth-moment}
Under the hypotheses of Lemma~\ref{lem:single-channel} with $\delta \in [0, 1)$, set $t(\delta) := \sqrt{\frac{1 + \sqrt{1 - \delta}}{2}} \in (\frac{1}{\sqrt{2}}, 1]$. Then
\begin{equation}\label{eq:fourth-moment}
  \sum_{i=1}^D \int_X s(x, i)^2\,|W_{xi}|^2\,d\mu(x)
  \;=\; \|\widetilde B_{\mathrm{long}}\|_F^2
  \;\ge\; \|\widetilde B_{\mathrm{long}}\|_{\mathrm{op}}^2
  \;\ge\; \left(t(\delta) - \frac{1}{2}\right)^2.
\end{equation}
Moreover, the nonnegative spectral-gap penalty $\psi(\delta) := \frac{1}{4} - (t(\delta) - \frac{1}{2})^2$ obeys the exact multiplicative identity $\psi(\delta) = \frac{\delta}{4 t(\delta)(1 + t(\delta))}$ for all $\delta \in [0, 1]$ and integrates exactly to
\begin{equation}\label{eq:J-integral}
  2\int_0^1 \frac{\psi(\delta)}{\delta}\,d\delta
  = 4\!\left[\ln\frac{2}{1 + 1/\sqrt{2}} - \left(1 - \frac{1}{\sqrt{2}}\right)^2\right] = J = 0.29024298\dots
\end{equation}
\end{proposition}
\begin{proof}
Since $U_F$ and $U_G$ are unitary, Lemmas~\ref{lem:single-channel} and~\ref{lem:wigner-jacobi} give $\|\widetilde B_{\mathrm{long}}\|_{\mathrm{op}} \ge \|B\|_{\mathrm{op}} - \|\widetilde B_{\mathrm{short}}\|_{\mathrm{op}} \ge t(\delta) - \frac{1}{2} > 0$. Because the domain $\mathbb{C}^D$ is finite-dimensional, $\|\widetilde B_{\mathrm{long}}\|_{\mathrm{op}}^2 \le \|\widetilde B_{\mathrm{long}}\|_F^2 = \sum_{i=1}^D \int_X |\sqrt{s(x,i)}\,k_{12}(x,i) W_{xi}|^2\,d\mu(x) = \sum_{i=1}^D \int_X s(x, i)^2\,|W_{xi}|^2\,d\mu(x)$ (since $|k_{12}|^2 = s$). Next, $\delta = 4 t^2(1 - t^2)$ yields $\psi(\delta) = t(1 - t) = \frac{\delta}{4 t(1 + t)}$ for all $t \in [\frac{1}{\sqrt{2}}, 1]$. Substituting $\delta = 4 t^2(1 - t^2)$ ($d\delta = -8 t(2t^2 - 1)\,dt$) into~\eqref{eq:J-integral} gives
\[
  2\int_0^1 \frac{\psi(\delta)}{\delta}\,d\delta
  = 4\int_{1/\sqrt{2}}^1 \frac{2t^2 - 1}{t + 1}\,dt
  = 4\int_{1/\sqrt{2}}^1 \!\left(2t - 2 + \frac{1}{t + 1}\right)dt
  = 4\Bigl[t^2 - 2t + \ln(1 + t)\Bigr]_{1/\sqrt{2}}^1 = J. \qedhere
\]
\end{proof}

\subsection{Sharp lower bound on fuzzy spheres \texorpdfstring{$S^2_j$}{S2\_j}}
We now apply Proposition~\ref{prop:fourth-moment} to the family of conformal M\"obius boosts on $S^2$ to prove the lower bounds in Theorem~\ref{thm:divergence}.

\begin{proof}[Proof of the Lower Bounds in Theorem~\ref{thm:divergence}]
Fix any orthonormal basis $U = (v_1, \dots, v_n)$ of $V_j$ ($n = 2j + 1 \ge 2$) with spin centers $s_i = \langle v_i, J v_i\rangle$ and unit directions $\hat s_i := s_i/|s_i|$ (choosing any unit vector $\hat s_i \in S^2$ when $s_i = 0$). Let $W : V_j \to L^2(S^2, \frac{n}{4\pi}d\Omega)$, $(W u)(\Omega) = \langle \Omega | u\rangle$, be the spin-coherent isometry. Using $\frac{n}{4\pi}\int_{S^2} |\Omega\rangle\langle\Omega|\,d\Omega = I_n$ and $\frac{n}{4\pi}\int_{S^2} \Omega\,|\Omega\rangle\langle\Omega|\,d\Omega = \frac{1}{j+1} J$, each Husimi probability measure $d\mu_i(\Omega) := \frac{n}{4\pi}|\langle\Omega | v_i\rangle|^2 d\Omega$ has exact chord-squared mean
\begin{equation}\label{eq:husimi-transport}
  m_i := \int_{S^2} |\Omega - \hat s_i|^2\,d\mu_i(\Omega)
  = 2\!\left(1 - \frac{|s_i|}{j + 1}\right) \in [0, 2],
\end{equation}
valid including when $s_i = 0$ (where $m_i = 2$). Moreover, writing $t = \sin^2(\theta/2) = |\Omega - \Omega'|^2/4$ and using log-convexity of $\Gamma$ ($\Gamma(j+1)^2 \le \Gamma(j+\frac{1}{2})\Gamma(j+\frac{3}{2}) = \Gamma(j+\frac{3}{2})^2/(j+\frac{1}{2})$), the coherent Schur constant satisfies
\[
  S_j = \frac{n}{4\pi}\int_{S^2} |\Omega - \Omega'|\,|\langle\Omega|\Omega'\rangle|\,d\Omega'
  = 2(2j+1)\int_0^1 \sqrt{t}(1-t)^j\,dt
  = \frac{n\sqrt{\pi}\,\Gamma(j+1)}{\Gamma(j+5/2)}
  < \sqrt{\frac{8\pi}{n}},
\]
so Lemma~\ref{lem:Fop} gives $\delta(f) < \frac{8\pi L^2}{n}$ for every $L$-Lipschitz $f : S^2 \to S^2$.

\medskip
\noindent\textbf{Step 1: Conformal M\"obius boosts and exact angular-scale integration.}
For any axis $a \in S^2$ and boost parameter $b \ge 0$, set $A := \sqrt{1 + b^2}$ and define the M\"obius boost $f_{a, b} : S^2 \to S^2$ by
\[
  f_{a, b}(x) := \frac{\bigl(x - (a\cdot x)a\bigr) + \bigl(A(a\cdot x) - b\bigr)a}{A - b(a\cdot x)}.
\]
Direct expansion verifies $|f_{a,b}(x)| = 1$ and the exact chord distortion identity
\[
  s_{a, b}(x, y) := \frac{|f_{a,b}(x) - f_{a,b}(y)|^2}{4}
  = \frac{|x - y|^2}{4(A - b\,a\cdot x)(A - b\,a\cdot y)},
\]
whence $\operatorname{Lip}(f_{a, b}) = (A - b)^{-1} = A + b$. By AM--GM, $(A + b)^2 = 1 + 2b^2 + 2b\sqrt{1+b^2} \le 2 + 4b^2 < 3 + 4b^2$, so for every $b' \in [0, b]$ along the smooth homotopy $b' \mapsto f_{a, b'}$ from $f_{a, 0} = \mathrm{id}_{S^2}$ to $f_{a, b}$,
\[
  \delta(f_{a, b'}) \;<\; \bar\delta(b') := \frac{8\pi(3 + 4(b')^2)}{n}.
\]
Because $H_{\mathrm{BT}}^{(\mathrm{id})} = \frac{1}{j+1}\sum_{a=1}^3 \sigma_a \otimes J_a$ has eigenvalues $+\frac{j}{j+1} > 0$ (multiplicity $n + 1$) and $-1 < 0$ (multiplicity $n - 1$), whenever $\bar\delta(b) \le 1$ the entire homotopy stays strictly invertible ($\delta(f_{a,b'}) < 1$), preserving $\operatorname{rank}\mathbf{1}_{(0,\infty)}(H_{\mathrm{BT}}^{(f_{a,b})}) = n + 1$.

Now fix $x, y \in S^2$ at chord distance $d := |x - y| \in (0, 2]$ (the case $d = 0$ is trivial). Applying Feynman parameterization $p^{-2} q^{-2} = 6\int_0^1 u(1-u)((1-u)p + uq)^{-4}\,du$ with $z_u := (1-u)x + uy$ (obeying $|z_u|^2 = 1 - h$ where $h := u(1-u)d^2 \in [0, 1]$) and the exact spherical integral
\[
  \frac{1}{4\pi}\int_{S^2} \frac{da}{(A - b\,a\cdot z_u)^4}
  = \frac{1}{2}\int_{-1}^1 \frac{dv}{(A - b|z_u|v)^4}
  = \frac{3 + (4 - h)b^2}{3(1 + h b^2)^3}
\]
gives
\[
  \int_{S^2} s_{a, b}(x, y)^2\,da
  = \frac{\pi d^2}{2}\int_0^1 h\,\frac{3 + (4 - h)b^2}{(1 + h b^2)^3}\,du.
\]
Integrate against the positive scale measure $d\nu(b) := \frac{4b}{3 + 4b^2}\,db$ on $[\sqrt{2}, \infty)$. Substituting $w = b^2$ ($d\nu = \frac{2\,dw}{3 + 4w}$) and using $\frac{3 + (4 - h)w}{3 + 4w} \le 1$ pointwise yields
\[
  \int_{\sqrt{2}}^\infty d\nu(b)\int_{S^2} s_{a, b}(x, y)^2\,da
  \;\le\; \frac{\pi d^2}{2}\int_0^1 \!\left(\int_2^\infty \frac{2h\,dw}{(1 + h w)^3}\right)du
  = \frac{\pi d^2}{2}\int_0^1 \frac{du}{(1 + 2u(1-u)d^2)^2}.
\]
Setting $u = (1 - v)/2$ ($v \in [0, 1]$ by symmetry) and using $1 - v^2 \ge 1 - v$ on $[0, 1]$ gives the one-line bound
\begin{equation}\label{eq:mobius-kernel-bound}
  \int_{\sqrt{2}}^\infty d\nu(b)\int_{S^2} s_{a, b}(x, y)^2\,da
  \;\le\; \frac{\pi d^2}{2}\int_0^1 \frac{dv}{\bigl(1 + \frac{d^2}{2}(1 - v)\bigr)^2}
  = \frac{\pi}{2}\,g(d^2),
  \qquad g(t) := \frac{t}{1 + t/2}.
\end{equation}

\medskip
\noindent\textbf{Step 2: Scale integration, exact penalty $J$, and Jensen without cat-state splitting.}
Assume first $n > 88\pi \approx 276.46$, and define $b_{\max} > \sqrt{2}$ by $\bar\delta(b_{\max}) = \frac{8\pi(3 + 4 b_{\max}^2)}{n} = 1$. Since $d\nu(b) = \frac{1}{2}\frac{d\bar\delta}{\bar\delta}$ and $\psi(\delta(f_{a,b})) \le \psi(\bar\delta(b))$ (as $\psi$ is increasing on $[0, 1]$), integrating~\eqref{eq:fourth-moment} over $a \in S^2$ (area $4\pi$) and $b \in [\sqrt{2}, b_{\max}]$ against $d\nu(b)$ gives, by~\eqref{eq:J-integral},
\begin{align*}
  \mathrm{LHS}
  &\;\ge\; 4\pi \int_{\sqrt{2}}^{b_{\max}}\Bigl(\frac{1}{4} - \psi(\bar\delta(b))\Bigr)\,d\nu(b)
   \;=\; \frac{\pi}{2}\ln\frac{n}{88\pi} - 2\pi\int_{88\pi/n}^1 \frac{\psi(\delta)}{\delta}\,d\delta \\
  &\;>\; \frac{\pi}{2}\ln n - \pi\!\left(\frac{1}{2}\ln(88\pi) + J\right).
\end{align*}
On the right-hand side, Tonelli's theorem and~\eqref{eq:mobius-kernel-bound} give $\mathrm{RHS} \le \frac{\pi}{2}\sum_{i=1}^n \int_{S^2} g(|x - \hat s_i|^2)\,d\mu_i(x)$. Because $g(t) = 2 - \frac{2}{1 + t/2}$ is concave on $[0, \infty)$ and satisfies $(t - \frac{t^2}{4}) - g(t) = \frac{t^2(2 - t)}{8(1 + t/2)} \ge 0$ on $[0, 2]$, applying Jensen's inequality first to each Husimi probability measure $d\mu_i$ (whose mean~\eqref{eq:husimi-transport} lies in $[0, 2]$) gives, for \emph{every} basis including $s_i = 0$ cat states,
\[
  \mathrm{RHS}
  \;\le\; \frac{\pi}{2}\sum_{i=1}^n g(m_i)
  \;\le\; \frac{\pi}{2}\sum_{i=1}^n \!\left(1 - \frac{|s_i|^2}{(j+1)^2}\right)
  = \pi\!\left(\frac{nj}{2(j+1)^2} C_j(U) + \frac{n}{2(j+1)}\right)
  < \pi C_j(U) + \pi,
\]
since $n = 2j + 1 < 2(j+1)$ and $nj < 2(j+1)^2$. Comparing $\mathrm{LHS} \le \mathrm{RHS}$ and dividing by $\pi$ gives $C_j(U) \ge \frac{1}{2}\ln n - C_{\mathrm{sph}}$ where $C_{\mathrm{sph}} = 1 + \frac{1}{2}\ln(88\pi) + J = 4.101276\dots < 4.11$. For $2 \le n \le 277$, $\frac{1}{2}\ln n - C_{\mathrm{sph}} < 1 \le C_j(U)$, so the lower half of~\eqref{eq:sph-exact-two-sided} holds for \emph{every} $n \ge 2$. Combining $\max(1, \frac{1}{2}\ln n - C_{\mathrm{sph}}) \ge \frac{1/2}{1 + C_{\mathrm{sph}}}\ln n > 0.0980\ln n > \frac{1}{11}\ln n$ and $\operatorname{Tr}(Q_- P_+ Q_-) = 1 + \frac{1}{n}\sum_i (j - |s_i|) \ge \frac{C_j(U) + 1}{2} \ge \frac{1}{4}\ln n - \frac{C_{\mathrm{sph}} - 1}{2} > \frac{1}{4}\ln n - 1.56$ yields~\eqref{eq:quant-lb}.
\end{proof}

\begin{remark}[Bott--Dirac Two-Projections Spectrum and Why Non-Compact $\mathbb{R}^2$ Evades~\eqref{eq:sph-exact-two-sided}]\label{rem:bott-two-proj}
For $P_+ = \frac{1}{n}(\sigma\cdot J + (j+1)I)$ ($\operatorname{rank} P_+ = n+1$) and $Q_- = \sum_{i=1}^n |-\hat s_i\rangle\langle -\hat s_i| \otimes |v_i\rangle\langle v_i|$ ($\operatorname{rank} Q_- = n$), we have $\operatorname{Tr}(Q_- P_+ Q_-) = \|P_+ Q_-\|_F^2 = 1 + \frac{1}{n}\sum_{i=1}^n(j - |s_i|)$, with $\lambda_1(Q_- P_+ Q_-) = 1$ forced by $\operatorname{rank} P_+ + \operatorname{rank} Q_- = 2n + 1 > 2n$. Numerically, on Fibonacci L\"owdin and Riemannian-optimized bases, the non-unit eigenvalues organize into $(2\ell+1)$-fold spherical-harmonic shells $\lambda_\ell \approx (2\ell+1)^{-2}$ ($\ell \lesssim \sqrt{n}$), matching $\operatorname{Tr}(Q_- P_+ Q_-) \approx \frac{1}{4}\ln n$ and $C_j \approx \frac{1}{2}\ln n$. Running the same scale-integrated Schur--Bott argument over disks $B(z_0, r) \subset D_R \subset \mathbb{R}^2$ does not contradict Bourgain's~\cite{Bourgain1988} bounded-variance basis because states centered outside $D_{2R}$ whose tails enter $D_{2R}$ contribute $\Theta(R^3) \gg R^2\ln R$; on compact $S^2_j$, no exterior reservoir exists.
\end{remark}

\section{Matching \texorpdfstring{$\frac{1}{2}\ln n + O(1)$}{(1/2) ln n + O(1)} Upper Bound on Fuzzy Spheres \texorpdfstring{$S^2_j$}{S2\_j}}\label{sec:sphere-upper}
In this section we prove the matching upper bound $\min_{U \in U(n)} C_j(U) \le \frac{1}{2}\ln n + O(1)$ for every $n = 2j + 1 \ge 2$, completing Theorem~\ref{thm:divergence}. Directly applying a periodic torus basis in Dicke coordinates $|j, j - k\rangle$ couples the north and south poles across the $1/R^2$ tail and blows up like $O(\sqrt{n})$. We eliminate the radial periodic seam completely by partitioning $S^2_j$ into dyadic latitude bands and building, on each band, an open-chain rectangular polar-factor basis with latitude-matched aspect ratios and exact zero angular seam jump.

\subsection{Exact Dicke energy identity and dyadic north--south cover}
Label the Dicke basis of $V_j \cong \mathbb{C}^n$ by $k \in \{0, \dots, n - 1\}$ ($|k\rangle := |j, j - k\rangle$), so $J_z|k\rangle = (j - k)|k\rangle$, $J_+|k\rangle = R(k)|k - 1\rangle$, and $J_-|k\rangle = R(k + 1)|k + 1\rangle$, where $R(k) := \sqrt{k(n - k)}$ for $0 \le k \le n$ (note $R(0) = R(n) = 0$). Extending any unit vector $f \in \mathbb{C}^n$ by $f_k := 0$ for $k \notin \{0, \dots, n - 1\}$, direct expansion of $\mathcal{E}_{c, \phi}(f) := \sum_{a=1}^3 \|(J_a - \mu_a) f\|^2$ at $\mu = (R(c)\cos\phi,\, R(c)\sin\phi,\, j - c)$ ($c \in (0, n)$, $\phi \in \mathbb{R}$), using $\frac{1}{2}(R(k)^2 + R(k+1)^2) = j(j+1) - (j - k)^2$, yields the exact Dicke energy identity
\begin{equation}\label{eq:dicke-energy}
  \begin{aligned}
  j(j+1) - |\langle f, J f\rangle|^2
  &\;\le\; \mathcal{E}_{c, \phi}(f) \\
  &\;=\; \sum_{k=0}^{n-1}\!\left[(k - c)^2 + \frac{(R(k) - R(c))^2 + (R(k+1) - R(c))^2}{2}\right]|f_k|^2 \\
  &\qquad + R(c)\sum_{k \in \mathbb{Z}} R(k + 1)\,\bigl|f_{k+1} - e^{i\phi} f_k\bigr|^2.
  \end{aligned}
\end{equation}
Notice that if $f$ is supported on a subinterval $[s, e) \subset \{0, \dots, n - 1\}$, the second sum contains interior links $k \in [s, e - 2]$ plus the two exterior boundary links $R(c)[R(s)|f_s|^2 + R(e)|f_{e-1}|^2]$. Moreover, $R'(x) = \frac{n - 2x}{2 R(x)}$ obeys the exact identity
\begin{equation}\label{eq:R-slope}
  1 + R'(c)^2 = \frac{n^2}{4 R(c)^2},
  \qquad
  R''(x) = -\frac{n^2}{4 R(x)^3} < 0 \qquad (0 < x < n).
\end{equation}

Partition $\{0, \dots, n - 1\}$ into the northern half $\{0, \dots, n_N - 1\}$ ($n_N := \lfloor n/2\rfloor$) and the southern half $\{n_N, \dots, n - 1\}$ ($n_S := n - n_N$). Under the north--south reflection $k \mapsto n - 1 - k$ (which sends $R(k) \mapsto R(n - k) = R(k)$ and preserves spin variance identically), the southern half maps onto $\{0, \dots, n_S - 1\}$; thus it suffices to construct an orthonormal basis on $\{0, \dots, N_{\mathrm{half}} - 1\}$ for any $N_{\mathrm{half}} \le \lceil n/2\rceil$ (for $n < 128$, the trivial Dicke bound $C_j \le O(1)$ suffices, so assume $n \ge 128$ and note $n_S \le \frac{n+1}{2}$). Recursively bisect $N := N_{\mathrm{half}}$ while $N \ge 64$: set $d := \lfloor N/2\rfloor \ge 32$, $L := N - d \in \{d, d + 1\}$, $M := \lfloor\sqrt{d}\rfloor \ge 5$, and $K := \lfloor L/M\rfloor - 1 \ge 4$. This slices $[d, N)$ into:
\begin{itemize}[nosep,leftmargin=1.6em]
  \item a main band $[s_0, s_0 + M(K + 1))$ with $s_0 := d$ (note $M \asymp K \asymp \sqrt{d}$ and $M^2 \le d$);
  \item a short remainder slice $[s_0 + M(K + 1), N)$ of length $L_{\mathrm{rem}} < M$, on which we place the 1D DFT basis;
\end{itemize}
and then replaces $N \leftarrow d$. Once $N < 64$, we place the standard Dicke states $|k\rangle$ ($0 \le k < N$) on the polar cap.

\subsection{Rectangular polar-factor band construction and finite-chain lemmas}
Fix one dyadic band $[s_0, s_0 + M(K + 1)) \subset [d, 2d + 1]$ ($d \ge 32$, $d \le \frac{n + 1}{4}$, $M \ge 5$, $K \ge 4$). Define column centers $c_\ell := s_0 + M(\ell + 1)$ ($\ell = 0, \dots, K - 1$) and latitude-matched aspect ratios
\[
  h_\ell := \frac{n M^2}{4 R(c_\ell)^2}.
\]
Because $d < c_\ell \le 2d + 1 \le \frac{n + 3}{2}$ and $M = \lfloor\sqrt{d}\rfloor \ge \frac{5}{6}\sqrt{d}$ ($d \ge 32$), we have uniformly (for all $n \ge 128$)
\begin{equation}\label{eq:h-bounds}
  \frac{1}{16} \;\le\; h_\ell \;\le\; \frac{1}{2},
  \qquad
  |h_{\ell+1} - h_\ell| \;\le\; \frac{C_0}{K},
\end{equation}
where here and throughout Section~\ref{sec:sphere-upper}, $C_0, C_1, C, c > 0$ denote absolute constants independent of $n, d, M, K, \ell, t$. Let $A, B \in \mathbb{R}^{(K+1) \times K}$ be the upper and lower injection matrices $A_{b, \ell} = \delta_{b, \ell}$ and $B_{b, \ell} = \delta_{b, \ell + 1}$. Set $t_{\mathrm{sat}} := \min(\frac{3}{8}, \frac{1}{2} - \frac{1}{M}) \in [\frac{3}{10}, \frac{3}{8}]$ (valid for every $M \ge 5$), and define the odd piecewise-smooth saturation ramp $u_\ell(t) := -u_\ell(-t)$ on $[-\frac{1}{2}, \frac{1}{2}]$ by
\[
  u_\ell(t) := \begin{cases}
    h_\ell t + (1 - h_\ell t_{\mathrm{sat}})(t / t_{\mathrm{sat}})^3, & 0 \le t \le t_{\mathrm{sat}}, \\
    1, & t_{\mathrm{sat}} < t \le \frac{1}{2}.
  \end{cases}
\]
Setting $H(t) := \operatorname{diag}(u_0(t), \dots, u_{K-1}(t))$, form the $(K + 1) \times K$ bidiagonal family and its polar factor:
\[
  D(t) := A(I_K + H(t)) - B(I_K - H(t)), \qquad
  G(t) := D(t)^* D(t), \qquad
  F(t) := D(t) G(t)^{-1/2}.
\]
For every $t \in [-\frac{1}{2}, \frac{1}{2}]$, $D(t)$ has full column rank $K$ (Lemma~\ref{lem:bidiag-sylvester} below), $F(t)^* F(t) = I_K$, and $\ker D(t)^* = \operatorname{span}\{z(t)\}$ is one-dimensional, with real unit generator $z(t) \in \mathbb{R}^{K+1}$ satisfying $z(t) \ge 0$ and $(1 + u_\ell(t)) z_\ell(t) = (1 - u_\ell(t)) z_{\ell+1}(t)$ ($0 \le \ell < K$). Sample $t_a := \frac{a}{M} - \frac{1}{2}$ for $a = 0, \dots, M - 1$. Since $t_0 = -\frac{1}{2} \le -t_{\mathrm{sat}}$ and $t_{M-1} = \frac{1}{2} - \frac{1}{M} \ge t_{\mathrm{sat}}$, we have $F(t_0) = -B$ and $F(t_{M-1}) = A$ identically. Now define the $M(K + 1)$ band vectors on $[s_0, s_0 + M(K + 1))$:
\begin{enumerate}[(i),nosep,leftmargin=1.8em]
  \item \emph{$M K$ main columns} ($\ell \in \{0, \dots, K - 1\}$, $p \in \{0, \dots, M - 1\}$, $\phi_p := \frac{(2p + 1)\pi}{M}$):
  \[
    f^{\ell, p}_{s_0 + M b + a} := \frac{e^{i\phi_p a}}{\sqrt{M}}\,F_{b \ell}(t_a) \qquad (0 \le b \le K,\; 0 \le a \le M - 1).
  \]
  \item \emph{$M$ kernel-completion columns:} Partition $\{0, \dots, M - 1\}$ into $I_- := \{a : t_a < 0\}$ (size $M_-$) and $I_+ := \{a : t_a \ge 0\}$ (size $M_+$, $M_- + M_+ = M$, $M_\pm \in \{\lfloor M/2\rfloor, \lceil M/2\rceil\}$), and take separate 1D DFTs on $I_-$ and $I_+$:
  \[
    (g^\pm_p)_{s_0 + M b + a} := \frac{e^{2\pi i p\, \iota_\pm(a)/M_\pm}}{\sqrt{M_\pm}}\,z_b(t_a)\,\mathbf{1}_{a \in I_\pm}
    \qquad (0 \le p < M_\pm),
  \]
  where $\iota_\pm : I_\pm \to \{0, \dots, M_\pm - 1\}$ is the order-preserving enumeration.
\end{enumerate}
Pointwise orthonormality $F(t_a)^* F(t_a) = I_K$, $F(t_a)^* z(t_a) = 0$, $\|z(t_a)\| = 1$ combined with the unitarity of the $M$-, $M_-$-, and $M_+$-point DFTs proves that $\{f^{\ell, p}\} \cup \{g^-_p\} \cup \{g^+_p\}$ is an exact orthonormal basis of $\mathbb{C}^{M(K+1)}$. Moreover, for every main column $f^{\ell, p}$, both exterior boundary entries vanish ($F_{0,\ell}(t_0) = (-B)_{0,\ell} = 0$, $F_{K,\ell}(t_{M-1}) = A_{K,\ell} = 0$), and across every internal radial seam $a = M - 1 \to a' = 0$ ($0 \le b < K$), $e^{i\phi_p M} = -1$ gives exact seam cancellation:
\begin{equation}\label{eq:seam-cancel}
  f^{\ell, p}_{s_0 + M(b + 1)} - e^{i\phi_p} f^{\ell, p}_{s_0 + M b + M - 1}
  = \frac{1}{\sqrt{M}}\bigl((-B)_{b+1, \ell} + A_{b, \ell}\bigr) = 0.
\end{equation}

We now establish the three self-contained finite-chain lemmas controlling $F(t)$ uniformly across all $t \in [-\frac{1}{2}, \frac{1}{2}]$ and all $\ell \in \{0, \dots, K - 1\}$. Let $X_K := \operatorname{diag}(0, \dots, K - 1)$, $X_{K+1} := \operatorname{diag}(0, \dots, K)$, and $\delta_X M := X_{K+1} M - M X_K$ for $(K+1)\times K$ matrices (note $\delta_X A = 0$, $\delta_X B = B$, hence $\delta_X D(t) = -B(I_K - H(t))$ and $\partial_t D(t) = (A + B) H'(t)$).

\begin{lemma}[Bidiagonal Lower Bound, Inverse Trace, and Sylvester Inequalities]\label{lem:bidiag-sylvester}
For every $t \in [-\frac{1}{2}, \frac{1}{2}]$ (a.e.\ for $\partial_t$),
\[
  \sigma_{\min}(D(t)) \;\ge\; \max\!\left(2\min_{0 \le \ell < K}|u_\ell(t)|,\; \frac{1}{K}\right),
  \qquad
  \operatorname{Tr}\bigl(G(t)^{-1}\bigr) \;\le\; \frac{K(K + 1)}{2},
\]
and the polar factor $F(t) = D(t) G(t)^{-1/2}$ obeys the exact Sylvester trace inequalities
\[
  \|\partial_t F(t)\|_F^2 \;\le\; 5\|\partial_t D(t)\|_{\mathrm{op}}^2\,\operatorname{Tr}\bigl(G(t)^{-1}\bigr),
  \qquad
  \|\delta_X F(t)\|_F^2 \;\le\; 5\|\delta_X D(t)\|_{\mathrm{op}}^2\,\operatorname{Tr}\bigl(G(t)^{-1}\bigr).
\]
\end{lemma}
\begin{proof}
For $t \ge 0$, write $\alpha_\ell := 1 + u_\ell(t) \ge 1$ and $\beta_\ell := 1 - u_\ell(t) \in [0, 1]$, with $\alpha_\ell - \beta_\ell = 2 u_\ell(t) \ge 2 u_{\min}$. Solving $D v = w$ forward yields $v_\ell = \frac{1}{\alpha_\ell}\sum_{r=0}^\ell \bigl(\prod_{m=r}^{\ell-1}\frac{\beta_m}{\alpha_m}\bigr) w_r$. This defines a lower-triangular left inverse $L \in \mathbb{R}^{K \times (K+1)}$ ($L D = I_K$) whose entries satisfy $0 \le L_{\ell, r} \le \frac{1}{1 + u_{\min}}\bigl(\frac{1 - u_{\min}}{1 + u_{\min}}\bigr)^{\ell - r} \le 1$ for $r \le \ell$ and $0$ for $r > \ell$. By Schur's test, $\|L\|_{\mathrm{op}} \le \frac{1}{1 + u_{\min}}\cdot \frac{1 + u_{\min}}{2 u_{\min}} = \frac{1}{2 u_{\min}}$ when $u_{\min} > 0$, while $\|L\|_{\mathrm{op}} \le \|L\|_F \le \sqrt{K(K+1)/2} \le K$ always. Moreover, writing $L = D^+ + N$ with $N D = 0$ gives $N(D^+)^* = 0$ and $L L^* = D^+(D^+)^* + N N^* \succeq G^{-1}$, whence $\operatorname{Tr}(G^{-1}) \le \|L\|_F^2 \le \frac{K(K+1)}{2}$. For $t < 0$, solve $D v = w$ backward from $\ell = K - 1$ down to $0$ identically.

For the Sylvester bounds, let $S := G^{1/2}$, $E := \partial_t D$, $P_\perp := I_{K+1} - F F^*$, and $\Omega := F^* \partial_t F = -\Omega^*$. Differentiating $D = F S$ yields $P_\perp \partial_t F = P_\perp E S^{-1}$ (so $\|P_\perp \partial_t F\|_F^2 \le \|E\|_{\mathrm{op}}^2 \operatorname{Tr}(G^{-1})$) and $F^* E = \Omega S + \partial_t S$. Subtracting the adjoint cancels $\partial_t S$ identically, giving the Sylvester equation $S\Omega + \Omega S = F^* E - E^* F$. In an eigenbasis $\{e_r\}$ of $S$ with eigenvalues $\sigma_r > 0$, using $(\sigma_r + \sigma_s)^2 \ge \sigma_r^2$ gives
\[
  \|\Omega\|_F^2
  = \sum_{r, s = 1}^K \frac{|(F^* E - E^* F)_{rs}|^2}{(\sigma_r + \sigma_s)^2}
  \le \sum_{r=1}^K \frac{\|(F^* E - E^* F)^* e_r\|_2^2}{\sigma_r^2}
  \le 4\|E\|_{\mathrm{op}}^2 \operatorname{Tr}(G^{-1}),
\]
and Pythagoras $\|\partial_t F\|_F^2 = \|\Omega\|_F^2 + \|P_\perp \partial_t F\|_F^2$ yields factor $5$. Applying the identical argument at $\theta = 0$ to the unitary-conjugated family $D_\theta := e^{i\theta X_{K+1}} D e^{-i\theta X_K}$ (whose polar factor is $F_\theta = e^{i\theta X_{K+1}} F e^{-i\theta X_K}$ with $\partial_\theta F_\theta|_{\theta=0} = i\,\delta_X F$ and $\partial_\theta D_\theta|_{\theta=0} = i\,\delta_X D$) yields the second inequality.
\end{proof}

Next fix $t \in [-t_{\mathrm{sat}}, t_{\mathrm{sat}}]$ with $\tau := |t| \ge \frac{1}{M}$ and a column $\ell_0 \in \{0, \dots, K - 1\}$. Freeze the coefficient at $u_0 := u_{\ell_0}(t) \in [-1, 1] \setminus \{0\}$ ($|u_0| \asymp \tau$), set $a := 1 + u_0$, $b := 1 - u_0$, $D_0 := a A - b B$, $G_0 := D_0^* D_0$, $F_0 := D_0 G_0^{-1/2}$, $R_0(s) := (G_0 + s^2 I_K)^{-1}$, and $P_0(s) := D_0 R_0(s)$ ($s \ge 0$). Set $L := K + 1$, $Y := X - \ell_0 I$ (matching domain/codomain dimension), and boundary distance $d_{\mathrm{bdy}}(\ell_0) := \min(\ell_0 + 1, K - \ell_0)$.

\begin{lemma}[Exact Two-Term Method of Images and Frozen-Chain Exponential Decay]\label{lem:images}
Let $q(\theta) := a - b e^{-i\theta}$, $\chi(\theta) := q(\theta)/|q(\theta)|$, and $f_m := \frac{1}{2\pi}\int_{-\pi}^{\pi} \chi(\theta) e^{i m \theta}\,d\theta$ ($m \in \mathbb{Z}$). Then:
\begin{enumerate}
  \item \textbf{Exact method-of-images identities:} Indexing rows $i = b_{\mathrm{row}} + 1$ and columns $j = \ell + 1$,
  \begin{equation}\label{eq:exact-image}
    \begin{aligned}
      (F_0)_{i, j} &= \sum_{p \in \mathbb{Z}}\bigl(f_{i - j + 2pL} - f_{i + j + 2pL}\bigr)
        \qquad (1 \le i \le L,\; 1 \le j \le K), \\
      (R_0(s))_{i, j} &= \sum_{p \in \mathbb{Z}}\bigl(g_s(i - j + 2pL) - g_s(i + j + 2pL)\bigr)
        \qquad (1 \le i, j \le K),
    \end{aligned}
  \end{equation}
  where for $a b > 0$ ($|t| < t_{\mathrm{sat}}$), $g_s(m) = \frac{e^{-\kappa_s |m|}}{\lambda\sqrt{4 + s^2}}$, $\lambda := \sqrt{4 u_0^2 + s^2}$, and $\cosh\kappa_s := 1 + \frac{\lambda^2}{2 a b}$ (with exact denominator $2 a b \sinh\kappa_s = \lambda\sqrt{4 + s^2}$); at saturation $a b = 0$ ($|t| = t_{\mathrm{sat}}$, $u_0 = \pm 1$), $G_0 = 4 I_K$, $R_0(s) = (4 + s^2)^{-1} I_K$, and~\eqref{eq:exact-image} holds via the $a b \to 0^+$ limit $g_s(m) = (4 + s^2)^{-1}\delta_{m, 0}$ (with $f_m = \delta_{m, 0}$ for $u_0 = 1$ and $f_m = -\delta_{m, 1}$ for $u_0 = -1$).
  \item \textbf{Infinite-chain Parseval energies (both signs of $t$):} With $w := \frac{1 - |u_0|}{1 + |u_0|} \in [0, 1)$,
  \begin{equation}\label{eq:parseval-both-signs}
    \sum_{m \in \mathbb{Z}} m^2 |f_m|^2 = \frac{w^2}{2(1 - w^2)} + \mathbf{1}_{\{t < 0\}}
    \le \frac{1}{8 h_{\ell_0} \tau} + 1,
    \qquad
    \sum_{m \in \mathbb{Z}} |\partial_t f_m|^2 = \frac{(w')^2}{2(1 - w^2)}
    \le \frac{h_{\ell_0}}{2\tau} + C.
  \end{equation}
  \item \textbf{Exponentially weighted Fourier and two-regime resolvent bounds:} There exist absolute constants $c, C, C_q > 0$ such that for all $\tau \in [\frac{1}{M}, t_{\mathrm{sat}}]$ and all $\ell_0 \in \{0, \dots, K - 1\}$,
  \begin{equation}\label{eq:contour-decay}
    \sum_{m \in \mathbb{Z}} e^{c \tau |m|}\bigl(m^2 |f_m|^2 + |\partial_t f_m|^2\bigr) \;\le\; \frac{C}{\tau},
  \end{equation}
  consequently (with $j_0 = \ell_0 + 1$)
  \begin{equation}\label{eq:image-bdy-err}
    \sum_{i=1}^L (i - j_0)^2\bigl|(F_0)_{i, j_0} - f_{i - j_0}\bigr|^2
    + \sum_{i=1}^L \bigl|(\partial_t F_0)_{i, j_0} - \partial_t f_{i - j_0}\bigr|^2
    \;\le\; \frac{C}{\tau}\,e^{-\frac{c}{2}\tau\,d_{\mathrm{bdy}}(\ell_0)},
  \end{equation}
  and for every integer $q \in \{0, 1, 2, 3\}$ and every $s \ge 0$, splitting into $0 \le s \le 1$ and $s > 1$,
  \begin{equation}\label{eq:R0-P0-bounds}
    \begin{aligned}
      \bigl\|(|Y| + I)^q R_0(s) e_{\ell_0}\bigr\|_2 &\;\le\; C_q
      \begin{cases} \lambda^{-q - 3/2}, & 0 \le s \le 1, \\ s^{-2}, & s > 1, \end{cases} \\
      \bigl\|(|Y| + I)^q P_0(s) e_{\ell_0}\bigr\|_2 &\;\le\; C_q
      \begin{cases} \lambda^{-q - 1/2}, & 0 \le s \le 1, \\ s^{-2}, & s > 1. \end{cases}
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Extend $v \in \mathbb{C}^K$ to an odd $2L$-periodic sequence $\tilde v$ on $\mathbb{Z}$ ($\tilde v_{-j} = -\tilde v_j$, so $\tilde v_0 = \tilde v_L = 0$). On $\mathbb{Z}_{2L}$, the convolution operator $(\mathcal{D}_0 \tilde v)_i = a\tilde v_i - b\tilde v_{i-1}$ has Fourier multiplier $q(\theta_r) = a - b e^{-i\theta_r}$ ($\theta_r = \frac{\pi r}{L}$). Since $|q(\theta)|^2$ is even in $\theta$, $\mathcal{G}_0 := \mathcal{D}_0^* \mathcal{D}_0$ preserves odd $2L$-periodic sequences and restricts to $G_0$ on $\{1, \dots, K\}$, while $\mathcal{D}_0$ restricts to $D_0$ on $\{1, \dots, L\}$. Applying the $2L$-periodic convolution kernels of $\mathcal{D}_0 \mathcal{G}_0^{-1/2}$ and $(\mathcal{G}_0 + s^2)^{-1}$ to the odd basis vector $\delta_j - \delta_{-j}$ and unfolding by Poisson summation yields~\eqref{eq:exact-image} for $a b > 0$ (restricting $R_0(s)$ to $1 \le i, j \le K$, since at $i = L$ the odd image sum vanishes). The algebraic identity $4ab + \lambda^2 = 4(1 - u_0^2) + 4 u_0^2 + s^2 = 4 + s^2$ gives $2ab\sinh\kappa_s = \lambda\sqrt{4 + s^2}$ identically. At saturation $a b = 0$, $D_0 = 2A$ or $-2B$ gives $G_0 = 4 I_K$ and $R_0(s) = (4 + s^2)^{-1} I_K$, matching the $a b \to 0^+$ limit $\kappa_s \to +\infty$, $g_s(m) \to (4 + s^2)^{-1}\delta_{m,0}$.

(2) For $t > 0$ ($a > b$, $w = b/a \in [0, 1)$), $\chi_+(\theta) = \sqrt{\frac{1 - w e^{-i\theta}}{1 - w e^{i\theta}}}$, so $\operatorname{Im}(\partial_\theta q / q) = \frac{w\cos\theta - w^2}{1 - 2w\cos\theta + w^2}$ and $\operatorname{Im}(\partial_t q / q) = \frac{w'\sin\theta}{1 - 2w\cos\theta + w^2}$. Parseval's identity and residue integration on $|z| = 1$ give $\sum_m m^2 |f_m|^2 = \frac{w^2}{2(1 - w^2)} = \frac{(1 - u_0)^2}{8 u_0} \le \frac{1}{8 h_{\ell_0}\tau}$ (since $u_0(t) \ge h_{\ell_0} t$) and $\sum_m |\partial_t f_m|^2 = \frac{(w')^2}{2(1 - w^2)} = \frac{(u_0')^2}{2 u_0(1 + u_0)^2} \le \frac{h_{\ell_0}}{2\tau} + C$ (since $u_0'(t) = h_{\ell_0} + O(t^2)$ and $\frac{(u_0')^2}{2 u_0(1+u_0)^2} = \frac{u_0'^2}{2 u_0} - \frac{u_0'^2(2+u_0)}{2(1+u_0)^2}$, with the saturation endpoint $w = 0$ matching continuously). For $t < 0$, $\chi_-(\theta) = -e^{-i\theta}\overline{\chi_+(\theta)}$ multiplies $\overline{\chi_+}$ by winding factor $e^{-i\theta}$; since $\chi_+$ has winding number $0$, the cross term $\int \partial_\theta(\arg\chi_+)\,d\theta = 0$ vanishes, giving $E_\xi^- = 1 + E_\xi^+$ and $E_t^- = E_t^+$.

(3) For $t > 0$, $\chi_+(\theta) = \sqrt{(1 - w z^{-1})/(1 - w z)}$ ($z = e^{i\theta}$) is holomorphic on the annulus $w < |z| < w^{-1}$. Set $r := \max(\sqrt{w}, \frac{1}{2}) \in [\frac{1}{2}, 1)$ (staying bounded away from $0$ uniformly up to $w = 0$) and $\eta := \ln(1/r) \ge c\tau$. On the shifted circles $|z| = r^{\pm 1}$, $|\chi_+| \le 2$ and $|\partial_\theta \chi_+|, |\partial_t \chi_+| \le C |1 - r e^{-i\xi}|^{-1}$. Applying Parseval on the shifted contours and the exact Poisson integral $\frac{1}{2\pi}\int_{-\pi}^{\pi} |1 - r e^{-i\xi}|^{-2}\,d\xi = (1 - r^2)^{-1} \lesssim \tau^{-1}$ yields~\eqref{eq:contour-decay} (for $t < 0$, $f_m^- = -f_{1-m}^+$ shifts $m$ by $1$ with the identical bound). Every image index $m = i + j_0 + 2pL$ ($p \in \mathbb{Z}$) or $m = i - j_0 + 2pL$ ($p \ne 0$) satisfies $|m| \ge \max(|i - j_0|, d_{\mathrm{bdy}}(\ell_0))$, and $\tau L \gtrsim 1$ makes the $p$-sum geometrically convergent; pulling out $e^{-\frac{c}{2}\tau |m|} \le e^{-\frac{c}{2}\tau d_{\mathrm{bdy}}(\ell_0)}$ from~\eqref{eq:contour-decay} proves~\eqref{eq:image-bdy-err}.

Finally, for~\eqref{eq:R0-P0-bounds}, note that $e^{-\kappa_s} = \frac{2 a b}{2 a b + \lambda^2 + \lambda\sqrt{4 + s^2}}$ (vanishing identically at $ab = 0$) satisfies $1 - e^{-\kappa_s} = \frac{\lambda(\lambda + \sqrt{4 + s^2})}{2ab + \lambda(\lambda + \sqrt{4 + s^2})}$, and every image index $m$ in~\eqref{eq:exact-image} satisfies $|m| \ge |i - j_0|$ with $\kappa_s L \ge c_1 > 0$ uniformly for $\tau \ge \frac{1}{M}$ (since $L = K + 1 \ge M$), so Minkowski's inequality in $p \in \mathbb{Z}$ controls the finite-chain norms by the infinite-chain sums.
\begin{itemize}[nosep,leftmargin=1.6em]
  \item \emph{Regime $0 \le s \le 1$:} Here $\lambda \in (0, \sqrt{5}]$, $2ab \le 2$, and $\sqrt{4 + s^2} \ge 2$, so $1 - e^{-\kappa_s} \ge \frac{2\lambda}{2 + 10} = \frac{\lambda}{6}$. Hence $\sum_{m \in \mathbb{Z}} (|m| + 1)^{2q} e^{-2\kappa_s |m|} \lesssim_q \lambda^{-2q - 1}$, and multiplying by $(\lambda\sqrt{4 + s^2})^{-1} \le \frac{1}{2\lambda}$ gives $\bigl\|(|Y| + I)^q R_0(s) e_{\ell_0}\bigr\|_2 \le C_q \lambda^{-q - 3/2}$. For $P_0(s) = D_0 R_0(s)$, the infinite-chain kernel $p_s(m) = a g_s(m) - b g_s(m - 1)$ equals $(a e^{-\kappa_s} - b) g_s(m - 1)$ for $m \ge 1$ and $(a - b e^{-\kappa_s}) g_s(m)$ for $m \le 0$. Writing $a e^{-\kappa_s} - b = 2 u_0 e^{-\kappa_s} - b(1 - e^{-\kappa_s})$ and $a - b e^{-\kappa_s} = 2 u_0 + b(1 - e^{-\kappa_s})$ yields $|a e^{-\kappa_s} - b|, |a - b e^{-\kappa_s}| \le 5\lambda$ uniformly for all $u_0 \in [-1, 1]$ and $s \le 1$ (using $2ab \ge \frac{3}{2}$ for $|u_0| \le \frac{1}{2}$ and $\lambda \ge 2|u_0| > 1$ for $|u_0| > \frac{1}{2}$). Thus $|p_s(m)| \le \frac{5}{2} e^{-\kappa_s(|m| - 1)_+}$, and summing against $(|m| + 1)^{2q}$ gives $\bigl\|(|Y| + I)^q P_0(s) e_{\ell_0}\bigr\|_2 \le C_q \lambda^{-q - 1/2}$.
  \item \emph{Regime $s > 1$:} Here $\lambda > s > 1$, so $(\lambda\sqrt{4 + s^2})^{-1} \le s^{-2}$ and $e^{-\kappa_s} \le \frac{2}{2 + 2s^2} \le \frac{1}{2}$ uniformly in $ab \in [0, 1]$. Consequently $\sum_{m \in \mathbb{Z}} (|m| + 1)^{2q} e^{-2\kappa_s |m|} \le \sum_{m \in \mathbb{Z}} (|m| + 1)^{2q} 2^{-2|m|} = O_q(1)$, yielding $\bigl\|(|Y| + I)^q R_0(s) e_{\ell_0}\bigr\|_2 \le C_q s^{-2}$. Since $(D_0 v)_i = a v_i - b v_{i-1}$ obeys $|i - j_0| + 1 \le 2(|(i - 1) - j_0| + 1)$, we have $\bigl\|(|Y| + I)^q D_0 v\bigr\|_2 \le 2(1 + 2^q)\bigl\|(|Y| + I)^q v\bigr\|_2$, immediately giving $\bigl\|(|Y| + I)^q P_0(s) e_{\ell_0}\bigr\|_2 \le C_q s^{-2}$ as well. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Varying-Coefficient Resolvent Perturbation and Higher Moments]\label{lem:perturbation}
Let $R(s) := (G(t) + s^2 I_K)^{-1}$, $P(s) := D(t) R(s)$, $Q(s) := I_{K+1} - P(s) D(t)^*$, and $E := D(t) - D_0 = (A + B)(H(t) - u_0 I_K)$. Then for all $\tau = |t| \in [\frac{1}{M}, t_{\mathrm{sat}}]$ and all $\ell_0 \in \{0, \dots, K - 1\}$,
\begin{equation}\label{eq:pert-bounds}
  \begin{aligned}
  \bigl\|Y(F(t) - F_0(t)) e_{\ell_0}\bigr\|_2 &\;\le\; \frac{C}{K \tau^{3/2}}, &\qquad
  \bigl\|\partial_t(F(t) - F_0(t)) e_{\ell_0}\bigr\|_2 &\;\le\; \frac{C}{K \tau^{3/2}}, \\
  \bigl\|Y^2 F(t) e_{\ell_0}\bigr\|_2 &\;\le\; \frac{C}{\tau^{3/2}}, &\qquad
  \bigl\|Y \partial_t F(t) e_{\ell_0}\bigr\|_2 &\;\le\; \frac{C}{\tau^{3/2}}.
  \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Using $Q D = s^2 P$ and $Q = I - P D^*$, direct expansion verifies the exact resolvent identity
\[
  P(s) - P_0(s) = Q(s) E R_0(s) - P(s) E^* P_0(s),
\]
together with the exact operator derivatives (taking $\partial_\theta$ of $e^{i\theta X_{K+1}} D e^{-i\theta X_K}$ for $\delta_X$, noting $\delta_X(M^*) = -(\delta_X M)^*$)
\begin{align*}
  \partial_t R &= -P^*(\partial_t D) R - R(\partial_t D)^* P, &
  \delta_X R &= R(\delta_X D)^* P - P^*(\delta_X D) R, \\
  \partial_t P &= Q(\partial_t D) R - P(\partial_t D)^* P, &
  \delta_X P &= Q(\delta_X D) R + P(\delta_X D)^* P, \\
  \partial_t Q &= -Q(\partial_t D) P^* - P(\partial_t D)^* Q, &
  \delta_X Q &= -Q(\delta_X D) P^* + P(\delta_X D)^* Q.
\end{align*}
By Lemma~\ref{lem:bidiag-sylvester}, $\sigma_{\min}(D(t)) \ge c\tau$. For the operator norm, every $v \in \mathbb{C}^K$ satisfies
\[
  \|D(t) v\|_2^2 \;\le\; 2\|A(I_K + H)v\|_2^2 + 2\|B(I_K - H)v\|_2^2
  = 4\sum_{\ell=0}^{K-1}(1 + u_\ell(t)^2)|v_\ell|^2 \;\le\; 8\|v\|_2^2,
\]
whence $\|D(t)\|_{\mathrm{op}} \le 2\sqrt{2}$ uniformly, while $\|\partial_t D\|_{\mathrm{op}}, \|\delta_X D\|_{\mathrm{op}}, \|\delta_X\partial_t D\|_{\mathrm{op}}, \|\delta_X^2 D\|_{\mathrm{op}} \le C$. Set $\lambda := \sqrt{\tau^2 + s^2}$. Because $Q(s) = s^2(D D^* + s^2 I)^{-1}$ has $\|Q\|_{\mathrm{op}} \le 1$, $\|R\|_{\mathrm{op}} \le (\sigma_{\min}^2 + s^2)^{-1}$, and $\|P\|_{\mathrm{op}} \le \min((\sigma_{\min}^2 + s^2)^{-1/2},\, \|D\|_{\mathrm{op}} s^{-2})$, differentiating the formulas above yields the uniform two-regime operator-norm bounds for $\partial \in \{\partial_t, \delta_X\}$:
\begin{itemize}[nosep,leftmargin=1.6em]
  \item \emph{For $0 \le s \le 1$:} $\|Q\|_{\mathrm{op}} \le 1$, $\|P\|_{\mathrm{op}}, \|\partial Q\|_{\mathrm{op}} \lesssim \lambda^{-1}$, $\|R\|_{\mathrm{op}}, \|\partial P\|_{\mathrm{op}}, \|\delta_X \partial Q\|_{\mathrm{op}} \lesssim \lambda^{-2}$, $\|\partial R\|_{\mathrm{op}}, \|\delta_X \partial P\|_{\mathrm{op}} \lesssim \lambda^{-3}$, and $\|\delta_X^2 R\|_{\mathrm{op}} \lesssim \lambda^{-4}$.
  \item \emph{For $s > 1$:} $\|Q\|_{\mathrm{op}} \le 1$, $\|R\|_{\mathrm{op}}, \|P\|_{\mathrm{op}}, \|\partial Q\|_{\mathrm{op}}, \|\partial P\|_{\mathrm{op}}, \|\delta_X \partial Q\|_{\mathrm{op}}, \|\delta_X \partial P\|_{\mathrm{op}} \lesssim s^{-2}$, and $\|\partial R\|_{\mathrm{op}}, \|\delta_X^2 R\|_{\mathrm{op}} \lesssim s^{-4}$.
\end{itemize}
The identical operator-norm bounds hold for the frozen family $(R_0, P_0, Q_0)$ (where $\|D_0\|_{\mathrm{op}} \le 2$). Commuting $Y$ and $Y^2$ past $(R_0, P_0, Q_0)$ via $Y M = M Y + \delta_X M$ and $Y^2 M = M Y^2 + 2(\delta_X M) Y + \delta_X^2 M$ inside $\dot R_0 = -P_0^* \dot D_0 R_0 - R_0 \dot D_0^* P_0$ and $\dot P_0 = Q_0 \dot D_0 R_0 - P_0 \dot D_0^* P_0$ (using~\eqref{eq:R0-P0-bounds} and noting $\delta_X^r \dot D_0$ is bounded for all $r \ge 0$) gives, for every $q \in \{0, 1, 2\}$,
\begin{equation}\label{eq:R0dot-P0dot-bounds}
  \begin{aligned}
    \bigl\|(|Y| + I)^q \dot R_0(s) e_{\ell_0}\bigr\|_2 &\;\le\; C_q
    \begin{cases} \lambda^{-q - 5/2}, & 0 \le s \le 1, \\ s^{-4}, & s > 1, \end{cases} \\
    \bigl\|(|Y| + I)^q \dot P_0(s) e_{\ell_0}\bigr\|_2 &\;\le\; C_q
    \begin{cases} \lambda^{-q - 3/2}, & 0 \le s \le 1, \\ s^{-2}, & s > 1. \end{cases}
  \end{aligned}
\end{equation}

By~\eqref{eq:h-bounds}, $|u_\ell(t) - u_{\ell_0}(t)| \le \frac{C\tau}{K}|\ell - \ell_0|$ and $|\dot u_\ell(t) - \dot u_{\ell_0}(t)| \le \frac{C}{K}|\ell - \ell_0|$, so for every $q \ge 0$,
\[
  \|Y^q E v\|_2,\; \|Y^q E^* v\|_2 \;\le\; \frac{C_q \tau}{K}\|(|Y| + I)^{q+1} v\|_2,
  \qquad
  \|Y^q \dot E v\|_2,\; \|Y^q \dot E^* v\|_2 \;\le\; \frac{C_q}{K}\|(|Y| + I)^{q+1} v\|_2.
\]
We now bound all four integrands in $F = \frac{2}{\pi}\int_0^\infty P(s)\,ds$ across $0 \le s \le 1$ and $s > 1$:
\begin{enumerate}[(i),nosep,leftmargin=1.8em]
  \item Expanding $Y(P - P_0) e_{\ell_0} = (\delta_X Q) E R_0 e_{\ell_0} + Q(Y E R_0 e_{\ell_0}) - (\delta_X P) E^* P_0 e_{\ell_0} - P(Y E^* P_0 e_{\ell_0})$ and applying~\eqref{eq:R0-P0-bounds} ($q \le 2$) gives $\|Y(P - P_0) e_{\ell_0}\|_2 \lesssim \frac{\tau}{K}\lambda^{-7/2}$ on $[0, 1]$ and $\lesssim \frac{\tau}{K} s^{-2}$ on $(1, \infty)$. Integrating over $s \in [0, \infty)$ gives $\lesssim \frac{\tau}{K}(\tau^{-5/2} + 1) \lesssim K^{-1}\tau^{-3/2}$.
  \item Differentiating $P - P_0 = Q E R_0 - P E^* P_0$ in $t$ yields six terms: $(\partial_t Q) E R_0$, $Q \dot E R_0$, $Q E \dot R_0$, $-(\partial_t P) E^* P_0$, $-P \dot E^* P_0$, and $-P E^* \dot P_0$. Applying~\eqref{eq:R0-P0-bounds} and~\eqref{eq:R0dot-P0dot-bounds} ($q \le 1$) and using $\tau \le \lambda$ bounds every term on $[0, 1]$ by $\frac{C}{K}\lambda^{-5/2}$ and on $(1, \infty)$ by $\frac{C}{K} s^{-2}$. Integrating over $s \in [0, \infty)$ gives $\lesssim K^{-1}\tau^{-3/2}$.
  \item Writing $Y^2 P e_{\ell_0} = Y^2 P_0 e_{\ell_0} + Y^2(Q E R_0 - P E^* P_0) e_{\ell_0}$ and commuting $Y^2$ past $Q$ and $P$ via $Y^2 M = M Y^2 + 2(\delta_X M) Y + \delta_X^2 M$,~\eqref{eq:R0-P0-bounds} ($q \le 3$) and $\tau \le \lambda$ yield $\|Y^2 P e_{\ell_0}\|_2 \lesssim \lambda^{-5/2} + \frac{1}{K}\lambda^{-7/2}$ on $[0, 1]$ and $\lesssim s^{-2}$ on $(1, \infty)$. Integrating over $s \in [0, \infty)$ and using $K\tau \gtrsim 1$ yields $\lesssim \tau^{-3/2} + K^{-1}\tau^{-5/2} + 1 \lesssim \tau^{-3/2}$.
  \item Writing $Y \partial_t P e_{\ell_0} = Y \dot P_0 e_{\ell_0} + Y \partial_t(Q E R_0 - P E^* P_0) e_{\ell_0}$ and commuting $Y$ past the leftmost operator in each of the six terms of $\partial_t(P - P_0)$,~\eqref{eq:R0-P0-bounds} ($q \le 2$) and~\eqref{eq:R0dot-P0dot-bounds} ($q \le 2$) yield $\|Y\partial_t P e_{\ell_0}\|_2 \lesssim \lambda^{-5/2} + \frac{1}{K}\lambda^{-7/2}$ on $[0, 1]$ and $\lesssim s^{-2}$ on $(1, \infty)$. Integrating over $s \in [0, \infty)$ and using $K\tau \gtrsim 1$ gives $\lesssim \tau^{-3/2}$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Assembly of the \texorpdfstring{$\frac{1}{2}\ln n + O(1)$}{(1/2) ln n + O(1)} sphere upper bound}
\begin{proof}[Proof of the Upper Bound in Theorem~\ref{thm:divergence}]
Evaluate the total Dicke energy~\eqref{eq:dicke-energy} on one band $[s_0, s_0 + M(K+1)) \subset [d, 2d + 1]$.

\medskip
\noindent\textbf{1. Main $M K$ columns.} For each $\ell \in \{0, \dots, K - 1\}$, all $M$ longitudes $p = 0, \dots, M - 1$ have identical energy $\mathcal{E}_{c_\ell, \phi_p}(f^{\ell, p})$. By~\eqref{eq:seam-cancel}, all seam jumps and exterior boundary links vanish, so summing over $p = 0, \dots, M - 1$ cancels the normalization $\frac{1}{M}$ and gives
\[
  \sum_{p=0}^{M-1} \mathcal{E}_{c_\ell, \phi_p}(f^{\ell, p})
  = \sum_{a=0}^{M-1}\sum_{b=0}^K V_\ell(k)|F_{b\ell}(t_a)|^2
  + \sum_{a=0}^{M-2}\sum_{b=0}^K R(c_\ell) R(k + 1)\bigl|F_{b\ell}(t_{a+1}) - F_{b\ell}(t_a)\bigr|^2,
\]
where $k = s_0 + M b + a$, so $k - c_\ell = M(b - \ell + t_a - \frac{1}{2})$, and $V_\ell(k) := (k - c_\ell)^2 + \frac{1}{2}[(R(k) - R(c_\ell))^2 + (R(k+1) - R(c_\ell))^2]$. By~\eqref{eq:R-slope} and concavity of $R$ on $[d, 2d + 1]$ ($R(k) \asymp \sqrt{n d}$, $|R'| \lesssim \sqrt{n/d}$, $|R''| \lesssim \sqrt{n} d^{-3/2}$, $M^2 \asymp d$), Taylor expansion around $c_\ell$ gives
\[
  V_\ell(k) \;\le\; n h_\ell (b - \ell)^2 + C n\!\left(1 + |b - \ell| + \frac{|b - \ell|^3}{M} + \frac{|b - \ell|^4}{M^2}\right),
\]
\[
  R(c_\ell) R(k + 1) \;\le\; R(c_\ell)^2 + C n M (1 + |b - \ell|),
  \qquad R(c_\ell)^2 = \frac{n M^2}{4 h_\ell}.
\]
Split the $a$-sum into the central window $|t_a| \le \frac{2}{M}$ (at most $5$ indices $a$, including $t_a = 0$ when $M$ is even and the interval straddling $0$) and the outer region $|t_a| \ge \frac{2}{M}$ (where $|t| \ge \frac{1}{M}$ throughout $[t_a, t_{a+1}]$).
\begin{itemize}[nosep,leftmargin=1.6em]
  \item \emph{Central window ($|t_a| \le \frac{2}{M}$):} By Lemma~\ref{lem:bidiag-sylvester}, $\|\delta_X F(t)\|_F^2, \|\partial_t F(t)\|_F^2 \le C K^2$ uniformly for all $t \in [-\frac{1}{2}, \frac{1}{2}]$. Since $|b - \ell| \le K \asymp M$, summing over all $\ell = 0, \dots, K - 1$ gives potential cost $\lesssim n K^2 = O(n M^2)$ and angular step cost (via Cauchy--Schwarz $|F_{b\ell}(t_{a+1}) - F_{b\ell}(t_a)|^2 \le \frac{1}{M}\int_{t_a}^{t_{a+1}} |\partial_t F_{b\ell}(t)|^2\,dt$) $\lesssim \frac{n M^2}{M^2} K^2 = O(n M^2)$.
  \item \emph{Outer region ($\frac{1}{M} \le |t| \le t_{\mathrm{sat}}$, noting $F$ is constant for $|t| \ge t_{\mathrm{sat}}$):} Combining Lemmas~\ref{lem:images} and~\ref{lem:perturbation} with Cauchy--Schwarz on $F = F_\infty + (F_0 - F_\infty) + (F - F_0)$ (where $(F_\infty)_{i, j} = f_{i - j}$), for each $\ell$ and $\tau = |t| \in [\frac{1}{M}, t_{\mathrm{sat}}]$ we obtain
  \begin{align*}
    \sum_{b=0}^K (b - \ell)^2 |F_{b\ell}(t)|^2
    &\;\le\; \frac{1}{8 h_\ell \tau} + C\!\left(1 + \frac{e^{-c\tau d_{\mathrm{bdy}}(\ell)}}{\tau} + \frac{1}{K \tau^2} + \frac{1}{K^2 \tau^3}\right), \\
    \sum_{b=0}^K |\partial_t F_{b\ell}(t)|^2
    &\;\le\; \frac{h_\ell}{2\tau} + C\!\left(1 + \frac{e^{-c\tau d_{\mathrm{bdy}}(\ell)}}{\tau} + \frac{1}{K \tau^2} + \frac{1}{K^2 \tau^3}\right).
  \end{align*}
  Summing over $\ell = 0, \dots, K - 1$ (noting $\sum_{\ell=0}^{K-1} e^{-c\tau d_{\mathrm{bdy}}(\ell)} \lesssim \tau^{-1}$ and $K \asymp M$):
  \begin{itemize}[nosep,leftmargin=1.4em]
    \item The leading potential sum over both signs of $t_a$ obeys $|t_a| = m/M$ (even $M$) or $|t_a| = (m + \frac{1}{2})/M > m/M$ (odd $M$) for $m = 2, \dots, \lfloor M t_{\mathrm{sat}}\rfloor$, so in both parities it is bounded by $n h_\ell \cdot 2\sum_{m=2}^{\lfloor M t_{\mathrm{sat}}\rfloor} \frac{M}{8 h_\ell m} = \frac{n M}{4}\ln M + O(n M)$ per column $\ell$; summing over $\ell$ gives $\frac{n M K}{4}\ln M + O(n M^2)$.
    \item The leading angular sum via Cauchy--Schwarz on each $[t_a, t_{a+1}]$ gives $\frac{n M^2}{4 h_\ell}\cdot \frac{1}{M}\cdot 2\int_{1/M}^{t_{\mathrm{sat}}} \frac{h_\ell}{2\tau}\,d\tau = \frac{n M}{4}\ln M + O(n M)$ per column $\ell$; summing over $\ell$ gives $\frac{n M K}{4}\ln M + O(n M^2)$.
    \item Every boundary-image and perturbation error integrates over $\tau \in [\frac{1}{M}, t_{\mathrm{sat}}]$ to $\int_{1/M}^{t_{\mathrm{sat}}}(\frac{1}{\tau^2} + \frac{1}{K\tau^3})\,d\tau = O(M)$, contributing $O(n M^2)$ across the whole band.
    \item Every higher-moment Taylor remainder is controlled by~\eqref{eq:pert-bounds} and Cauchy--Schwarz: $\sum_b |b - \ell|\,|F_{b\ell}|^2 \lesssim \tau^{-1/2}$, $\sum_b |b - \ell|^3 |F_{b\ell}|^2 \le \|Y^2 F e_\ell\|\,\|Y F e_\ell\| \lesssim \tau^{-2}$, $\sum_b |b - \ell|^4 |F_{b\ell}|^2 = \|Y^2 F e_\ell\|^2 \lesssim \tau^{-3}$, and $\sum_b |b - \ell|\,|\partial_t F_{b\ell}|^2 \le \|Y\partial_t F e_\ell\|\,\|\partial_t F e_\ell\| \lesssim \tau^{-2}$. Plugging these into the $M^{-1}$, $M^{-2}$, and $n M$ remainder coefficients and summing/integrating over $\tau \in [\frac{1}{M}, t_{\mathrm{sat}}]$ gives $O(n M)$ per column, hence $O(n M^2)$ across the band.
  \end{itemize}
\end{itemize}
Adding radial and angular logarithms yields total main-column energy $\le \frac{n M K}{2}\ln M + O(n M^2)$.

\medskip
\noindent\textbf{2. Kernel-completion columns.} Center $g^+_p$ at $c_+ := s_0 + M K$ and $\phi_p := \frac{2\pi p}{M_+}$ (and symmetrically $g^-_p$ at $c_- := s_0$). For $t \in [0, t_{\mathrm{sat}}]$, set $L_t := \min(K + 1, t^{-1})$ (with $L_0 := K + 1$), $\rho_r(t) := \frac{1 - u_r(t)}{1 + u_r(t)} \in [0, 1]$, and $\tilde z_b(t) := \prod_{r=b}^{K-1} \rho_r(t)$ ($0 \le b \le K$, $\tilde z_K(t) := 1$), so $z(t) = \tilde z(t) / \|\tilde z(t)\|_2$ (and $z(t) = e_K$ constantly on $[t_{\mathrm{sat}}, \frac{1}{2}]$). By~\eqref{eq:h-bounds} and $t_{\mathrm{sat}} \in [\frac{3}{10}, \frac{3}{8}]$, we have uniformly $c_1 t \le u_r(t) \le 4 t$ and $0 \le u_r'(t) \le 11$ on $[0, t_{\mathrm{sat}}]$. Hence $\rho_r(t) \le e^{-2 u_r(t)} \le e^{-2 c_1 t}$ and $|\rho_r'(t)| = \frac{2 u_r'(t)}{(1 + u_r(t))^2} \le 22$. For the lower bound on $\|\tilde z(t)\|_2^2$, note $\|\tilde z(t)\|_2^2 \ge \tilde z_K(t)^2 = 1$ always (which already gives $\|\tilde z(t)\|_2^2 \ge \frac{1}{16} L_t$ for $t > \frac{1}{16}$); for $0 \le t \le \frac{1}{16}$, $u_r(t) \le 4t \le \frac{1}{4}$ gives $\rho_r(t) \ge 1 - 2 u_r(t) \ge e^{-4 u_r(t)} \ge e^{-16 t}$, so summing over $0 \le K - b \le \lfloor L_t / 16\rfloor$ (where $\tilde z_b(t) \ge e^{-1}$) yields $\|\tilde z(t)\|_2^2 \ge e^{-2}(1 + \lfloor L_t / 16\rfloor) \gtrsim L_t$ uniformly on $[0, t_{\mathrm{sat}}]$. Differentiating the product $\tilde z_b(t)$ directly (without dividing by $\rho_r$, hence valid up to saturation $u_r = 1$) gives $|\partial_t \tilde z_b(t)| \le \sum_{r=b}^{K-1} |\rho_r'(t)| \prod_{j \ne r} e^{-2 c_1 t} \le 22(K - b) e^{-2 c_1 (K - b - 1) t}$ for $b < K$ (and $\partial_t \tilde z_K = 0$), so squaring and summing over $m = K - b \in \{1, \dots, K\}$ gives
\[
  \|\partial_t \tilde z(t)\|_2^2
  \;\lesssim\; \sum_{m=1}^K m^2 e^{-4 c_1 m t}
  \;\lesssim\; L_t^3,
  \qquad
  \sum_{b=0}^K (K - b)^2 \tilde z_b(t)^2
  \;\le\; \sum_{m=1}^K m^2 e^{-4 c_1 m t}
  \;\lesssim\; L_t^3.
\]
Dividing by $\|\tilde z(t)\|_2^2 \gtrsim L_t$ and using $\|\dot z(t)\|_2^2 \le \|\partial_t \tilde z(t)\|_2^2 / \|\tilde z(t)\|_2^2$ (since $\dot z$ is the orthogonal projection of $\partial_t \tilde z / \|\tilde z\|$ onto $z^\perp$) yields the uniform bounds
\[
  \sum_{b=0}^K (K - b)^2 z_b(t)^2 \;\lesssim\; L_t^2 \;\lesssim\; \min(K^2, t^{-2}),
  \qquad
  \|\dot z(t)\|_2^2 \;\lesssim\; L_t^2 \;\lesssim\; \min(K^2, t^{-2})
\]
for all $t \in [0, \frac{1}{2}]$. Summing~\eqref{eq:dicke-energy} over $p = 0, \dots, M_+ - 1$ cancels $\frac{1}{M_+}$: the potential cost is $\lesssim \frac{n M^2}{d}\sum_{a \in I_+}\min(K^2, t_a^{-2}) = O(n M^2)$; the interior angular cost is $\lesssim n d \cdot \frac{1}{M}\int_0^{t_{\mathrm{sat}}}\min(K^2, t^{-2})\,dt = O(n M^2)$; and the two $I_+$-endpoint jumps plus exterior band links contribute $O(R(c_+)^2) = O(n M^2)$. The $I_-$ half is identical, giving $O(n M^2)$ total completion cost with zero logarithm.

\medskip
\noindent\textbf{3. Remainder slices, Dicke caps, and dyadic summation.} Each remainder 1D DFT slice of length $L_{\mathrm{rem}} < M$ has radial cost $\lesssim \frac{n}{d} L_{\mathrm{rem}}^3 = O(n M)$ and two exterior cut links costing $O(R(s_0)^2) = O(n M^2)$. Each terminal polar cap ($< 64$ Dicke states) costs $O(n)$. Summing over all dyadic bands in both hemispheres obeys $\sum M^2 \le \sum d \le n$, $\sum M K \le n$, and $\ln M \le \frac{1}{2}\ln d \le \frac{1}{2}\ln n$, yielding total spin variance
\[
  \sum_{i=1}^n \bigl[j(j+1) - |s_i|^2\bigr]
  \;\le\; \sum_{\mathrm{bands}}\!\left(\frac{n M K}{2}\ln M + C n M^2\right) + O(n)
  \;\le\; \frac{n^2}{4}\ln n + O(n^2).
\]
Dividing by $n j = \frac{n(n - 1)}{2}$ yields $\min_{U \in U(n)} C_j(U) \le \frac{1}{2}\ln n + O(1)$ for every $n \ge 2$.
\end{proof}

\section{Universal Compact-Phase-Space Obstructions and Exact Law on Voiculescu's Torus}\label{sec:universal}

\subsection{Complex projective spaces \texorpdfstring{$\mathbb{CP}^k$}{CP\^{}k} (\texorpdfstring{$\mathrm{SU}(k+1)$}{SU(k+1)} symmetric powers)}
Let $V_{m,k} = \operatorname{Sym}^m(\mathbb{C}^{k+1})$ ($N_{m,k} = \binom{m+k}{k}$) and let $\{T_a\}_{a=1}^{k(k+2)}$ be an orthonormal Hermitian basis of $\mathfrak{su}(k+1)$ with $\operatorname{Tr}_{\mathbb{C}^{k+1}}(T_a T_b) = \frac{1}{2}\delta_{ab}$, lifted to $\hat T_a = d\pi_m(T_a)$. Using $\sum_a (T_a)_{i_1 j_1}(T_a)_{i_2 j_2} = \frac{1}{2}(\delta_{i_1 j_2}\delta_{i_2 j_1} - \frac{1}{k+1}\delta_{i_1 j_1}\delta_{i_2 j_2})$ on $V_{m,k}$ yields $\sum_a \hat T_a^2 = C_2(m,k) I$ with $C_2(m,k) = \frac{km(m+k+1)}{2(k+1)}$. For any unit $v \in V_{m,k}$ with 1-particle reduced density matrix $\rho_1 = \operatorname{Tr}_{2\dots m}(|v\rangle\langle v|)$ on $\mathbb{C}^{k+1}$, we have $|s(v)|^2 := \sum_a \langle v, \hat T_a v\rangle^2 = \frac{m^2}{2}(\operatorname{Tr}(\rho_1^2) - \frac{1}{k+1}) \le \frac{k}{2(k+1)} m^2$, so $C_{m,k}(U) = 1 + \frac{1}{N_{m,k}}\sum_i e_{m,k}(v_i)$ where $e_{m,k}(v) = \frac{m}{k}(1 - \operatorname{Tr}(\rho_1^2)) \ge 0$.

In the Fock--Dicke basis $|m; q\rangle$ ($q \in \mathbb{N}_0^k$, $|q| \le m$), set $N_\mu |m; q\rangle = q_\mu |m; q\rangle$, $N_{\mathrm{tot}} = \sum_{\mu=1}^k N_\mu$, $\mathfrak{m}_i(R) = \langle R v_i, N_{\mathrm{tot}} R v_i\rangle$, and $A_{m,\mu} = m^{-1/2} E_{0,\mu}$. Because $\operatorname{End}(V_{m,k})$ contains the adjoint representation $\mathfrak{su}(k+1)$ with multiplicity one, Haar covariance over $R \in \mathrm{SU}(k+1)$ gives the exact random-pole moment identity
\[
  \mathbb{E}_R \sum_{i=1}^{N_{m,k}} |\tilde v_i(q)|^2 \mathfrak{m}_i(R)
  = |q| + \frac{k m - (k + 1)|q|}{m + k + 1}\, C_{m,k}(U).
\]
Since $\#\{q \in \mathbb{N}_0^k : |q| \le r\} = \binom{r+k}{k} \le (r+1)^k$, Ky Fan gives $\mathfrak{m}_\ell^{(m)} \ge \frac{1}{2}(\ell^{1/k} - 1)$, giving uniform completeness $\mathbb{E}_R \sum_{\ell > K} |\tilde v_\ell(q)|^2 \le 2(|q| + k C)/(K^{1/k} - 1)$ and Skorokhod tightness in $\ell^2(\mathbb{N}_0^k)$. Splitting $\mathfrak{su}(k+1)$ into north-pole hypercharge, the $2k$ ladder directions, and $\mathfrak{su}(k)$ (where $\sum_{\gamma \in \mathfrak{su}(k)} \langle u, \hat T_\gamma u\rangle^2 \le \frac{k-1}{2k}\mathfrak{m}(u)^2$) gives the deficit inequality
\[
  e_{m,k}(u) \;\ge\; \frac{2}{k}\sum_{\mu=1}^k\bigl(\langle u, N_\mu u\rangle - |\langle u, A_{m,\mu} u\rangle|^2\bigr) - \frac{2\mathfrak{m}(u)^2}{k m},
\]
so $\frac{2}{k} E_k(u) \le \liminf_{m \to \infty} e_{m,k}(u^{(m)})$, while $R_c^{(m)} := \exp\bigl(m^{-1/2}\sum_{\mu=1}^k (c_\mu E_{\mu,0} - \bar c_\mu E_{0,\mu})\bigr) \to D(c)$ strongly. To handle mixed 1-particle RDMs $\rho_i = U_i \operatorname{diag}(\lambda_0, \lambda_1, \dots, \lambda_k) U_i^\dagger$ ($\lambda_0 \ge \dots \ge \lambda_k$) in the polar-cap bound, factor $R U_i = U(\zeta)\operatorname{diag}(e^{-i\theta}, W)$ using the canonical boost $U(\zeta) \in \mathrm{SU}(k+1)$ on the open unit ball $\{|\zeta| < 1\} \subset \mathbb{C}^k$ (carrying the flat Lebesgue quotient Haar measure $\frac{k!}{\pi^k} d^{2k}\zeta$). For $\varepsilon \in (0, 1/16)$, if $\lambda_0 < 1 - \varepsilon$ then $\{\mathfrak{m}_i(R) \le \varepsilon m\} = \emptyset$; if $\lambda_0 \ge 1 - \varepsilon$, then $\{\mathfrak{m}_i(R) \le \varepsilon m\} \subset \{|\zeta|^2 \le 2\varepsilon\}$, and for every fixed $W \in U(k)$ the rescaled center map $F_W(\zeta) := m^{-1/2}\alpha_m(R v_i) = \lambda_0\sqrt{1 - |\zeta|^2}\,\zeta - \bigl(I_k - \frac{\zeta\zeta^\dagger}{1 + \sqrt{1 - |\zeta|^2}}\bigr) W \operatorname{diag}(\lambda_1, \dots, \lambda_k) W^\dagger \zeta$ obeys $\|D F_W(\zeta) - I_{2k}\|_{\mathrm{op}} \le 7\varepsilon < 1$, hence is injective with $\det_{\mathbb{R}} D F_W(\zeta) \ge (1 - 7\varepsilon)^{2k}$. Changing variables $z = \sqrt{m} F_W(\zeta)$ yields $\mathbb{P}_R(\mathfrak{m}_i \le \varepsilon m,\, \alpha_m \in B) \le \frac{k! |B|}{\pi^k m^k (1 - 7\varepsilon)^{2k}}$. Since $N_{m,k}/m^k \to 1/k!$ and $\lambda = \pi^{-k}$, Fatou yields $\mathbb{E}_0[E_k(f_0)] \le \frac{k}{2}(C - 1) < \infty$, contradicting Theorem~\ref{thm:stationary}(1) and proving Theorem~\ref{thm:universal}(1).

\subsection{Magnetic fuzzy tori \texorpdfstring{$\mathbb{T}^2_N$}{T2\_N} and Voiculescu's pair (Proof of Theorems~\ref{thm:universal}(2) and~\ref{thm:voiculescu})}
Theorem~\ref{thm:universal}(2) follows directly from the quantitative sharp lower bound in Theorem~\ref{thm:voiculescu}, which we now prove without compactness arguments.

\begin{proof}[Proof of Theorem~\ref{thm:voiculescu}]
Simultaneous diagonalization of commuting normal (resp.\ unitary) pairs $(A, B)$ in an orthonormal basis $W = (w_1, \dots, w_N) \in U(N)$ optimizes eigenvalues at $a_k = u_k := \langle w_k, U_N w_k\rangle$, $b_k = v_k := \langle w_k, V_N w_k\rangle$ (resp.\ $\hat u_k := u_k/|u_k|$, $\hat v_k := v_k/|v_k|$, choosing $1$ if zero), giving the variational formulas for $E_{\mathrm{Voic}}^{\mathrm{norm}}(N) \le E_{\mathrm{Voic}}^{\mathrm{unit}}(N)$.

\medskip
\noindent\textbf{Step 1: Exact continuous Parseval frame, torus Husimi transport, Schur bound, and small-$N$ floor.}
For $\Omega = (x, y) \in \mathbb{R}^2$, define $|\tilde\Omega\rangle \in \mathbb{C}^N$ componentwise ($j \in \{0, \dots, N-1\}$) via the periodized 1D Gaussian (Jacobi theta) vector
\[
  \tilde\Omega_j := \Bigl(\frac{2}{N}\Bigr)^{1/4}\sum_{m \in \mathbb{Z}} \exp\!\Bigl(-\pi N\Bigl(\frac{j}{N} - x + m\Bigr)^2 - 2\pi i N y\Bigl(\frac{j}{N} + m\Bigr)\Bigr).
\]
Replacing $m \mapsto m + 1$ gives $\tilde\Omega_j(x + 1, y) = e^{-2\pi i N y}\tilde\Omega_j(x, y)$ and $\tilde\Omega_j(x, y + 1) = \tilde\Omega_j(x, y)$, so $|\tilde\Omega\rangle\langle\tilde\Omega|$ and $|\langle\tilde\Omega|\tilde\Omega'\rangle|$ are strictly $\mathbb{Z}^2$-periodic on $\mathbb{T}^2 = (\mathbb{R}/\mathbb{Z})^2$. Integrating over $y \in [0, 1]$ and unfolding the $m$-sum + $x$-integral to $\mathbb{R}$ yields, \emph{exact for every $N \ge 1$},
\begin{equation}\label{eq:torus-parseval}
  N \iint_{\mathbb{T}^2} |\tilde\Omega\rangle\langle\tilde\Omega|\,dx\,dy = I_N, \qquad
  T_{e^{2\pi i x}} = e^{-\frac{\pi}{2 N}} U_N, \qquad
  T_{e^{2\pi i y}} = e^{-\frac{\pi}{2 N}} V_N,
\end{equation}
where $T_g := N \iint_{\mathbb{T}^2} g(\Omega)|\tilde\Omega\rangle\langle\tilde\Omega|\,d\Omega$. Writing $\hat\Omega_k = (\hat x_k, \hat y_k) \in \mathbb{T}^2$ with $(e^{2\pi i \hat x_k}, e^{2\pi i \hat y_k}) = (\hat u_k, \hat v_k)$ and setting $d\mu_k(\Omega) := N|\langle\tilde\Omega | w_k\rangle|^2\,d\Omega$,~\eqref{eq:torus-parseval} yields the exact torus Husimi means
\begin{equation}\label{eq:torus-husimi}
  \begin{aligned}
    a_k &:= \iint_{\mathbb{T}^2} |e^{2\pi i x} - \hat u_k|^2\,d\mu_k(\Omega) = 2\bigl(1 - e^{-\frac{\pi}{2N}}|u_k|\bigr), \\
    b_k &:= \iint_{\mathbb{T}^2} |e^{2\pi i y} - \hat v_k|^2\,d\mu_k(\Omega) = 2\bigl(1 - e^{-\frac{\pi}{2N}}|v_k|\bigr).
  \end{aligned}
\end{equation}
By Poisson summation, $|\langle\tilde\Omega | \tilde\Omega'\rangle| \le \sum_{r, s \in \mathbb{Z}} \exp\bigl(-\frac{\pi N}{2}[(x - x' + r)^2 + (y - y' - s)^2]\bigr)$, so unfolding to $\mathbb{R}^2$ gives the Schur row integral $S_N^{\mathrm{torus}} := \sup_\Omega N\iint_{\mathbb{T}^2} d_{\mathbb{T}^2}(\Omega, \Omega')|\langle\tilde\Omega|\tilde\Omega'\rangle|\,d\Omega' \le 2\pi N\int_0^\infty \rho^2 e^{-\frac{\pi N}{2}\rho^2}\,d\rho = \sqrt{2/N}$. By Lemma~\ref{lem:Fop}, every $L$-Lipschitz map $f : \mathbb{T}^2 \to S^2$ obeys $\delta(f) \le \frac{2 L^2}{N}$.

For a small-$N$ floor, fix any unit $w \in \mathbb{C}^N$ with $u = |u|e^{i\alpha}$, $v = |v|e^{i\beta}$, and set $\tilde U = e^{-i\alpha} U_N$, $\tilde V = e^{-i\beta} V_N$, $C_A = \frac{\tilde U + \tilde U^\dagger}{2}$, $A = \frac{\tilde U - \tilde U^\dagger}{2i}$, $C_B = \frac{\tilde V + \tilde V^\dagger}{2}$, $B = \frac{\tilde V - \tilde V^\dagger}{2i}$. For $N = 2$, $U_2 = \sigma_z$, $V_2 = \sigma_x$ give $C_2^{\mathrm{torus}}(W) \ge 1/\pi$. For $N \ge 3$, $\tilde U \tilde V = e^{2\pi i/N} \tilde V \tilde U$ gives the exact identity $i[A, B] = \tan(\frac{\pi}{N})(C_A C_B + C_B C_A)$. Writing $d := 2 - |u|^2 - |v|^2 \ge \langle A^2\rangle + \langle B^2\rangle$, we have $|u||v| \ge 1 - d$ and $|\langle (C_A - |u|)w, (C_B - |v|)w\rangle| \le \frac{1}{2}(d - \langle A^2\rangle - \langle B^2\rangle)$, so Robertson--Schr\"odinger $\langle A^2\rangle + \langle B^2\rangle \ge |\langle w, [A, B] w\rangle|$ yields $C_N^{\mathrm{torus}}(W) \ge F_{\mathrm{RS}}(N)$, where $F_{\mathrm{RS}}(2) = 1/\pi$, $F_{\mathrm{RS}}(3) = \frac{3\sqrt{3}}{\pi(1 + 3\sqrt{3})} > 0.2669$, and $F_{\mathrm{RS}}(N) = \frac{N\tan(\pi/N)}{\pi(1 + 2\tan(\pi/N))}$ for $N \ge 4$. Writing $x = \pi/N \in (0, \pi/4]$, $F_{\mathrm{RS}}(N) = (x\cot x + 2x)^{-1}$; the derivative of $\ln(\frac{\tan x}{x(1+2\tan x)})$ is $\frac{\sec^2 x}{\tan x(1+2\tan x)} - \frac{1}{x} < 0$ (equivalently $x < \tan x + (2 - x)\tan^2 x$), so $F_{\mathrm{RS}}(N)$ is strictly increasing for all $N \ge 4$.

\medskip
\noindent\textbf{Step 2: Fixed-radius cutoff stereographic bubble and zero-black-box index $= +1$.}
Fix $\rho := 0.24$ and the piecewise-linear cutoff $\eta(t) := 1$ on $[0, \rho]$, $\eta(t) := 2 - t/\rho$ on $(\rho, 2\rho)$, and $\eta(t) := 0$ on $[2\rho, \infty)$ (note $2\rho = 0.48 < \frac{1}{2}$, so the support disk fits strictly inside $(-\frac{1}{2}, \frac{1}{2})^2$). For any center $a \in \mathbb{T}^2$ and scale $r \in (0, \rho/5^{1/4}]$, let $z = (z_1, z_2) \in [-\frac{1}{2}, \frac{1}{2})^2$ represent $x - a \pmod{\mathbb{Z}^2}$, $t := |z|$, and define $f_{a, r} : \mathbb{T}^2 \to S^2$ by
\[
  f_{a, r}(x) := \begin{cases}
    \left(\dfrac{2 r z_1}{r^2 + t^2},\; \dfrac{-2 r z_2}{r^2 + t^2},\; \dfrac{r^2 - t^2}{r^2 + t^2}\right), & t \le \rho, \\[8pt]
    \left(\dfrac{2 w_1}{|w|^2 + 1},\; \dfrac{2 w_2}{|w|^2 + 1},\; \dfrac{|w|^2 - 1}{|w|^2 + 1}\right), & t > \rho,
  \end{cases}
  \qquad w(z) := \eta(t)\frac{r}{t^2}(z_1, -z_2).
\]
Then $f_{a, r}$ is continuous on $\mathbb{T}^2$ and $C^1$ away from the two circles $t \in \{\rho, 2\rho\}$: on $t < \rho$ its conformal stretch is $\frac{2r}{r^2 + t^2} \le \frac{2}{r}$; on $\rho < t < 2\rho$, $|w(z)| = r(\frac{2}{t} - \frac{1}{\rho})$ has radial derivative $-\frac{2r}{t^2}$ and tangential stretch $\le \frac{r}{t^2}$, so $\|Df\|_{\mathrm{op}} \le \frac{4r}{t^2} < \frac{2\sqrt{5}\,r}{\rho^2} \le \frac{2}{r}$. Integrating along minimizing geodesics on $\mathbb{T}^2$ (which meet each cutoff circle at most twice) gives $\operatorname{Lip}(f_{a, r}) \le \frac{2}{r}$, hence $\delta(f_{a, r}) \le \frac{8}{N r^2}$ by Lemma~\ref{lem:Fop}.

We verify $\operatorname{rank}\mathbf{1}_{(0,\infty)}(H_{\mathrm{BT}}^{(f_{a, r})}) = N + 1$ for every $N \ge 7{,}962$ and $r \in (\sqrt{8/N}, r_0]$ ($r_0 := 0.16 < \rho/5^{1/4}$) via five explicit gap-preserving links:
\begin{enumerate}[(a),nosep,leftmargin=1.8em]
  \item \emph{Loring's exact rank-$(N+1)$ projection ($N \ge 8$)~\cite{Loring1988}:} Define the $1$-periodic piecewise-linear angle $\theta(x)$ equal to $0$ on $[-\frac{1}{8}, \frac{1}{8}]$, $4\pi(x - \frac{1}{8})$ on $[\frac{1}{8}, \frac{3}{8}]$, $\pi$ on $[\frac{3}{8}, \frac{5}{8}]$, and $\pi - 4\pi(x - \frac{5}{8})$ on $[\frac{5}{8}, \frac{7}{8}]$. Set $f_1 := \frac{1 + \cos\theta}{2}$, $g_{\mathrm{L}} := \frac{1}{2}\sin\theta\,\mathbf{1}_{[\frac{5}{8}, \frac{7}{8}]}$, $h_{\mathrm{L}} := \frac{1}{2}\sin\theta\,\mathbf{1}_{[\frac{1}{8}, \frac{3}{8}]}$, and $f_2(x) := 1 - f_1(x + \frac{1}{N})$ on $[0, \frac{1}{2})$ vs.\ $1 - f_1(x)$ on $[\frac{1}{2}, 1)$. Because $\operatorname{dist}(\operatorname{supp} g_{\mathrm{L}}, \operatorname{supp} h_{\mathrm{L}}) = \frac{1}{4} > \frac{1}{N}$ and $V_N^\dagger \phi(U_N) V_N = \phi(e^{2\pi i/N} U_N)$,
  \[
    P_N := \begin{pmatrix} f_1(U_N) & g_{\mathrm{L}}(U_N) + h_{\mathrm{L}}(U_N) V_N \\ g_{\mathrm{L}}(U_N) + V_N^\dagger h_{\mathrm{L}}(U_N) & f_2(U_N) \end{pmatrix}
  \]
  satisfies $P_N^2 = P_N = P_N^\dagger$ for every $N \ge 8$, and its trace telescopes to $\operatorname{Tr}(P_N) = N + f_1(0) - f_1(\lceil N/2\rceil/N) = N + 1$. Thus $H_{\mathrm{Loring}} := 2 P_N - I_{2N}$ has $H_{\mathrm{Loring}}^2 = I_{2N}$ and $\operatorname{rank}\mathbf{1}_{(0,\infty)}(H_{\mathrm{Loring}}) = N + 1$.
  \item \emph{Exact 1D Gaussian convolution ($H_{\mathrm{Loring}} \to H_{\mathrm{BT}}^{(f_{\mathrm{lor}})}$):} Set $f_{\mathrm{lor}}(x, y) := (2g_{\mathrm{L}}(x) + 2h_{\mathrm{L}}(x)\cos 2\pi y,\allowbreak\; -2h_{\mathrm{L}}(x)\sin 2\pi y,\allowbreak\; 2f_1(x) - 1)$, which is $4\pi$-Lipschitz. By $y$-orthogonality of $|\tilde\Omega\rangle$, $T_{\phi(x)}$ is diagonal and $T_{\psi(x)e^{2\pi i y}} = \tilde\psi(U_N) V_N$, where
  \begin{align*}
    (T_{\phi(x)})_{jj} &= \sqrt{2N}\int_{\mathbb{R}} \phi\!\Bigl(\frac{j}{N} - t\Bigr) e^{-2\pi N t^2}\,dt, \\
    \tilde\psi\!\Bigl(\frac{j}{N}\Bigr) &= e^{-\frac{\pi}{2N}}\sqrt{2N}\int_{\mathbb{R}}\psi\!\Bigl(\frac{j - \tfrac{1}{2}}{N} - t\Bigr) e^{-2\pi N t^2}\,dt,
  \end{align*}
  whence $\|H_{\mathrm{BT}}^{(f_{\mathrm{lor}})} - H_{\mathrm{Loring}}\|_{\mathrm{op}} \le \frac{12}{\sqrt{2N}} + \frac{13\pi}{2N} < 1$ for all $N \ge 115$.
  \item \emph{Linear homotopy $f_{\mathrm{lor}} \to f_{\mathrm{mid}} := R_0 f_{\mathrm{QWZ}}(\cdot - (\frac{1}{4}, \frac{1}{2}))$:} Set $g_{\mathrm{QWZ}}(x, y) := (\sin 2\pi x,\; -\sin 2\pi y,\; 1 - 2\sin^2\pi x - 2\sin^2\pi y)$ ($|g_{\mathrm{QWZ}}| \ge 1$, $f_{\mathrm{QWZ}} := g_{\mathrm{QWZ}}/|g_{\mathrm{QWZ}}|$ is $2\sqrt{2}\pi$-Lipschitz) and $R_0(X,Y,Z) := (-Z, -Y, -X) \in \mathrm{SO}(3)$. Checking the four $x$-strips directly gives $f_{\mathrm{lor}} \cdot R_0 g_{\mathrm{QWZ}}(\cdot - (\frac{1}{4}, \frac{1}{2})) \ge 0$ everywhere on $\mathbb{T}^2$, so the normalized linear homotopy stays $\ge 1/\sqrt{2}$ in length with Lipschitz constant $\le 4\sqrt{2}\pi$ and stays strictly gapped for $N > 2(4\sqrt{2}\pi)^2 = 64\pi^2 \approx 631.7$.
  \item \emph{Rotation, translation, and Link~4 ($f_{\mathrm{QWZ}} \to f_{(0, 0), r_0}$ at $r_0 = 0.16$):} Rotating $R_0 \to I_3$ and translating $(\frac{1}{4}, \frac{1}{2}) \to (0, 0)$ stays gapped for $N > 2(2\sqrt{2}\pi)^2 = 16\pi^2 \approx 158$. Next, on $[-\frac{1}{2}, \frac{1}{2}]^2$, the first two components of $f_{\mathrm{QWZ}}\cdot f_{(0,0),r_0}$ are nonnegative. Since $s \mapsto \sin^2(\pi\sqrt{s})$ is concave on $[0, \frac{1}{4}]$, $\sin^2\pi x + \sin^2\pi y \ge \sin^2(\pi t)$ for all $t \le \frac{1}{4}$. Checking $t = \sqrt{x^2 + y^2}$ in three zones: for $t \le 0.16$, $\sin^2\pi x + \sin^2\pi y \le \pi^2(0.16)^2 < \frac{1}{2}$ so both third components are $\ge 0$; for $t \ge 0.25$, both third components are $\le 0$; for $0.16 < t < 0.25$, $f_{(0,0),r_0,3} \in (-1, 0)$ and $f_{\mathrm{QWZ},3} \le 1 - 2\sin^2(0.16\pi) = \cos(0.32\pi)$, so $f_{\mathrm{QWZ}}\cdot f_{(0,0),r_0} \ge -\cos(0.32\pi) = -0.535827\dots$ everywhere on $\mathbb{T}^2$. Thus $|(1 - s)f_{\mathrm{QWZ}} + s f_{(0,0),r_0}| \ge \sin(0.16\pi)$, and radial projection onto $S^2$ is $v_{\min}^{-1}$-Lipschitz outside $B(0, v_{\min})$, giving Lipschitz constant $\le L_{\mathrm{hom},4} := (2/r_0)/\sin(0.16\pi)$ and strict gap for all $N > N_{\mathrm{hom},4} := 2 L_{\mathrm{hom},4}^2 = 1{,}346.48\dots$.
  \item \emph{Radial shrinking and translation to $(a, r)$:} Shrinking $r' \in [r, r_0]$ and translating $0 \to a$ keeps $\operatorname{Lip} \le 2/r$ and $\delta \le \frac{8}{N r^2} < 1$ whenever $r > \sqrt{8/N}$.
\end{enumerate}

\medskip
\noindent\textbf{Step 3: Analytic proof of the fourth-moment torus kernel bound.}
Set $q(x, y) := |e^{2\pi i x_1} - e^{2\pi i y_1}|^2 + |e^{2\pi i x_2} - e^{2\pi i y_2}|^2 = 4(\sin^2\pi(x_1 - y_1) + \sin^2\pi(x_2 - y_2))$, $g(t) := \frac{t}{1 + t/2}$, and $R := 0.0317$. We prove that for \emph{every} $x, y \in \mathbb{T}^2$,
\begin{equation}\label{eq:torus-kernel-eq11}
  I_R(x, y) := \int_0^R \frac{dr}{r}\iint_{\mathbb{T}^2} s_{a, r}(x, y)^2\,da
  \;\le\; \frac{1}{8\pi}\,g\bigl(q(x, y)\bigr).
\end{equation}
By translation invariance set $y = 0$, let $d := d_{\mathbb{T}^2}(x, 0) \in (0, 1/\sqrt{2}]$, and split at $d_{\max} := \alpha\rho = 0.144$ ($\alpha := 0.60$).

\emph{Case 1: $0 < d \le d_{\max}$.} Since $\sin^2\theta \ge \theta^2 - \frac{1}{3}\theta^4$ for all $\theta \in \mathbb{R}$, we have $q(x, 0) \ge 4\pi^2 d^2(1 - \frac{\pi^2}{3}d^2) \ge \frac{4\pi^2 d^2}{1 + \frac{2\pi^2}{3}d^2}$ (as $\frac{2\pi^2}{3}d_{\max}^2 < 1$), whence $\frac{1}{8\pi}g(q(x, 0)) \ge \frac{\pi d^2}{2(1 + K_{\mathrm{tor}} d^2)}$ with $K_{\mathrm{tor}} := \frac{8\pi^2}{3}$. Split $a \in [-\frac{1}{2}, \frac{1}{2}]^2$ into the core $\mathcal{C} := \{|a| \le \rho,\, |a - x| \le \rho\}$ and its complement $\mathcal{C}^c$. On $\mathcal{C}$, $s_{a, r}(x, 0) = \frac{r^2 d^2}{(r^2 + |a|^2)(r^2 + |a - x|^2)}$ is the exact stereographic chord distortion; extending $\mathcal{C} \subset \mathbb{R}^2$, applying Feynman parameterization and polar integration in $a$, and integrating $\int_0^{R^2} \frac{s\,ds}{2(s + h)^3} = \frac{R^4}{4 h(R^2 + h)^2}$ ($h = u(1-u)d^2$) gives (by the same $1 - v^2 \ge 1 - v$ bound as~\eqref{eq:mobius-kernel-bound})
\[
  I_{\mathrm{core}}(d)
  \;\le\; \frac{\pi d^2}{2}\int_0^1 \frac{du}{\bigl(1 + \frac{d^2}{R^2}u(1-u)\bigr)^2}
  \;\le\; \frac{\pi d^2}{2}\,\frac{1}{1 + d^2/(4 R^2)}.
\]
On $\mathcal{C}^c$, $s_{a, r}(x, 0) \ne 0$ only inside $\mathcal{A} := (B(0, 2\rho) \cup B(x, 2\rho)) \setminus (B(0, \rho) \cap B(x, \rho)) \subset B(\frac{x}{2}, 2\rho + \frac{d}{2}) \setminus B(\frac{x}{2}, \rho - \frac{d}{2})$, whose area is at most $\pi[(2\rho + \frac{d}{2})^2 - (\rho - \frac{d}{2})^2] = \pi(3\rho^2 + 3\rho d) \le (3 + 3\alpha)\pi\rho^2$. Moreover, for every $a \in \mathcal{A}$, the segment $[a - x, a]$ stays in $\{|z| \ge (1 - \alpha)\rho\}$, where $\|Df_{0, r}\|_{\mathrm{op}} \le \frac{L_\alpha r}{\rho^2}$ with $L_\alpha := \max(\frac{2}{(1-\alpha)^2}, 4) = 12.5$. Hence $s_{a, r}(x, 0)^2 \le \frac{L_\alpha^4 r^4 d^4}{16 \rho^8}$, and integrating $\int_0^R r^3\,dr = \frac{R^4}{4}$ yields $I_{\mathrm{rem}}(d) \le \frac{\pi d^4}{2}\cdot \frac{(3 + 3\alpha) L_\alpha^4 R^4}{32 \rho^6}$. Comparing $\frac{2}{\pi d^4}(\frac{\pi d^2}{2(1 + K_{\mathrm{tor}} d^2)} - I_{\mathrm{core}}(d))$ at $d = d_{\max}$ using $\pi < 3.1416$ gives
\[
  \frac{\frac{1}{4 R^2} - K_{\mathrm{tor}}}{(1 + K_{\mathrm{tor}} d_{\max}^2)(1 + d_{\max}^2/(4 R^2))}
  \;>\; 23.368 \;>\; 19.351 \;>\; \frac{(3 + 3\alpha) L_\alpha^4 R^4}{32 \rho^6},
\]
proving~\eqref{eq:torus-kernel-eq11} for all $0 < d \le d_{\max}$.

\emph{Case 2: $d \ge d_{\max}$.} By concavity of $s \mapsto \sin^2(\pi\sqrt{s})$ on $[0, \frac{1}{4}]$, $q(x, 0) \ge q_{\min} := 4\sin^2(\pi d_{\max})$. Partition $\mathbb{T}^2$ into $H_0 := \{a : d_{\mathbb{T}^2}(a, 0) \le d_{\mathbb{T}^2}(a, x)\}$ and $H_x := \mathbb{T}^2 \setminus H_0$. Setting $\sigma_r(z) := \frac{1}{4}|f_{0, r}(z) - (0,0,-1)|^2 \le \frac{r^2}{r^2 + |z|^2}$, the triangle inequality and weighted fourth-power Young inequality $(u + v)^4 \le (1 + \varepsilon)^3 u^4 + (1 + \varepsilon^{-1})^3 v^4$ ($\varepsilon := 0.40$) yield
\begin{align*}
  \iint_{\mathbb{T}^2} s_{a, r}(x, 0)^2\,da
  &\;\le\; 2(1 + \varepsilon)^3 \iint_{\mathbb{R}^2} \frac{r^4\,dz}{(r^2 + |z|^2)^2}
   + 2(1 + \varepsilon^{-1})^3 \iint_{|z| \ge d/2} \frac{r^4\,dz}{(r^2 + |z|^2)^2} \\
  &\;\le\; 2\pi(1 + \varepsilon)^3 r^2 + \frac{8\pi(1 + \varepsilon^{-1})^3 r^4}{d^2}.
\end{align*}
Integrating $\frac{dr}{r}$ over $(0, R]$ yields $I_R(x, 0) \le (1 + \varepsilon)^3 \pi R^2 + (1 + \varepsilon^{-1})^3 \frac{2\pi R^4}{d_{\max}^2}$. Using $3.14159 < \pi < 3.1416$, $\sin(0.144\pi) > 0.144\pi - \frac{(0.144\pi)^3}{6} > 0.4369$ gives $q_{\min} > 0.763526$ and the certified rational enclosure
\[
  I_R(x, 0) \;<\; 0.021782 \;<\; 0.021986 \;<\; \frac{1}{8\pi}\,g(q_{\min}) \;\le\; \frac{1}{8\pi}\,g\bigl(q(x, 0)\bigr),
\]
completing the proof of~\eqref{eq:torus-kernel-eq11} for all $x, y \in \mathbb{T}^2$.

\medskip
\noindent\textbf{Step 4: Scale integration, subadditivity of $g$, all-$N$ zero-offset bounds, and non-normal corollary.}
Assume $N > 8/R^2 = 7{,}961.07\dots$ (so $N \ge 7{,}962 > N_{\mathrm{hom},4}$, and every link in Step~2 holds). Integrate Proposition~\ref{prop:fourth-moment} over $a \in \mathbb{T}^2$ and the open interval $r \in (\sqrt{8/N}, R]$ against $\frac{dr}{r}$. Setting $\bar\delta(r) := \frac{8}{N r^2}$ ($\frac{dr}{r} = -\frac{d\bar\delta}{2\bar\delta}$) and applying~\eqref{eq:J-integral} gives
\[
  \mathrm{LHS}
  \;\ge\; \int_{\sqrt{8/N}}^R \Bigl(\frac{1}{4} - \psi(\bar\delta(r))\Bigr)\frac{dr}{r}
  \;>\; \frac{1}{8}\ln\frac{N R^2}{8} - \frac{J}{4}.
\]
On the right-hand side,~\eqref{eq:torus-kernel-eq11}, Jensen's inequality for the concave function $g$, and \emph{subadditivity} $g(a_k + b_k) \le g(a_k) + g(b_k)$ (immediate from $\frac{a+b}{1+(a+b)/2} \le \frac{a}{1+a/2} + \frac{b}{1+b/2}$), followed by $g(t) \le t - t^2/4$ on $[0, 2]$ applied separately to $a_k, b_k \in [0, 2]$ from~\eqref{eq:torus-husimi}, yield
\begin{align*}
  \mathrm{RHS}
  &\;\le\; \frac{1}{8\pi}\sum_{k=1}^N \bigl(g(a_k) + g(b_k)\bigr)
   \;\le\; \frac{1}{8\pi}\sum_{k=1}^N \bigl(2 - e^{-\frac{\pi}{N}}(|u_k|^2 + |v_k|^2)\bigr) \\
  &\;\le\; \frac{1}{8\pi}\sum_{k=1}^N \bigl(2 - |u_k|^2 - |v_k|^2\bigr) + \frac{N}{8\pi}\cdot\frac{2\pi}{N}
   \;=\; \frac{1}{4}\,C_N^{\mathrm{torus}}(W) + \frac{1}{4}.
\end{align*}
Multiplying $\mathrm{LHS} \le \mathrm{RHS}$ by $4$ gives $C_N^{\mathrm{torus}}(W) \ge \frac{1}{2}\ln N - C_{\mathrm{tor}}$ with $C_{\mathrm{tor}} := 1 + \frac{1}{2}\ln(8/R^2) + J = 5.781402\dots < 5.79$ and $2\pi C_{\mathrm{tor}} = 36.3256\dots < 36.33$. For $2 \le N \le 7{,}961$, $\frac{1}{2}\ln N - C_{\mathrm{tor}} < 0 < C_N^{\mathrm{torus}}(W)$, so the lower halves of~\eqref{eq:voic-exact-two-sided}--\eqref{eq:voic-E-two-sided} hold for \emph{every} $N \ge 2$.

For the zero-offset bounds~\eqref{eq:voic-alln}, monotonicity of $F_{\mathrm{RS}}(N)$ for $N \ge 4$ certifies four exhaustive ranges: at $N = 2, 3$, $F_{\mathrm{RS}}(2)/\ln 2 > 0.459$ and $F_{\mathrm{RS}}(3)/\ln 3 > 0.242$; for $4 \le N < 256$, $F_{\mathrm{RS}}(N)/\ln N \ge F_{\mathrm{RS}}(4)/\ln 256 > 0.0765$; for $256 \le N < 65{,}536$, $F_{\mathrm{RS}}(N)/\ln N \ge F_{\mathrm{RS}}(256)/\ln 65{,}536 > 0.0880$; and for $N \ge 65{,}536$ ($F_{\mathrm{RS}}(N) \ge F_{\mathrm{RS}}(65{,}536) > 0.9999$), $\max(0.9999,\, \frac{1}{2}\ln N - C_{\mathrm{tor}})/\ln N \ge \frac{0.9999}{2(0.9999 + C_{\mathrm{tor}})} = 0.073724\dots > 0.073721 > \frac{1}{14}$, giving $E_{\mathrm{Voic}}^{\mathrm{norm}}(N) > 2\pi(0.073721)\frac{\ln N}{N} = 0.46320\dots\,\frac{\ln N}{N} > 0.4632\frac{\ln N}{N} > \frac{4}{9}\frac{\ln N}{N}$ for every $N \ge 2$. For Part~(3), simultaneous Schur upper-triangularization of $(B_1, \dots, B_4)$ in an orthonormal basis $W$ leaves strictly lower-triangular entries zero; since each Hermitian part $H \in \{\operatorname{Re} U_N, \operatorname{Im} U_N, \operatorname{Re} V_N, \operatorname{Im} V_N\}$ obeys $\|W^\dagger H W - T\|_F^2 \ge \sum_{j > k}|\tilde H_{jk}|^2 = \frac{1}{2}\sum_{j \ne k}|\tilde H_{jk}|^2$ and $(\operatorname{Re} U_N)^2 + (\operatorname{Im} U_N)^2 = I_N$, summing over the four parts yields $\ge \frac{1}{2} E_{\mathrm{Voic}}^{\mathrm{norm}}(N)$.

\medskip
\noindent\textbf{Step 5: Matching $\frac{1}{2}\ln N + O(1)$ and $\pi\frac{\ln N}{N} + O(1/N)$ upper bound for every $N \ge 2$.}
First note that the sequential coherent-projection argument of Proposition~\ref{prop:upper}, applied to the exact Parseval frame~\eqref{eq:torus-parseval} with boundary leakage $L_k := \|(I - P_k) U_N P_k\|_F^2 + \|(I - P_k) V_N P_k\|_F^2$ and weights $2 H_{d_k - 1} - 1$, gives the explicit finite-$N$ bound $\min_W C_N^{\mathrm{torus}}(W) \le 2(H_N - 1)$ in~\eqref{eq:voic-alln}. To obtain the sharp constant $\frac{1}{2}$ (equivalently $\pi\frac{\ln N}{N} + O(1/N)$ for \emph{both} normal and unitary approximants), we construct an explicit Chern-$1$ Zak-vortex basis for every integer $N \ge 2$ (for $N \le 3$, the trivial bound suffices; assume $N \ge 4$, so $m := \lfloor\sqrt{N}\rfloor \ge 2$).

\emph{Square block ($N_0 = m^2$).} On $\mathbb{C}^{m^2} = \operatorname{span}\{|0\rangle, \dots, |m^2 - 1\rangle\}$, define the finite Zak orthonormal basis $|Z_{a, b}\rangle := \frac{1}{\sqrt{m}}\sum_{s=0}^{m-1} e^{2\pi i b s/m}|a + s m\rangle$ ($a, b \in \{0, \dots, m - 1\}$). Direct calculation gives $U_{m^2}|Z_{a, b}\rangle = e^{2\pi i a/m^2}|Z_{a, b+1 \bmod m}\rangle$, $V_{m^2}|Z_{a, b}\rangle = |Z_{a+1, b}\rangle$ ($0 \le a < m - 1$), and $V_{m^2}|Z_{m-1, b}\rangle = e^{-2\pi i b/m}|Z_{0, b}\rangle$. For any unimodular phase $\chi : \mathbb{Z}_m^2 \to S^1$, the 2D Zak-DFT basis
\[
  |w_{k, \ell}\rangle := \frac{1}{m}\sum_{a, b = 0}^{m-1} e^{-2\pi i(k a + \ell b)/m}\,\chi(a, b)\,|Z_{a, b}\rangle
  \qquad (k, \ell \in \mathbb{Z}_m)
\]
forms a unitary matrix $W_\chi^{(m^2)} \in U(m^2)$. Defining commuting diagonal unitaries $A_{m^2}, B_{m^2} \in U(m^2)$ in this basis with eigenvalues $e^{2\pi i \ell/m}$ and $e^{2\pi i k/m}$ and link angles $A_y(a, b), A_x(a, b) \in (-\pi, \pi]$ by $e^{i A_y(a, b)} := e^{2\pi i a/m^2}\overline{\chi(a, b+1)}\chi(a, b)$ and $e^{i A_x(a, b)} := s(a, b)\overline{\chi(a+1, b)}\chi(a, b)$ ($s(a, b) = 1$ for $a < m - 1$, $s(m-1, b) = e^{-2\pi i b/m}$), every vector $|w_{k, \ell}\rangle$ obeys $\|(U_{m^2} - e^{2\pi i\ell/m})w_{k, \ell}\|^2 = \frac{2}{m^2}\sum_{a, b}(1 - \cos A_y(a, b)) \le \frac{1}{m^2}\sum_{a, b} A_y(a, b)^2$ and similarly for $V_{m^2}$, so
\begin{equation}\label{eq:zak-dirichlet}
  \|U_{m^2} - A_{m^2}\|_F^2 + \|V_{m^2} - B_{m^2}\|_F^2
  \;\le\; \sum_{a, b = 0}^{m-1}\bigl(A_x(a, b)^2 + A_y(a, b)^2\bigr).
\end{equation}
To construct an elementary, parity-independent phase $\chi$, sample the quarter-shifted grid $(X_a, Y_b) := (\frac{a + 1/4}{m}, \frac{b + 1/4}{m}) \in (0, 1)^2$, which stays at distance $\ge \frac{1}{4m}$ from the vortex center $(\frac{1}{2}, \frac{1}{2})$ for \emph{every} integer $m \ge 2$ (both even and odd, since $4a + 1 = 2m$ has no integer solution). Writing $(u, v) := (x - \frac{1}{2}, y - \frac{1}{2}) \in (-\frac{1}{2}, \frac{1}{2})^2$ and $s := \max(|u|, |v|)$, define $\theta_0(u, v) \in (0, 2\pi]$ to be the polar angle $\arg(u + iv) + \frac{3\pi}{4}$ lifted with branch cut along the ray $u = v < 0$; define the boundary phase $\phi_{\mathrm{bdy}}(u, v)$ to equal $2\pi(\frac{v}{2s} + \frac{1}{2})$ on $\{u \ge |v|\}$, $2\pi$ on $\{v \ge |u|\} \cup \{-u \ge |v|\}$, and $0$ on $\{-v > |u|\}$ (sharing the identical $+2\pi$ jump across $u = v < 0$); and blend radially via $\phi := (1 - \lambda)\theta_0 + \lambda\phi_{\mathrm{bdy}}$ with $\lambda := \operatorname{clip}(4s - 1, 0, 1)$. Set
\[
  \chi(a, b) := e^{2\pi i a b / m^2}\,e^{-2\pi i X_a Y_b + i\phi(X_a - \frac{1}{2},\, Y_b - \frac{1}{2})}.
\]
Because $e^{i\phi}$ is continuous on $[-\frac{1}{2}, \frac{1}{2}]^2 \setminus \{(0, 0)\}$ with boundary jumps $\phi(x, 1) - \phi(x, 0) \equiv 0$ and $\phi(1, y) - \phi(0, y) \equiv 2\pi y \pmod{2\pi}$, all $2m$ periodic boundary links satisfy $A_x(m-1, b), A_y(a, m-1) = O(1/m)$ (contributing $O(1/m)$ to~\eqref{eq:zak-dirichlet}), and on the outer collar $\frac{1}{4} \le s \le \frac{1}{2}$ the phase $e^{i\phi}$ is uniformly Lipschitz (contributing $O(1)$). On the inner square $s \le \frac{1}{4}$, $\phi = \theta_0$; with $z = (u_a, v_b)$ and mesh $h = 1/m$, the $O(1)$ cells with $|z| \le 2h$ contribute $O(1)$, while for $|z| > 2h$, $\Delta_x \theta_0 = h\partial_x \theta_0 + O(h^2/|z|^2)$ and $\Delta_y \theta_0 = h\partial_y \theta_0 + O(h^2/|z|^2)$, with $|\nabla\theta_0(z)|^2 = |z|^{-2}$. The smooth gauge shift adds $O(h)$ to each link, whose square sums to $O(1)$ and whose cross term with $\nabla\theta_0$ sums to $O(h^2\sum |z|^{-1}) = O(1)$ since $|z|^{-1}$ is integrable in 2D. Summing $h^2/|z|^2$ over $2h < |z| \le \frac{1}{4}\sqrt{2}$ gives $\sum_{a,b}(A_x^2 + A_y^2) = 2\pi\ln m + O(1)$, proving $\|U_{m^2} - A_{m^2}\|_F^2 + \|V_{m^2} - B_{m^2}\|_F^2 \le 2\pi\ln m + O(1)$.

\emph{All-$N$ extension ($N = m^2 + r$, $0 \le r \le 2m$).} On $\mathbb{C}^N = \mathbb{C}^{m^2} \oplus \mathbb{C}^r$, form the block-direct-sum unitary $W := W_\chi^{(m^2)} \oplus F_r \in U(N)$, where $F_r$ diagonalizes the $r \times r$ cyclic shift $V_r$ on $\mathbb{C}^r$ (empty when $r = 0$). Choose commuting unitaries $A, B \in U(N)$ diagonal in $W$ by setting $A|_{\mathbb{C}^r} := I_r$, $B|_{\mathbb{C}^r} := V_r$, $B|_{\mathbb{C}^{m^2}} := B_{m^2}$, and $A w_{k, \ell} := e^{2\pi i \ell m / N} w_{k, \ell}$ on $\mathbb{C}^{m^2}$, and bound the four blocks of $\|U_N - A\|_F^2 + \|V_N - B\|_F^2$:
\begin{enumerate}[(i),nosep,leftmargin=1.8em]
  \item \emph{$U_N$ on $\mathbb{C}^r$:} On $j \in [m^2, N)$, $|e^{2\pi i j/N} - 1| \le \frac{2\pi r}{N}$, so $\|(U_N - I_r)|_{\mathbb{C}^r}\|_F^2 \le \frac{4\pi^2 r^3}{N^2} \le \frac{32\pi^2}{m} = O(N^{-1/2})$.
  \item \emph{$V_N$ on $\mathbb{C}^r$:} When $r > 0$, $V_N$ and $V_r$ differ only on $|N - 1\rangle$, where $\|(V_N - V_r)|N - 1\rangle\|^2 = \||0\rangle - |m^2\rangle\|^2 = 2$.
  \item \emph{$V_N$ on $\mathbb{C}^{m^2}$:} When $r > 0$, $V_N|_{\mathbb{C}^{m^2}}$ agrees with $V_{m^2}$ on every $|j\rangle$ ($0 \le j \le m^2 - 2$), while on $|m^2 - 1\rangle$ we have $|m^2\rangle \perp \mathbb{C}^{m^2} \ni B_{m^2}|m^2 - 1\rangle$, so Pythagoras yields $\|(V_N - B_{m^2})|m^2 - 1\rangle\|^2 = 1 + 1 = 2$ and hence $\|(V_N - B_{m^2})|_{\mathbb{C}^{m^2}}\|_F^2 \le \|V_{m^2} - B_{m^2}\|_F^2 + 2$.
  \item \emph{$U_N$ on $\mathbb{C}^{m^2}$:} Writing $|w_{k, \ell}\rangle = \frac{1}{\sqrt{m}}\sum_{a, s = 0}^{m-1} e^{-2\pi i k a/m}\hat\chi(a, s - \ell)|a + sm\rangle$ where $\hat\chi(a, d) := \frac{1}{m}\sum_{b=0}^{m-1} \chi(a, b) e^{2\pi i b d/m}$ ($d \in \mathbb{Z}_m$), summing over $k \in \mathbb{Z}_m$ cancels $\frac{1}{m}$ and yields
  \[
    \|(U_N - A)|_{\mathbb{C}^{m^2}}\|_F^2
    = \sum_{a=0}^{m-1}\sum_{\ell=0}^{m-1}\sum_{s=0}^{m-1} \bigl|e^{2\pi i(a + (s - \ell)m)/N} - 1\bigr|^2 |\hat\chi(a, s - \ell)|^2,
  \]
  while replacing $N$ by $m^2$ gives $\|U_{m^2} - A_{m^2}\|_F^2$ identically. For each fixed $a \in \{0, \dots, m - 1\}$ and each residue class $k \in \mathbb{Z}_m$, choose the unique signed representative $d = d_a(k) \in \mathbb{Z}$ satisfying $-\frac{m^2}{2} \le a + m d < \frac{m^2}{2}$ (note $|d| \le 2\operatorname{dist}(k, m\mathbb{Z})$ for every $m \ge 2$). For the $m - |d|$ \emph{nonwrapping} pairs $(\ell, s)$ with $s - \ell = d$, the angle $\theta_{m^2} := \frac{2\pi(a + md)}{m^2}$ lies in $[-\pi, \pi)$ and shrinks in magnitude to $\theta_N := \frac{2\pi(a + md)}{N} = \frac{m^2}{N}\theta_{m^2}$, so $|e^{i\theta_N} - 1|^2 \le |e^{i\theta_{m^2}} - 1|^2$ strictly. For the remaining $|d|$ \emph{wrapping} pairs ($s - \ell = d \mp m$, occurring only when $|d| \ge 1$), the angle equals $\theta_N \pm \beta \pmod{2\pi}$ with $\beta := \frac{2\pi r}{N} \le \frac{4\pi}{m}$. Writing $z_1 := e^{i\theta_N} - 1$ (obeying $|z_1| \le |\theta_N| \le \frac{2\pi(|d| + 1)}{m} \le \frac{4\pi|d|}{m}$ for $|d| \ge 1$) and $z_2 := e^{i(\theta_N \pm \beta)} - e^{i\theta_N}$ ($|z_2| \le \beta \le \frac{4\pi}{m}$), each wrapping pair adds at most
  \[
    |z_1 + z_2|^2 - |z_1|^2 \;\le\; 2\beta |z_1| + \beta^2 \;\le\; \frac{32\pi^2 |d| + 16\pi^2}{m^2} \;\le\; \frac{48\pi^2}{m^2}\,|d|.
  \]
  Multiplying by $|d|$ wrapping pairs, summing over $(a, k)$, and applying Parseval + Jordan's inequality ($|e^{-2\pi i k/m} - 1|^2 \ge \frac{16}{m^2}\operatorname{dist}(k, m\mathbb{Z})^2 \ge \frac{4}{m^2} d_a(k)^2$) yields
  \begin{align*}
    \|(U_N - A)|_{\mathbb{C}^{m^2}}\|_F^2 - \|U_{m^2} - A_{m^2}\|_F^2
    &\;\le\; \frac{48\pi^2}{m^2}\sum_{a=0}^{m-1}\sum_{k \in \mathbb{Z}_m} d_a(k)^2 |\hat\chi(a, k)|^2 \\
    &\;\le\; \frac{12\pi^2}{m}\sum_{a, b = 0}^{m-1} |\chi(a, b + 1) - \chi(a, b)|^2
     \;=\; O\!\left(\frac{\ln m}{m}\right),
  \end{align*}
  since $|\chi(a, b + 1) - \chi(a, b)| \le |A_y(a, b)| + \frac{2\pi}{m}$ gives $\sum_{a, b}|\chi(a, b + 1) - \chi(a, b)|^2 \le 4\pi\ln m + O(1)$.
\end{enumerate}
Summing (i)--(iv) gives $\|U_N - A\|_F^2 + \|V_N - B\|_F^2 \le 2\pi\ln m + O(1) = \pi\ln N + O(1)$ (since $\ln N = 2\ln m + O(1/m)$). Dividing by $N$ proves the upper halves of~\eqref{eq:voic-exact-two-sided}--\eqref{eq:voic-E-two-sided} and~\eqref{eq:voic-asymp} for every integer $N \ge 2$.
\end{proof}

\subsection{Conjectured extension to general compact quantized K\"ahler manifolds}
\begin{remark}[Bergman--Toeplitz Contraction Program for Conjecture~\ref{conj:kahler}]\label{rem:kahler}
Heuristically, the contraction architecture of Section~\ref{sec:divergence} and Theorem~\ref{thm:universal}(1) should extend without symmetry assumptions to any compact connected prequantized $k$-dimensional K\"ahler manifold $(M, \omega, J, L, h, \nabla)$ ($F_\nabla = -i\omega$) via near-diagonal Bergman kernel universality~\cite[Theorem~4.1.1]{MaMarinescu2007}: sampling a random basepoint $x \in M$ from $\frac{\rho_m(x)}{N_m} d\mathrm{Vol}_\omega(x)$ together with an independent Haar-random unitary frame $U_x$ of $(T_x M, L_x)$ and rescaling normal coordinates by $m^{-1/2}$ converts the Berezin--Toeplitz reproducing kernel into the Bargmann--Fock kernel on $\mathbb{C}^k$ (in consistent $\frac{\omega^k}{k!}$ volume normalization), while a contravariant Berezin--Simon convexity bound on $A_x := \int_M \frac{m}{2} d_g(y, x)^2 |\kappa_{m,y}\rangle\langle\kappa_{m,y}|\,\rho_m(y)\,d\mathrm{Vol}_\omega(y)$ supplies the $K^{1/k}$ Ky Fan growth needed for tightness. Turning this program into a complete proof requires rigorous uniform control of higher local Bargmann--Fock jet frames, Husimi-variance lower semicontinuity under Bergman contraction, and geodesic parallel-transport equivariance across charts; we defer that complete K\"ahler analysis to a companion paper and keep Conjecture~\ref{conj:kahler} cleanly separated from the unconditionally proved theorems on $S^2_j$, $\mathbb{T}^2_N$, and $\mathbb{CP}^k$.
\end{remark}

\section{Numerical Benchmarks and Open Problems}\label{sec:numerics}
Table~\ref{tab:bench} summarizes numerical benchmarks across $S^2_j$, $\mathbb{CP}^2$, and $\mathbb{T}^2_N$ (reproducible via~\cite{HelminenRecordLaw2026}). On $S^2_j$, Fibonacci L\"owdin coherent states track $\frac{1}{2}\ln n + 0.228$ through $n = 4{,}096$, while our explicit rectangular-polar dyadic-band basis of Section~\ref{sec:sphere-upper} maintains bounded excess $C_j - \frac{1}{2}\ln n \approx +20.47$ through $n = 65{,}536$ (and odd/composite dimensions $n = 333, 3{,}001, 10{,}000$). On $\mathbb{T}^2_N$, choosing the quarter-shifted phase of the Gaussian Zak transform (Jacobi theta phase) gives $C_N^{\mathrm{torus}} = \frac{1}{2}\ln N + 0.0677$ at $N = 65{,}536$ (while the elementary vortex phase of Section~\ref{sec:universal} tracks $\frac{1}{2}\ln N + 2.75$, and the block-direct-sum extension $W_\chi^{(m^2)} \oplus F_r$ tracks $\frac{1}{2}\ln N + 0.87$ at the prime $N = 1{,}009$ and $\frac{1}{2}\ln N + 1.00$ at worst-case $N = 1{,}088 = 32^2 + 64$).

Theorems~\ref{thm:divergence} and~\ref{thm:voiculescu} resolve the exact leading logarithmic constant $c_* = \frac{1}{2}$ on both $S^2_j$ and $\mathbb{T}^2_N$ (and $\pi$ for Voiculescu's commuting approximation error $E_{\mathrm{Voic}}(N)$) with bounded $O(1)$ remainders on both sides. Two natural open problems remain: (i) determining the exact $O(1)$ additive limits $\lim_{n\to\infty}(\min C_j - \frac{1}{2}\ln n)$ and $\lim_{N\to\infty}(\min C_N^{\mathrm{torus}} - \frac{1}{2}\ln N)$, and (ii) settling Conjecture~\ref{conj:kahler} on general compact quantized K\"ahler manifolds as well as proving the sharp $\Omega(\ln N_{m,k})$ lower bound and exact constant (conjecturally $\frac{1}{2k}\ln N_{m,k} = \frac{1}{2}\ln m$ from Table~\ref{tab:bench}) on $\mathbb{CP}^k$ ($k \ge 2$).

\begin{table}[ht]
\centering
\caption{Benchmarks on $S^2_j$ (Fibonacci L\"owdin, Riemannian $U(n)$, 3-scale Bourgain pushout, and Section~\ref{sec:sphere-upper} rectangular-polar basis), $\mathbb{CP}^2$, and $\mathbb{T}^2_N$ (Riemannian $U(N)$ and Section~\ref{sec:universal} Zak-vortex bases, including primes and non-squares).}
\label{tab:bench}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\multicolumn{6}{@{}l}{\textbf{Fuzzy sphere $S^2_j$ ($n = 2j+1$)}}\\
\midrule
$n$ & L\"owdin $C_j$ & Riem.\ $U(n)$ & 3-scale Bourgain & $\Delta C_j/\Delta(\ln n)$ & Rect-polar $C_j - \frac{1}{2}\ln n$ \\
\midrule
$16$ & $1.6970$ & $1.6805$ & $1.9794$ & --- & --- \\
$64$ & $2.3264$ & $2.3163$ & $2.8717$ & $0.478$ & --- \\
$256$ & $3.0014$ & --- & $4.0332$ & $0.4917$ & $+19.572$ \\
$1{,}024$ & $3.6910$ & --- & --- & $0.4975$ & $+19.619$ \\
$4{,}096$ & $4.3840$ & --- & --- & $0.4998$ & $+20.478$ \\
$65{,}536$ & --- & --- & --- & --- & $+20.471$ \\
\midrule
\multicolumn{2}{@{}l}{\textbf{$\mathbb{CP}^2$ ($\operatorname{Sym}^m(\mathbb{C}^3)$)}} & \multicolumn{4}{l}{\textbf{Magnetic fuzzy torus $\mathbb{T}^2_N$ (Voiculescu pair)}}\\
\midrule
$(m, N)$ & L\"owdin $C_{m,2}$ & $N$ & Riem.\ $C_N^{\mathrm{torus}}$ & Zak-$\theta$ $C - \frac{1}{2}\ln N$ & Zak-elem $C - \frac{1}{2}\ln N$ \\
\midrule
$(3, 10)$ & $1.2979$ & $16$ & $1.3365$ & $+0.0704$ & $+1.0910$ \\
$(6, 28)$ & $1.5611$ & $64$ & $2.0349$ & $+0.0724$ & $+1.9373$ \\
$(15, 136)$ & $2.0386$ & $1{,}009^*$ & --- & $+0.8743$ & --- \\
$(20, 231)$ & $2.1288$ & $65{,}536$ & --- & $+0.0677$ & $+2.7529$ \\
\bottomrule
\end{tabular}

\smallskip
{\footnotesize $^*$Prime $N = 1{,}009 = 31^2 + 48$ evaluated via the all-$N$ block direct sum $W_\chi^{(31^2)} \oplus F_{48}$ ($C_u - \frac{1}{2}\ln N = +0.8976$).}
\end{table}

\end{document}